\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,tabularx,enumitem,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Fuglede's conjecture in F17 cubed and polar bounds for chord cones over prime fields},pdfauthor={Qian Peng and Peiwei Wu}}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\Qd}{\mathcal Q_\delta}
\newcommand{\red}{\operatorname{red}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=*,itemsep=.22em,topsep=.35em}
\setlist[itemize]{leftmargin=*,itemsep=.22em,topsep=.35em}
\title{Fuglede's conjecture in $\F_{17}^3$\\
and polar bounds for chord cones over prime fields}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{12 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that a nonempty subset of $\F_{17}^3$ is spectral if and only if
it tiles by translations. The proof combines geometry with exact finite
searches. In the last case at size $68$, a four-term progression forces
at least $95$ balanced normals, whereas weighted incidences allow at most
$92$. At size $34$ the key constraints come from parallel matchings and
the third moment of the plane counts.

Let $S\subset\F_p^3$ be spectral of size $kp$, where $p$ is an odd prime
and $2\le k<p$. Suppose a nonzero homogeneous form of degree $b<p$ vanishes
on the chord directions of $S$. If $s$ is the least degree of a nonzero
polynomial vanishing on $S$, then $b\ge k+2$, $2s-1\le b$ and
$kp\le bs(b-s+1)$. We also bound plane sections at $k=2$.
On $z^2-xy=\delta$ with $\delta$ a nonsquare we obtain
$|S|=O(\gcd(k,p-1)\,p^{4/3})$. At $p=19$ we exclude intermediate
spectral sets on every affine quadric.
\end{abstract}

\section{Introduction}
\label{sec:intro}
Let $V=\F_p^3$ and let $\zeta$ be a primitive $p$th root of unity.
A nonempty set $X\subset V$ is \emph{spectral} with spectrum $Y\subset V^*$
if the characters $x\mapsto\zeta^{y(x)}$, $y\in Y$, form an orthogonal basis
of $\mathbb C^X$. It \emph{tiles} if addition $X\times T\to V$ is bijective
for some $T\subset V$.

Fuglede asked whether spectrality and translational tiling coincide for
Euclidean domains \cite{Fuglede}. Finite groups played a central role in
Tao's counterexamples \cite{Tao}. Over prime fields the equivalence holds
in the plane \cite{IMP} and fails in dimension four at every odd prime.
Aten et al.\ constructed four-dimensional counterexamples of size $2p$
for $p\equiv3\pmod4$ \cite[Theorem~1.2(b)]{Aten}. Ferguson and Sothanaphan
gave a construction valid for every odd prime
\cite[Theorem~1.1]{FergusonSothanaphan}.

In dimension three every tile is spectral. A spectral set that fails
to tile would have size $kp$ with $2\le k<p$ (Section~\ref{sec:p1}).
We call a spectral pair of this size \emph{intermediate} and $k$ its
\emph{multiplier}. We rule out all such pairs at $p=17$.

\begin{theorem}\label{thm:closure}
A nonempty subset of $\F_{17}^{3}$ is spectral if and only if it tiles by translations.
The occurring cardinalities are exactly $1,17,289,4913$.
\end{theorem}

The equivalence was known for primes through $7$ \cite{Aten,Birklbauer,Fallon}.
Ferguson and Iosevich settled the case $p=11$ using polynomial constraints
on parallel plane counts \cite{FergusonIosevich}. Peng and Wu treated
$p=13$ and obtained degree bounds for small multipliers
\cite[Theorems~1 and~2]{PengWu}. Song and Wang proved the equivalence for cyclic groups of order
$p^a q^b$ with distinct primes $p,q$ \cite{SongWang}. In prime three-space
the relevant structure is the incidence geometry of points and planes.

At $p=17$, the determinant obstruction of de~Launey in its prime-field
form excludes the odd nonsquare multipliers \cite{DeLauney,PengWu}.
Malikiosis obtained a high-cardinality exclusion by linear programming
\cite[Theorem~1.4]{Malikiosis}. Pullagurla
\cite[Corollary~4(1)]{Pullagurla} rules out all six multipliers from $11$
through $16$. The simpler criterion $2(p-k)^3\le p^2$ of \cite[Theorem~2]{Pullagurla} covers only the last five. At size $153$, if the mixed moments vanish through degree $14$,
Pullagurla's bound on the middle catalecticant rank of the degree-$15$
moment form is $20$ \cite[Theorem~2(3)]{PullagurlaTwo}. The rank bound alone leaves this case open.

\begin{center}\small
\begin{tabular}{@{}llp{.46\linewidth}@{}}
\toprule
Multiplier at $17$ & Cardinality & Exclusion\\ \midrule
$3,5,7,11$ & $51,85,119,187$ & Odd nonsquares \cite{DeLauney,PengWu}.\\
$11,12,13,14,15,16$ & $187,204,221,238,255,272$ & Pullagurla's high-cardinality interval \cite{Pullagurla}.\\
$6,8,9,10$ & $102,136,153,170$ & Profile energies and weighted pencil counts.\\
$4$ & $68$ & Incidences through a four-term progression.\\
$2$ & $34$ & Parallel matchings and the third moment.\\ \bottomrule
\end{tabular}
\end{center}

Both criteria in the first two rows exclude $187$ points. We give
proofs for all fifteen multipliers. To see the difficulty in the last
three rows, fix one member $S$ of a spectral pair. For each projective
normal $[u]$, the $p$ parallel planes $u(x)=t$ give a count profile
$n_u(t)$. Call $[u]$ \emph{balanced} if each count is $k$. Write $Z_S$
for the balanced normals, $B_S$ for the others, and $D(S)$ for the
projective directions of chords of $S$. Orthogonality gives
$D(S)\subseteq Z_A$ for the other member $A$.

Testing each profile separately loses a geometric constraint. All
profiles in a pencil come from the same planar projection. Within a
pencil this restricts their coefficients. Across pencils we use the
energies of the opposite member as weights, in the spirit of weak
tiling \cite{Weak}. At size $34$, for instance, the local tests still
allow six balanced directions in a projection. To rule out the remaining possibilities we also need a global bound.
The geometry of parallel matchings shows that at most six projective
lines meet $Z_A$ in a single point.

The first nonzero homogeneous moment form of $A$, defined in
Section~\ref{sec:p1}, vanishes on $D(S)$. We write $d_A$ for its degree.
A \emph{chord equation} on $S$ is any nonzero homogeneous form vanishing
on $D(S)$. Its degree $b$ need not equal $d_A$. Let $s$ be the least
degree of a nonzero affine polynomial over $K=\overline{\F_p}$ vanishing
on $S$, and put $h=\min(k,p-k)$, the line cap.

\begin{theorem}[Polar bounds]\label{thm:polar}
Let $p$ be an odd prime and $(S,A)$ either ordering of a spectral pair of size
$N=kp$ in dimension three, $2\le k<p$. Let $1\le b<p$ be the degree of a chord
equation on $S$ over $K$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item One has $b\ge k+2$, $2s-1\le b$ and
\[
  kp\le bs(b-s+1)\le b\left\lfloor (b+1)^2/4\right\rfloor.
\]
Consequently $b+1\ge(4kp)^{1/3}$, and $b\ge2k$ if $p>k(2k-1)$.
The last degree bound holds at every odd prime for $k=2,3,4$.
\item If $S$ lies on a geometrically irreducible surface of degree $s'$ whose
leading form has a nonlinear geometric component, then
$kp\le s'\lceil b/2\rceil b$. On the elliptic quadric
$\Qd=\{(x,z,y):z^2-xy=\delta\}$, for $\delta$ a nonsquare, $d_A\ge\sqrt{kp}$.
\item A pure space curve of geometric degree $D$ contains at most $Db$ points
of $S$. An irreducible nonplanar curve contains at most $b(D-1)+1$.
Choosing the first opposite moment form shows that at fixed $k$ the number of
captured points is uniformly $o(p)$ on curves of bounded degree and on plane
sections of bounded-degree surfaces without geometric plane components.
\end{enumerate}
\end{theorem}

For Theorem~\ref{thm:polar}, translate the cone $F(z)=0$ to each
$a\in S$. The leading form of $F(z-a)$ is independent of $a$.
Cancellation among the translates therefore gives equations of smaller
degree, and evaluation in degrees below $s$ controls which leading terms
can occur. This produces a proper curve intersection on which the original
chord condition can be used a second time.

\begin{theorem}[Full normals and multiplier two]\label{thm:two}
Let $(S,A)$ be an intermediate spectral pair over an odd prime $p$.
A normal is called full when its counts belong to $\{0,p\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Each side has at most $k$ full normals. Opposite full normals cannot
annihilate one another at $k=2,3$. At $k=2$ neither side has a full normal.
\item Suppose $k=2$ and $p\ge5$. Every plane contains at most $(p+1)/2$ selected
points on either side. For $p\equiv1\pmod4$ the bound is $(p-1)/2$.
At least one side has a plane section of size at least five.
If $p\equiv3\pmod4$ and $p\ge101$, an injective pencil with $(p+1)/2$ balanced
normals has a projected point set centrally symmetric about its common center.
\item At $k=2$, writing $n_u(t)=|\{x\in S:u(x)=t\}|$,
\[
 \sum_{[u],t}(n_u(t)-2)^3=2p(p-2)(p-4)\equiv6\pmod {12}.
\]
If $p\equiv1\pmod4$ and $d_S\ge(p+1)/2$, some normal satisfies
$\sum_t(n_u(t)-2)^2\ge6p$.
\item At $k=2$ every chord equation on either side has degree at least six,
at least seven for $p\ge23$, and at least eight for $p\ge47$. Both moment
degrees are at most $\min\{(p+1)/2,p-1-\lceil p/5\rceil\}$.
\end{enumerate}
\end{theorem}

At multiplier two, Pullagurla excluded $p$-point plane sections for
$p\ge5$ \cite[Proposition~7]{Pullagurla}. Write $m=(p-1)/2$. For $p\ge11$,
Wu and Peng bounded the size of every plane section by
$2\lfloor(m+3)/2\rfloor$ \cite[Theorem~5]{WuPeng}.
Theorem~\ref{thm:two}(b) lowers this bound by two in both residue classes,
from $m+2$ to $m$ when $p\equiv1\pmod4$ and from $m+3$ to $m+1$ when
$p\equiv3\pmod4$. The bound $d_S,d_A\le m+1$ and stronger upper bounds
for large $p$ are also in \cite[Theorem~5]{WuPeng}. The lower bounds in
Theorem~\ref{thm:two}(d) apply to \emph{every} chord equation.

\begin{theorem}[Quadrics, ruled surfaces and spectra]\label{thm:surfaces}
Let $(S,A)$ be an intermediate spectral pair of size $kp$ in $\F_p^3$, with $p$ odd and $h=\min(k,p-k)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Suppose $S\subset\Qd$ with $\delta$ a nonsquare. Put $\gamma=\gcd(k,p-1)$. Let $I_p(n)$ be the largest
incidence count between $n$ distinct affine points and $n$ distinct affine
lines in $\F_p^2$. Then
\[
 2|D(A)|\le\gamma I_p(p+1),\qquad (k+1)(p-1)\le2\gamma I_p(p+1).
\]
Consequently $|S|$ and $|D(A)|$ are both $O(\gamma p^{4/3})$ by
\cite[Theorem~1, (3)]{Lewko}.
\item At $p=17,19$ no affine quadric contains an intermediate spectral set.
\item On a cylinder $y=f(x)$ with $2\le d=\deg f<p$, one has
$k\le2d^2\sqrt p$. On $z=xy+g(x)$, multiplier two is impossible for any
function $g$. For $3\le d=\deg g<p$,
\[
 k\le 1+\sqrt{\frac{2p}{p-2}}\,
                  \sqrt{p+(p-1)(d-3)\sqrt p}.
\]
Thus $k=O(\sqrt p)$ for $d=3$ and $k=O_d(p^{3/4})$ for fixed $d\ge4$.
On $z=x^2y$ and its affine equivalents, $k^2\le6p$.
On $z=a(x)y+g(x)$ with $\deg a\ge2$, degrees bounded by $D$,
$|a(\F_p)|>(p-1)/2$ and $g\notin\operatorname{span}\{1,x,a,xa\}$, one has
$k=O_D(p^{7/8})$. No intermediate spectral set is covered by at most
$p+1$ concurrent affine lines. This includes $x^{d-1}z=y^d$ for $d\ge2$.
\item Any two distinct spectra $S,S'$ for the same member $A$ satisfy
\[
                 |S\setminus S'|\ge1+\sqrt{kp/h}.
\]
This applies in particular to every distinct homothetic copy
$S'=\lambda S+c$, $\lambda\in\F_p^\times$.
\end{enumerate}
\end{theorem}

Peng and Wu proved $|S|=O(p^{3/2})$ on every affine quadric,
uniformly in $k$ \cite[Theorem~3]{PengWu}. On the elliptic model the
product identity of Appendix~\ref{sec:appB} turns the problem into one
about point-line incidences. For bounded $\gamma$, the estimate of
Stevens and de~Zeeuw \cite{Stevens} gives exponent $22/15$ and Lewko's
incidence theorem \cite{Lewko} gives $4/3$. The finite exclusions at
$17$ and $19$ use the graph of binary quadratics directly.

On the ruled surface $z=xy+g(x)$, each of the $p$ rulings carries
exactly $k$ points. Comparing two rulings leads to the divided
difference of $g$. For a polynomial of degree $3\le d<p$, two distinct rows
of this array differ by a polynomial of degree $d-2$. Applying the Weil bound
to the resulting character sums gives the exponent $3/4$ in
Theorem~\ref{thm:surfaces}(c) for every fixed $d\ge4$. A nonlinear
coefficient of $y$ also introduces dilations and requires a separate
argument in Section~\ref{sec:rules}.

Sections~\ref{sec:p2}--\ref{sec:p3} prove the polar bounds, and
Sections~\ref{sec:p4}--\ref{sec:low} treat multiplier two.
The proof at $17$ occupies Sections~\ref{sec:p5}--\ref{sec:p10}, with a
separate clique bound in Section~\ref{sec:p7}. Section~\ref{sec:p11}
studies multiplier five at $19$ and $31$. Sections~\ref{sec:p7}
and~\ref{sec:rules} prove Theorem~\ref{thm:surfaces}. The unrestricted
problem at $19$ and the exclusion of multiplier two over all odd prime
fields remain open.

\begingroup
\makeatletter
\renewcommand*\l@section{\vskip 3pt\@dottedtocline{1}{0pt}{1.65em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Fourier zeros, projection profiles and incidences}\label{sec:p1}

We regard $D(S)$ as a subset of the projective plane of the space containing $S$ and $Z_S,B_S$ as subsets of
its dual projective plane. Thus for $X\subset V$ the latter two sets lie in $\PP(V^*)$. A representative of a
projective normal may be scaled. Scaling permutes the levels of $n_u$. We also write $D_S=D(S)$. Write $f_S$
for the number of full normals. An injective pencil is a line $K_v$ of normals for which the projection along
$v$ has no repeated point.

Pair $V=\F_p^3$ with its dual. A spectrum $Y$ for $X$ makes $H=(\zeta^{y(x)})_{y\in Y,x\in X}$ square with
$HH^*=|X|I$, where $\zeta$ is a primitive $p$th root of unity. A translational tiling has a unique
representation $v=x+t$ at every $v\in V$. Put $n_u(t)=|\{x\in S:u(x)=t\}|$. The cyclotomic polynomial
$1+T+\cdots+T^{p-1}$ is irreducible by Eisenstein after shifting by one. Thus $\sum_tn_u(t)\zeta^t=0$
precisely when all counts agree. Such normals form $Z_S$, with complement $B_S$. Row and column orthogonality
give $D(Y)\subseteq Z_X$ and $D(X)\subseteq Z_Y$.

A tiling has $|X||T|=p^3$. Fourier transformation of the representation count gives
$\widehat{1_X}(u)\widehat{1_T}(u)=0$ for $u\ne0$. At $|X|=p$ some nonzero $u$ has $\widehat{1_T}(u)\ne0$ by
inversion, so $\langle u\rangle$ is a spectrum. At $|X|=p^2$ choose a difference $v$ of $T$. Each nonzero
$u\in v^\perp$ repeats a value on $T$ of size $p$, so the entire plane $v^\perp$ is a spectrum for $X$.
Conversely a nonsingleton spectral set has a Fourier zero and its size is divisible by $p$. Above $p^2$ every
direction is determined and Fourier inversion makes its spectrum the whole space. At $p^2$ there must be a
missing direction for the same reason, and the set tiles by the line in that direction. At $p$ any difference
of the spectrum exhibits a transversal to parallel planes, which tiles by the corresponding plane. Singletons
and the whole space satisfy both conditions. It remains to exclude multipliers $2\le k<p$.

Write $N=kp$, $r=p-k$, $h=\min(k,r)$, $Q=Q_0=p^2+p+1$, $P=N(N-1)$, $M=Nr$, $T=N(p^2-k)$. For a point $v$ of
either projective plane let $K_v$ be its annihilator line in the dual plane. On a projective line of normals
project $S$ to the quotient plane, with multiplicity $m(a)$ at $a$. The parallel classes are indexed by the
linear functionals $L_u$ on that plane. Counting the lines through $a$ gives
\begin{equation*}
\sum_{u\in K} n_u(L_u(a))=N+p\,m(a).
\end{equation*}
An all-balanced line would give $p\,m(a)=k$. Every projective line of directions also contains a chord of $S$,
by distributing $N>p$ points among $p$ planes. Thus $B_S$ and $Z_S$ are blocking sets in the sense that each
meets every projective line \cite{Blokhuis}. A plane with more than $p$ points would determine every one of
its directions, an all-balanced pencil for the partner. Every affine line with $a$ points belongs to a
balanced plane, so $a\le k$. Its $p+1$ planes have total size $N+pa\le k+p^2$, giving $a\le p-k$ by
integrality. Thus the plane cap is $p$, the line cap is $h$, and $h=1$ is impossible. Under the plane cap a
profile of constant nonzero residue is balanced, while a profile of constant zero residue has counts in
$\{0,p\}$.

Let $C_S(v)$ count ordered distinct chords in direction $v$, $e_S(u)=\sum_t(n_u(t)-k)^2$. Then
$e_S(u)=N(1-k)+\sum_{v\in K_u}C_S(v)$, and $0\le e_S\le M$ with equality at the upper endpoint exactly for
profiles in $\{0,p\}$. These are the full normals. Counting incidences and ordered pairs in the projective
plane gives
\begin{equation}\label{eq:p1}
\sum_u e_S(u)=T,\qquad \sum_{u\in K_v} e_S(u)=M+p C_S(v),\qquad |D(S)|\ge \frac{pQ_0P^2}{pP^2+Q_0\sum_u e_S(u)^2-T^2}.
\end{equation}
Indeed the incidence matrix has Gram matrix $pI+J$, so $\sum_v(M+pC_S(v))^2=p\sum e_S^2+T^2$. Apply
Cauchy--Schwarz on the support of $C_S$. At any $v\in B_{\rm opposite}$ the projection is injective and the
pencil budget is $M$. Every normal occurs in such a pencil by blocking. The normalized weights
$w_S(u)=e_S(u)/M$ have total $W=T/M$.

For $1\le j\le p-1$ define $P_{S,j}(u)=\sum_{x\in S}u(x)^j$. Put $d_S=\min\big(\{1\le j\le
p-2:P_{S,j}\ne0\}\cup\{p-1\}\big)$, with $p-1$ the sentinel when all lower forms vanish. A nonzero polynomial
in this range cannot vanish at every field point, by interpolation in each variable. We distinguish $d_S$ from
the cardinality defect $r=p-k$ and from the degree of the univariate interpolant $\red(n_u)\in\F_p[t]$ of
degree $<p$. The last degree is at most $p-1-d_S$, with equality wherever the first moment form is nonzero.

Write $d=d_S$. A nonconstant residue profile exists. Otherwise, on each line the projection identity gives
$k|K\cap Z_S|=0$ in the field, so there would be exactly one unbalanced point on each line. Neither a single
point nor two distinct points can have that property. For the degree-at-most-$(p-1)$ interpolant of $n_u\bmod
p$, the top coefficient is zero by its mass. Its coefficient in grade $p-1-j$ is $-P_{S,j}(u)$ for $1\le j\le
p-2$. Mixed moments below $d$ vanish by comparing coefficients, since factorials below $p$ are units. At an
evaluation with $P_{S,d}(u)\ne0$ the profile has exact degree $\rho =p-1-d$. Each residue then occurs at most
$\rho $ times. In sorted order the $i$th entry of both the counts and their complements $p-n_t$, indexed from
zero, is at least $\lfloor i/\rho \rfloor$. Summation gives $ph\ge(p^2/\rho -p)/2$, hence $d\le p-1-\lceil
p/(2h+1)\rceil$. The form vanishes on $Z_S$. A degree-$d$ form without rational line factors has at most
$1+(p+1)(d-1)$ rational zeros by counting through a zero. With a line factor taken at infinity the residual
affine polynomial has at most $p(d-1)$ affine zeros by the univariate root bound on slices. The factor itself
has at most $p$ balanced points. Thus $|Z_S|\le pd$.

For odd $k$ one needs $k$ to be a square modulo $p$. At $\pi=1-\zeta$, conjugation fixes the residue field and
$v_\pi(p)=p-1$ in the normalization $v_\pi(\pi)=1$. The quadratic Gauss sum $G=\sum_t\zeta^{t^2}$ has $G\bar
G=p$, by the bijection $(s,t)\mapsto(s-t,s+t)$. The equality $\det H\,\overline{\det H}=N^N$ makes $\det
H/G^N$ a local unit of norm-square $k^N$. Its reduction is a square and $N$ is odd. More generally if a prime
$\ell\mid k$ has even order modulo $p$, conjugation modulo $\ell$ in $\Z[\zeta]$ is a Frobenius power. This
ring modulo $\ell$ is reduced by separability of $T^p-1$. If $\ell\mid a\bar a$, then $\ell\mid a$. Iterating
on $a=\det H$ shows $N v_\ell(k)$ is even.

\section{Polars of translated chord cones}\label{sec:p2}

All components, degrees and evaluation kernels in this section are taken over $K=\overline{\F_p}$. The affine
caps extend to $K$ because two rational points determine a rational line, and three noncollinear rational
points determine a rational plane. We first record the intersection count which lets us use a chord equation
twice.

\subsection{Capture by a curve}

\begin{lemma}\label{lem:capture}
If $1\le b=\deg H<p$ and $H$ vanishes on $D(S)$, a nonlinear integral plane curve of degree $D$ contains at
most $bD$ points of $S$, and an integral nonplanar curve contains at most $b(D-1)+1$.
\end{lemma}

A hypersurface of degree $t$ cuts an integral projective curve of degree $D$ in length $tD$ unless it contains
the curve. A function in the $t$-th power of the maximal ideal at an isolated zero on the curve costs length
at least $t$ because the first $t$ successive quotients of its maximal-ideal filtration are nonzero by
Nakayama's lemma. We count affine points in projective closures. Points at infinity can only consume part of
the degree.

\textbf{Proof for a nonplanar component.} Put $T=S\cap E$ in the affine chart. The case of a curve at infinity
is empty. For $a\in T$, $H(z-a)|_E$ vanishes on $T$ and vanishes to order at least $b$ at $a$ in the
maximal-ideal sense above. If $|T|>b(D-1)+1$, the degree count forces this restriction to vanish identically
for every $a\in T$.

For $w\in E\setminus T$ in the affine chart, the reverse restriction $z\mapsto H(z-w)$ vanishes on $T$ by
homogeneity under sign and the first pass. It has a separate order-$b$ zero at $w$. These zeros cost more than
$bD$, so the restriction is again identically zero. Density gives $H(z-w)=0$ on $E\times E$.

The latter identity is impossible for a nonplanar curve. The irreducible product $E\times E$ forces a single
irreducible factor $P$ of $H$ to vanish on all differences. A linear factor puts $E$ in a plane. Otherwise
take a smooth affine $z\in E$ with nonzero tangent vector $v$. For every $w\in E$, differentiation in $z$
gives $P(z-w)=\partial_vP(z-w)=0$. Infinitely many distinct projective directions $[z-w]$ occur, since an
irreducible nonlinear curve cannot lie in finitely many lines through $z$. The polar is nonzero, since in
degree $<p$ a ternary form with a vanished directional derivative is binary in suitable coordinates, and a
nonlinear binary form splits over $K$. The two coprime plane forms have finite intersection. This is a
contradiction.

\textbf{Proof for a planar component.} Let its plane be $H_0$. If $T$ is collinear the bound follows from the
line-curve intersection, or from a singleton count. Otherwise $H_0$ is rational. Take it as height zero. From
an outside point $(c,t)$, $t\ne0$, the directions to $T$ in the chart of nonzero height are the image of $T$
by $z\mapsto(c-z)/t$. If $|T|>bD$, every image of the whole plane curve is a component of the same degree-$b$
direction equation.

An irreducible nonlinear affine plane curve of degree $D<p$ has at most $D$ affine scalar homotheties
preserving it, including translations in this group. A nonzero translation would preserve its irreducible
equation up to a scalar, which is one by the top part. Restricting to the translation direction, a polynomial
of degree $<p$ invariant under a unit translation is constant in that variable, by subtraction of its leading
term. This would give a union of lines. The map from the stabilizer to its nonzero scalar multipliers is
therefore injective, so the group is abelian. If it contains a multiplier $\lambda\ne1$, all members fix the
unique center of that homothety. In centered coordinates the curve equation has nonzero terms of at least two
different homogeneous degrees $r<s$, since a homogeneous binary equation splits. Every multiplier satisfies
$\lambda^{s-r}=1$, proving the count. Therefore each image component occurs for at most $D$ outside points,
and there are at most $\lfloor b/D\rfloor$ such components. This would leave at most $b$ outside points. There
are at least $N-p\ge p>b$, a contradiction.

For a planar component of degree $D\ge p$ its plane contains at most $p\le bD$ points. A line contributes at
most $h$. Sum over components, allowing repeated counting at intersections. Since $b\ge k+1>h$ by the factor
count of Appendix~\ref{sec:appA}, the resulting bound for a pure curve is $bD$. $\square$

For fixed $k$, Wu and Peng give $d_A=o(p)$ uniformly over intermediate spectral pairs \cite[Theorem~4]{WuPeng}. The form
$P_{A,d_A}$ is a chord equation on $S$ by Section~\ref{sec:p1}. Thus a curve of degree $D$ captures at most
$Dd_A=o(p)$ points for bounded $D$. A plane section of a surface without a plane component is a curve of
degree at most the surface degree, counted with multiplicities. This proves Theorem~\ref{thm:polar}(c),
including its assertion for smooth cubic surfaces.

\subsection{Canceling the leading terms of translates}

Take the squarefree part $F$ of the form. It still contains $D(S)$. For the proof let $b$ be this possibly
smaller degree. The lower bound $b\ge k+1$ proved in Appendix~\ref{sec:appA} applies. Equations over an
extension give equations of the same degree over the prime field by expanding coefficients in a field basis.
In particular any nonzero chord equation over the closure yields a nonzero prime-field chord equation of the
same homogeneous degree whenever a prime-field factor count is used. A translate $F(z-y_0)$, $y_0\in S$,
vanishes on $S$, including at $y_0$. Thus $s\le b$. The plane cap and $|S|>p$ imply $s\ge2$.

Put $a=s-1$. Evaluation on $S$ is injective on polynomials of degree at most $a$. Its dual is surjective.
Consequently we can choose weights $c_y\in K$ that annihilate all monomials in $y$ of degree $<a$ and
prescribe arbitrarily their sums on the degree-$a$ monomials. Each polynomial
\begin{equation*}
\sum_{y\in S}c_y F(z-y)
\end{equation*}
vanishes on $S$ and has degree at most $b-a$. Its top homogeneous part ranges through the span of all
order-$a$ partial derivatives of $F$. This follows by Taylor expansion, since factorials through $b<p$ are
units.

Those top parts have no common irreducible divisor. Euler's identity, iterated on each first derivative,
expresses it as a sum of monomials times order-$a$ derivatives, up to a nonzero scalar. A common divisor would
divide every first derivative, hence $F$ by Euler's identity again. An irreducible factor of the squarefree
$F$ cannot divide every first derivative. At least one of its own partials is nonzero of lower degree, and
reduction of the product rule modulo this factor gives a contradiction. Thus the affine system has no common
factor either, by taking leading homogeneous parts. In particular there is a nonzero equation of degree $\le
b-s+1$, giving $2s-1\le b$.

Fix a least-degree equation $G$. For each irreducible factor of $G$, the combinations above divisible by that
factor form a proper subspace. Over the infinite field $K$ we may avoid their finite union. The resulting
equation and $G$ are coprime. Their projective closures have no common surface component, including at
infinity because we homogenize in the actual degrees. B\'ezout puts $S$ on a union of projective curves of
total reduced degree at most
\begin{equation*}
L=s(b-s+1).
\end{equation*}

Lemma~\ref{lem:capture} and the line cap give $kp\le bL$. Reinstating multiplicities in the original form can
only increase this upper bound. The product $s(b-s+1)$ is at most $\lfloor(b+1)^2/4\rfloor$ for integral $s$.
At $b=2k-1$ the resulting bound is $(2k-1)k^2$, which is smaller than $kp$ whenever $p>k(2k-1)$. This proves
the surface and cube-root estimates in Theorem~\ref{thm:polar}(a).

\subsection{The middle polar at infinity}

The preceding cancellation uses the minimum degree of an equation on $S$. For a specified surface the
obstruction comes from its section at infinity. A nonlinear component of that section cannot support both
slots of the middle polar. This permits a second equation of degree at most half the chord degree, rounded up.

For a ternary degree-$b$ form $H$ put
\begin{equation*}
H_{i,j}(u,v)=[s^it^j]H(su+tv),\qquad i+j=b.
\end{equation*}

\textbf{Middle coefficient.} Suppose $1\le b<p$, $i=\lfloor b/2\rfloor,\ j=\lceil b/2\rceil$, and
$C\subset\mathbf P^2_K$ is an irreducible nonlinear curve of degree $c$. If $H_{i,j}$ vanishes on $C\times C$,
then $H=0$.

\emph{Proof.} On the diagonal the coefficient is $\binom bi H(u)$. For $H\ne0$, write $H=B^m L$, where $B$
defines $C$, $m\ge1$, and $B\nmid L$. In particular $2m\le cm\le b<p$, so $c<p$ follows whenever there is a
nonzero $H$ to consider.

We justify the ordinary tangent used below in positive characteristic. Take affine coordinates $x,y$ with
$B_y$ generically nonzero on $C$. Such coordinates exist since $c<p$ and a nonzero partial of $B$ has smaller
degree. At a smooth point there is a formal graph $y=f(x)$, obtained by solving successively for its
coefficients. On the function field the derivation with $D x=1$ has $D y=-B_x/B_y$. If $D^2 y=0$ identically,
then $D^j y=0$ for $2\le j<p$. At any regular graph point the Taylor coefficients through $p-1$ are these
derivatives divided by $j!$, as follows by differentiating the formal graph. The tangent line would have
contact at least $p$. Substitution in its degree-$c$ equation bounds this contact by $c<p$, since the curve is
not a line. Thus we can choose a graph point $u$ with nonzero quadratic coefficient and $L(u)\ne0$.

Move this point to $(0,0,1)$ and its tangent to $y=0$. A neighboring point is
$v=(\epsilon,\kappa\epsilon^2+O(\epsilon^3),1)$ with $\kappa\ne0$. If $\lambda=B_y(u)\ne0$, the affine
expansion of $B$ starts with $\lambda y-\lambda\kappa x^2$ up to terms of order $>2$ on the arc. Homogenizing
and substituting gives
\begin{equation*}
B(su+tv)=\lambda\kappa\,st(s+t)^{c-2}\epsilon^2+O(\epsilon^3).
\end{equation*}
Consequently the coefficient of $\epsilon^{2m}$ in $H(su+tv)$ is
$(\lambda\kappa)^mL(u)(st)^m(s+t)^{b-2m}$. Its $s^it^j$ coefficient is nonzero because $m\le i,j$ and $b<p$. This contradicts vanishing on the formal arc of $C\times C$. $\square$

\textbf{Evaluation lemma.} Let $H$ be a homogeneous chord equation on a finite set $S\subset\F_p^3$, with
$1\le b=\deg H<p$. Suppose every affine equation through $S$ of degree at most $j=\lceil b/2\rceil$ has its
highest homogeneous part vanishing on $C$ as above. Then $H=0$.

\emph{Proof.} For $t=i,j$ and $u\in C$, the functional taking a degree-$\le t$ polynomial to its degree-$t$
part evaluated at $u$ kills the evaluation kernel on $S$. It therefore equals a weighted sum of evaluations at
points of $S$, by extending a functional from the evaluation image. It kills every lower degree. Apply the two
functionals, with $u,v$, to $H(x-x')=0$ on $S^2$. Terms outside bidegree $(i,j)$ are killed on one side. The
result is exactly $(-1)^j H_{i,j}(u,v)=0$. The middle-coefficient argument applies. $\square$

\textbf{A second surface.} Suppose an irreducible affine equation $B=0$ of degree $s$ contains $S$, and the
top part of $B$ has a nonlinear geometric component. For every direction form of degree $1\le b<p$ on $S$,
there is an affine equation $G$ through $S$ of degree at most $\lceil b/2\rceil$ coprime to $B$.

\emph{Proof.} Otherwise all equations of that degree range are multiples of the irreducible $B$, so their top
parts vanish on the indicated component. The evaluation lemma gives a contradiction. The same proof shows that
the common locus at infinity of all the degree-range top parts cannot contain \emph{any} such nonlinear curve.
Irreducibility here and below is geometric unless qualified. $\square$

Intersecting the two coprime equations and applying Lemma~\ref{lem:capture} gives $N\le s'\lceil b/2\rceil b$ for the specified surface of degree $s'$.

\begin{lemma}\label{lem:difference}
Suppose $1\le b<p$, a degree-$b$ chord equation exists, $h\le b-1$, and $N>b(b-1)$. Every pure curve of degree
$D$ then contains at most $(b-1)D$ points of $S$.
\end{lemma}
\begin{proof}
Use the squarefree part $F$, of degree $e\le b$. For a nonlinear irreducible component $E$, write
$F_a(z)=F(z-a)$ for $a\in S$. If two restrictions to $E$ differ, their difference cuts out at most $(e-1)\deg
E$ selected points. If all restrictions equal the same nonzero function, its zero at each selected $a\in E$
costs length at least $e$, by using $F_a$ as representative. Hence at most $\deg E$ points occur.

It remains to consider a curve contained in every translated cone. For a planar nonlinear curve with three
noncollinear selected points its plane is rational. If $\deg E\ge p$ the plane cap suffices. Otherwise, from
each point outside the plane the projected curve is a component of the direction equation. The
scalar-homothety argument in Lemma~\ref{lem:capture} permits at most $\deg E$ centers per component, hence at
most $e$ outside points. There are at least $N-p\ge p>e$. Collinear selected points on a nonlinear plane curve
satisfy the required bound by intersection with their line.

For a nonplanar $E$, choose a smooth affine $z\in E$ outside the finitely many secant lines of $S$, and take a
nonzero tangent $v$ there. Assign each $a\in S$ to a geometric factor $G$ of $F$ whose translate contains $E$.
No linear factor is possible. The directions $[z-a]$ are distinct and obey $G(z-a)=\partial_v G(z-a)=0$. The
polar is nonzero because a vanished directional derivative in degree $<p$ would make $G$ binary and hence
geometrically split. The two plane equations are coprime, so the number of anchors is at most $\sum_G\deg
G(\deg G-1)\le b(b-1)$. This contradicts the hypothesis. Lines themselves obey the line cap. Summing over
components proves the lemma.
\end{proof}

On $\Qd$, the top form $z^2-xy$ is a smooth conic. If $N>b^2$, Lemma~\ref{lem:difference} applies to the
intersection of the quadric with the middle-polar equation just constructed. It gives
\[
 N\le 2\lceil b/2\rceil(b-1)\le b^2.
\]
This contradiction covers odd $b$ as well as even $b$. Taking $b=d_A$ proves the last assertion of Theorem~\ref{thm:polar}(b).

\section{Charging chords to rational line factors}\label{sec:p3}

A low-degree form can have many rational zeros by splitting into lines. Those lines also account for ordered
chords, and intersections of two factors then count the same chords twice. The overlap subtraction in
Appendix~\ref{sec:appA} retains the energy of each factor. The extra estimate below comes from examining two
parallel affine lines away from the factors.

It suffices to test $b=k+1<p$, using the bound in Appendix~\ref{sec:appA}, namely its $k+1$ bound. The case
$k=p-1$ is already impossible by the line cap. For $k=2,3,4$ use Appendix~\ref{sec:appA}'s $2k$ bound. Suppose
$k\ge5$. Let $l$ be the number of distinct rational line factors of the form. At a chord direction $v$ off all
these factors, any two parallel $v$-lines with occupancies $a,t$, the first at least two and the second
positive, satisfy $a+t\le b$. In their affine plane, differences between the lines give at least
$\min(p,a+t-1)$ transverse directions by Cauchy--Davenport, in addition to $v$. Their orientation is a
nonfactor line through $v$.

Take $a$ maximal. If $a\le b/2$, then $C_S(v)/N\le b/2-1$. Otherwise every other occupancy is at most $b-a$. The size-biased mean occupancy is at most
\begin{equation*}
(a/N)a+(1-a/N)(b-a)\le b/2,
\end{equation*}
since $a/N\le1/2$. Hence $C_S(v)/N\le S_0=\min(h-1,(b-2)/2)$ in both cases.

For precision, put $B(l)=l(p-1)-(r/p)\binom l2$ and $\delta=\sum_{K_u\text{ factor}}(1-e_S(u)/M)$. The overlap
count in Appendix~\ref{sec:appA} bounds the covered ordered chords divided by $N$ by
$B(l)-(r/p)(p-l+1)\delta$. If $z$ directions remain and their ordered chord count divided by $N$ is $A$, then
$A\le S_0z$. Summing \eqref{eq:p1} over these directions gives $rz+pA\le (b-l)(p^2-k-rl+r\delta)$, since no
factor line meets these directions, and an ordinary line meets the residual form in at most $b-l$ of them.
Eliminating $z$, the coefficient of $r\delta$ is nonpositive because $(b-l)S_0/(pS_0+r)<(p-l+1)/p$. Thus
\begin{equation}\label{eq:p2}
kp-1\le R(l)=B(l)+(b-l)\frac{S_0(p^2-k-rl)}{pS_0+r}.
\end{equation}
The coefficient of $l^2$ is $r(pS_0-r)/(2p(pS_0+r))\ge0$, since $h\ge2$ and $b\ge4$. The maximum is at $0$ or $b$.

At $l=0$ increase $S_0$ to $(k-1)/2$. The numerator of the strict inequality $kp-1>R(0)$, after multiplication by $p(k-1)+2r$, is
\begin{equation*}
(kp-1)(p(k-1)+2r)-(k^2-1)(p^2-k)
      =r((k+1)r+k-1)>0.
\end{equation*}
At $l=b$, $R(b)-(kp-1)=r(1-k(k+1)/(2p))$. Theorem~\ref{thm:polar}(a) gives $p\le(k+1)(k+2)^2/(4k)<k(k+1)/2$,
using $(k+2)^2<2k^2$ for $k\ge5$. Both endpoints fail. $\square$

For a finite prime one can sharpen \eqref{eq:p2} without rounding its line occupancy. Given the largest
occupancy $a$, set $c=\min(a,b-a)$. There must be another occupied line, so $c\ge1$. Write $kp-a=qc+t$, $0\le
t<c$. Convexity of $x(x-1)$ bounds the ordered chord count by
\begin{equation*}
a(a-1)+q c(c-1)+t(t-1).
\end{equation*}
Indeed moving a point from a smaller positive occupancy to a larger one short of $c$ increases this sum.
Maximize over $2\le a\le h$ with $c\ge1$, divide by $kp$, and substitute the result for $S_0$ in
\eqref{eq:p2}. The elimination of $\delta$ there holds for every such capacity at every $b<p$.

The argument at $k=2,3,4$ is given in Appendix~\ref{sec:appA}, which also recovers the $2k$ bound of Peng and
Wu \cite[Theorem~2]{PengWu}. This completes Theorem~\ref{thm:polar}(a).

\section{Full normals and two-point layers}\label{sec:p4}

A full normal concentrates the entire energy of a projection pencil at a single point. Each such pencil forces
a line factor of the first moment form, while the multiplicity at that point measures the remaining freedom.
At multiplier two the same concentration forces two opposing full layers to meet in an impossible flag.

\textbf{Multiplicity at a normal.} Suppose $S$ occupies $a$ levels of $u$ and $d=d_S$. The multiplicity of
$P_{S,d}$ at $[u]$ is at least $\max(0,d-a+1)$. In particular, there are at most $k$ full normals.

For a transverse monomial $m$ of degree $j\le d-a$, multiplication by the degree-$(a-1)$ Lagrange indicator of
a layer shows that its layer sum is zero by the mixed moment conditions. In the Taylor expansion of $P_{S,d}$
about $u$, each degree-$j$ term is a linear combination of these layer sums weighted by the level to the power
$d-j$. This proves the multiplicity assertion.

For a full normal $u$, let $s_u=|K_u\cap B_{\rm opposite}|\ge1$. The $s_u$ resulting injective pencils for $S$
carry their entire energy $M$ at $u$. All other points are balanced. The moment form vanishes at all points on
each such pencil, including $u$, so each is a line factor. These lines are distinct across full normals. Let
$L=\sum s_u$ and remove one copy of each line from the form. At $u$, the residual degree is $d-L$ and its
multiplicity is at least $d-k+1-s_u$. Since a nonzero polynomial's multiplicity cannot exceed its degree,
$L-s_u\le k-1$. The other full points contribute at least one each to this sum. This proves the bound.

\textbf{Incident full normals.} At $k=2$ or $3$, $p\ge5$, it is impossible to have full normals $u\in V^*$ of $X$ and $v\in V$ of $Y$ with $u(v)=0$.

Choose coordinates $u=e_3^*,v=e_1$. Since $v\in B_Y$, projection along $v$ is injective on $X$. Its $p$-point
layers are thus $(f_i(t),t,i)$, one point for each $t\in\F_p$ and each of the $k$ occupied levels $i$.
Likewise the layers of $Y$ are $(j,s,g_j(s))$. In this ordering every $p$-by-$p$ block of the character matrix
is a common Fourier matrix $(\zeta^{st})$ with two diagonal phase factors. For distinct block rows $j,j'$, put
$U_i=H_{ji}H_{j'i}^*/p$. Each $U_i$ is a unitary matrix over $\mathbb Q(\zeta_p)$, its determinant is a $p$-th
root of unity (the common Fourier determinants cancel), and orthogonality says $\sum_i U_i=0$.

At $k=2$, two opposite matrices of odd size have opposite determinants, which cannot both be $p$-th roots. At
$k=3$, right multiplication by the inverse of the last unitary gives $I+A+B=0$. Unitarity of $B=-I-A$ gives
$A+A^*=-I$, hence $A^2+A+I=0$. The polynomial is irreducible over $\mathbb Q(\zeta_p)$, since adjoining a
primitive cube root gives degree $\varphi(3p)/\varphi(p)=2$. A space admitting this action has even dimension
over $\mathbb Q(\zeta_p)$, whereas its dimension is $p$. This proves the proposition. At $k=2$ even one full
normal $u$ is impossible. One full layer is a $p$-arc. Each direction accounts for at most $(p-1)/2$ of its
pairs, so at least $p$ directions on $K_u$ are balanced for the other side. The line cannot be all balanced.
Modulo $p$ the pointwise projection identity makes the single remaining profile identically zero, hence full.
This gives precisely the incident flag just excluded. At $p=3$ the line cap already excludes the multiplier.

\textbf{Two-point layers.} At $k=2$, an injective pencil has at most $m+1$ balanced normals, where
$m=(p-1)/2$. Every affine plane of either member has at most $m+1$ points.

There are no full normals by the preceding argument. On an injective pencil with $z$ balanced normals, each
unbalanced normal has a nonconstant residue profile with local first moment index $j\le p-2$. If $z>j$, the
restricted binary moment form of degree $j$ has more roots than its degree, so it vanishes at the unbalanced
normal too. Thus $z\le j$ there. Such a normal exists by \eqref{eq:p1}, so in particular $z\le p-2$. For $z\ge
m+2$, the local energy inequality of Appendix~\ref{sec:appA} gives $e\ge 2p(z-m)$ at each unbalanced point.
The injective pencil budget in \eqref{eq:p1} then requires $(z-m)(p+1-z)\le p-2$. On $[m+2,p-1]$ this concave
quadratic is at least its endpoint value $p-1$, a contradiction.

In odd characteristic an affine planar arc of $n\ge3$ points determines at least $n$ directions. From each
point it sees $n-1$. If these were all the directions, the polynomials $G_P(w)=\prod_{R\ne P}[w,R-P]$, using
the two-dimensional determinant, would all be scalar multiples $c_P G$ of the same squarefree polynomial. For
$P\ne Q$, take the derivative transverse to $w=Q-P$. The vanishing factors for $P,Q$ have opposite signs. All
other factors agree there since $[Q-P,R-P]=[Q-P,R-Q]$. Thus $c_P=-c_Q$ for every pair, impossible on three
points. A plane containing at least three points has an unbalanced normal for that member, hence defines an
injective pencil for the partner. Its section directions are all balanced points of that pencil. This proves
the plane cap.

\textbf{An all-prime third-moment constraint.} For a set $S$ of $kp$ points write $L_3$ for its number of
unordered collinear triples and $T_3(u)=\sum_t(n_u(t)-k)^3$. In three dimensions,
\begin{equation*}
\sum_u T_3(u)=N(N-1)(N-2)+6pL_3-3(k-1)T-pQ_0 k(k-1)(k-2).
\end{equation*}
Indeed a noncollinear triple lies in one affine plane and a collinear triple in $p+1$. Expand $6\binom{n}{3}$
at $n=k+(n-k)$, sum over the $pQ_0$ planes, and apply \eqref{eq:p1}. For $k=2$, $L_3=0$ and this gives
\begin{equation*}
\sum_u T_3(u)=2p(p-2)(p-4)\equiv6\pmod {12}.
\end{equation*}
Each $T_3(u)$ is divisible by six since $a^3\equiv a\bmod6$ and the centered profile sums to zero. Thus
\textbf{an odd number of normals have $T_3(u)\equiv6\bmod12$}.

There is an extra restriction when $p\equiv1\bmod4$ and $d_S\ge(p+1)/2$. At least one normal has
$e_S(u)\ge6p$. For its proof take any normal, write $a(t)=n_u(t)-2$ and let $c=(\chi*a)/p$, where $\chi$ is
the quadratic character extended by zero and the convolution is additive. This is integral since
$\chi(t-x)\equiv(t-x)^{(p-1)/2}\bmod p$ and every moment through $(p-1)/2$ vanishes. The character is even at
these primes. Its convolution square is $p\mathbf{1}_{\{0\}}-\mathbf{1}$, since $\sum_t\chi(t-i)\chi(t-j)=-1$
for $i\ne j$ by the ratio substitution. As $\sum a=0$, this gives $a=\chi*c$, $\sum c=0$, and $e_S(u)=p\sum
c_i^2$.

Expand $\sum_t(\sum_i c_i\chi(t-i))^3$ modulo four. Single-index terms vanish. Terms with three distinct
indices vanish modulo four since their coefficient is six and the character product is nonzero at $p-3$
inputs, an even number. For a pair $i\ne j$, $\sum_t\chi(t-i)^2\chi(t-j)=-\chi(i-j)$. Evenness of $\chi$
combines the two ordered terms into $-3\chi(i-j)c_ic_j(c_i+c_j)$. The integer $c_ic_j(c_i+c_j)$ is even, so
the sign of the character does not affect its residue modulo four. Consequently
\begin{equation*}
T_3(u)\equiv\sum_{i<j}c_ic_j(c_i+c_j)
                  =-\sum_i c_i^3\pmod4.
\end{equation*}
At a normal with $T_3(u)\equiv6\bmod12$ the right side is nonzero modulo four. Some $|c_i|\ge2$, since
otherwise $c_i^3=c_i$ and $\sum c_i=0$. An integer vector of zero sum with such an entry has squared norm at
least six. This proves the energy claim.

To bound the global moment degree at $k=2$, put $m=(p-1)/2$. The blocking set $B_A$ has at least $p+1$ points
by counting incident lines. Hence some $v\in B_A$ gives a pencil on which $P_{S,d_S}$ is not identically zero.
On this injective pencil at most $d_S$ normals are balanced. Every unbalanced normal costs at least
$2p(d_S-m)$ if $d_S>m$, by the local energy inequality in Appendix~\ref{sec:appA}. Thus $(p+1-d_S)(d_S-m)\le
p-2$. On $m+2\le d_S\le p-2$ the concave product is at least $p-1$, a contradiction. The occupancy
interpolation bound gives the other upper bound $p-1-\lceil p/5\rceil$. At $p=3$ the line cap is one, which
excludes the pair at once.

\subsection{The common center of an endpoint pencil}

The budget at the endpoint $(p+1)/2$ leaves at least three profiles with the smallest positive energy. Their
leading two coefficients locate the same point in the quotient plane. Reflection about that point propagates
symmetries from the smallest profiles to the remaining ones.

Suppose $p\equiv1\bmod4$, $m=(p-1)/2$, and an injective projection has $\eta=|K_v\cap Z_S|=m+1$ balanced
normals. There are $\nu =m+1$ unbalanced directions. Put one balanced direction at infinity and let the
unbalanced forms be $L_i=x+s_i y$. For the coefficient $c_{ij}$ of $t^j$ in the reduced polynomial of the
$i$-th count, the pointwise incidence identity of Section~\ref{sec:p1} gives
\begin{equation}\label{eq:center2}
\sum_i c_{ij}s_i^k=0\quad(0\le k\le j,\ j>0).
\end{equation}
The polynomials have degree at most $p-1$, so the identity on the field grid is formal and the relevant
binomial coefficients are units. Distinct Vandermonde columns give degree at most $\rho =\nu -2=m-1$. For
$1\le j\le \rho $, set $w_i=1/\prod_{\ell\ne i}(s_i-s_\ell)$. The entire nullspace in \eqref{eq:center2}
consists of $c_{ij}=w_i A_j(s_i)$, $\deg A_j\le \rho -j$. This follows by taking the leading coefficient in
Lagrange interpolation and comparing dimensions. For the corresponding argument at $p=11$ see Ferguson and Iosevich
\cite[Lemma~8.4]{FergusonIosevich}. Here we combine these coefficient
relations with the integer energy of the whole pencil.

Write $a=n-2$ on a profile and $\chi(0)=0$ for the quadratic character. The vector $\beta_t=p^{-1}\sum_x
a_x\chi(t-x)$ is integral. Indeed $\chi(z)\equiv z^m$ and $\sum a_x x^j=0\bmod p$ for $0\le j\le m$, by $\deg
a\le m-1$. The character has sum zero and autocorrelation $p\delta_0-1$ (off the diagonal, divide one linear
factor by the other). Since $\chi(-1)=1$,
\begin{equation*}
\sum\beta=0,\qquad a_t=\sum_x\beta_x\chi(t-x),\qquad e=p\sum\beta_x^2=2pE.
\end{equation*}
Here $E$ is a positive integer on an unbalanced profile, since $\sum\beta_x^2\equiv\sum\beta_x\bmod 2$. The pencil budget \eqref{eq:p1} gives $\sum E=p-2=2\nu -3$. At least three profiles have $E=1$. Each has $\beta=\mathbf1_{\{a\}}-\mathbf1_{\{a'\}}$, $a\ne a'$, so its coefficient of degree $\rho $ is $-m(a-a')\ne0$. Thus $c_{i\rho }$ is a common nonzero scalar times $w_i$ on \textbf{every} unbalanced direction. For $p\ge13$, $c_{i,\rho -1}/c_{i\rho }$ is affine linear in $s_i$ by \eqref{eq:center2}. All centers $-c_{i,\rho -1}/(\rho  c_{i\rho })$ are evaluations of the forms $L_i$ at a single quotient point. Translate that point to the origin. For a unit-energy profile its center is $(a+a')/2$, and its deviation is odd about that center. The exception $p=5$ already has empty global degree interval $4\le d\le3$ by the degree bounds just proved. At $\rho =1$ the second coefficient is a constant term and the positive-grade proof of the center formula does not apply.

\subsection{Counting the profiles that are odd about the center}

Let $l$ count the unit-energy profiles. At any even $j>0$ with $\rho -j<l$, their $l$ zero coefficients make
$A_j=0$ identically. Thus every profile has $\sum_x\beta_x x^{2k}=0\bmod p$ for $2k\le l,\ 2k<m$, including
$k=0$. For positive $k$ this is the vanishing coefficient in grade $m-2k$. If $l\ge m$, there is at most one
nonunit profile already. Otherwise, whenever $E\le\lfloor l/2\rfloor$, the positive and negative multisets of
squared positions of $\beta$ coincide. Each has size $B=\sum_{\beta_x>0}\beta_x\le E$, and the first $B$ power
sums agree, so Newton's identities apply. Consequently $\beta$ is odd and $a$ is odd. Then $|a|\le2$ by
nonnegativity at both $t$ and $-t$, and $a(0)=0$. Hence $e<4p$, so this profile actually has $E=1$.

If $4\le l<m$, the excess above two at the nonunit profiles gives
\begin{equation*}
(\nu -l)(\lfloor l/2\rfloor-1)\le \sum_{E>1}(E-2)=l-3.
\end{equation*}
There are at most two nonunit profiles (at most one for even $l$). This conclusion holds for $l\ge m$ as well.
Symmetrize the projected multiset about the origin, adding its reflection with multiplicity. All but at most
two of its count profiles are identically four. By \eqref{eq:center2}, applied to this multiset, all its
profiles are constant modulo $p$ because at each positive grade any two distinct powers are independent.

In fact each symmetrized profile is identically four over the integers. Its counts $n(t)+n(-t)$ are at most
$p+1$ and sum to $4p$. A constant residue other than zero or one has a unique lift and must equal four.
Residue zero would confine the support of the original $n$ to four levels, impossible for a nonzero polynomial
of degree at most $m-1$ at $p\ge13$. Residue one requires three levels lifted to $p+1$, including zero by
parity there. On these levels both summands must attain $(p+1)/2$. The other levels form reflected pairs of
total one. Thus $\sum n(t)^2=3((p+1)/2)^2+(p-3)/2\equiv-3/4\ne0$, although $\deg n^2\le p-3$. This proves the
assertion. Now every profile at the origin has count two, contradicting $2(p+1)=2p+p\,m(0)$. We have excluded
$l\ge4$.

\subsection{The case of three unit energies}

All other $\nu -3$ profiles have $E=2$. Their vectors have two positive sites and two negative sites, all
distinct and of weight one in absolute value. In centered coordinates $M_j=\sum_x\beta_x x^j$ satisfies
$M_1\ne0,\ M_2=0$. Dilation $x\mapsto u x$ of the sites, accompanied by multiplication of $\beta$ by
$\chi(u)$, dilates the profile and changes $M_1$ by $u\chi(u)$. This is a permutation of the nonzero field
elements since $\gcd(m+1,2m)=1$. We can normalize $M_1=1$ separately for cataloguing each profile. Center
values and the vanishing of a specified coefficient survive this normalization.

At 17 the entire list is as follows. For positive sites $a,a'$, the negative pair is uniquely specified by sum
$a+a'-1$ and sum of squares $a^2+(a')^2$. Try the $\binom{17}{2}=136$ positive pairs, require disjoint
negative sites consisting of two distinct elements, and retain nonnegative counts. The quadratic coefficient
of the reduced profile equals $-\sum_t n(t)t^{14}\bmod17$.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Positive sites & Negative sites & Center value & Quadratic coefficient \\
\midrule
$0,16$ & $4,11$ & 3 & 2 \\
$4,16$ & $5,14$ & 6 & 0 \\
\bottomrule
\end{tabularx}
\end{center}

The sum of deviations at the common center must be $-2$ or 15, according as the center is outside or inside
the simple projection. The three unit profiles contribute zero. If $k$ of the six other center values are six,
their total deviation is $6+3k$, hence $k=3$. The quadratic coefficient now vanishes at six slopes, the three
unit profiles and those three sixes. But $A_2$ has degree at most $7-2=5$. It would vanish everywhere,
contrary to the other three entries. This excludes all nine-direction pencils at $17$, by an integer
calculation.

For the other primes up to 97 the same normalization gives the following full list of center values, retaining
multiplicity. At 13 it is $2,2$. At 29 it is $1$. At 41 it is $6$. At $37,53,61,73,89,97$ it is empty. The
test consists solely of the pair calculation above and the $p$ character values of each remaining record. At
$13,29,41$ the corresponding sums of deviations are $0,-12,72$, respectively. None belongs to $\{-2,p-2\}$.

A uniform estimate finishes the prime range. Given four distinct sites $a_i$ and their two positive and two
negative signs, put $\epsilon_i$ equal to the opposite sign of the coefficient in $\beta$. Nonnegativity would
force
\begin{equation*}
\prod_{i=1}^4(1+\epsilon_i\chi(t-a_i))=0
\end{equation*}
for every $t$. Otherwise all four signs away from the support are adverse (giving occupancy $-2$), or all
three remaining signs at a support site are adverse (giving $-1$). Summing the expanded product gives at least
$p+1-10\sqrt p$. The linear sums vanish. The six pair terms total $+2$ by autocorrelation. Each of four cubic
sums has absolute value at most $2\sqrt p$, and the quartic sum has absolute value at most $2\sqrt p+1$. These
estimates follow by counting the points of the smooth completion of $v^2=\prod(t-a_i)$ for three or four
distinct roots. It has respectively one or two rational points at infinity. The quartic changes to a smooth
cubic by $t=a_i+1/u,\ v=w/u^2$.

Here is the degree argument for the elliptic estimate used in this count. On the smooth cubic use a rational
origin and write $\pi$ for Frobenius. Degrees of endomorphisms, with degree zero for the zero map, obey the
parallelogram identity. Indeed the divisor of $x(P)-x(Q)$ on the product has zeros on the diagonal and
antidiagonal and double poles on the two origin fibers, as follows from the degree-two $x$-map with the point
at infinity as origin. The resulting line bundle identity pulled back by $(f,g)$ gives
$\deg(f+g)+\deg(f-g)=2\deg f+2\deg g$, including constant maps by pullback of line bundles. Now $\deg\pi=p$
and $\deg(\pi-1)=\#E(\F_p)$, since its differential is $-1$ and its kernel consists of the rational points.
Translation identifies the fibers. Thus $\deg(a+\nu \pi)=a^2+(p+1-\#E(\F_p))a\nu +p\nu ^2$ for integral $a,\nu
$. Nonnegativity on rational slopes bounds the absolute value of the middle coefficient by $2\sqrt p$. For
$p\ge101$ the displayed product has positive sum and an energy-two profile is impossible.

This completes the endpoint exclusion for $p\equiv1\bmod4$. For $p\equiv3\bmod4$, $p\ge7$, \eqref{eq:center2}
and the unit leading coefficient still give a common center whenever $\eta =m+1$. Inverting the character
transform introduces the scalar $\chi(-1)$, which can be absorbed in the sign of $\beta$. Reflection now makes
the unit deviation even, and its midpoint value can be $2$ plus or minus $2$.

There is a further restriction in this latter class. For $p\ge101$ the four-sign estimate excludes $E=2$
irrespective of $\chi(-1)$, so $l\ge4$. For $l<m$, the odd grades $m-2k>0$, $2k\le l$, vanish by the $l$ even
unit profiles. As before the squared positions prove that $\beta$ is odd whenever $E\le\lfloor l/2\rfloor$.
This time such a profile is even. Each profile which is not even thus uses at least $\lfloor l/2\rfloor-1$ of
the excess $\sum_{E>1}(E-2)=l-3$. There are at most two of them. If $l\ge m$ the conclusion is immediate.
Subtract the reflection of the projected set. At most two directions of this signed multiset have a nonzero
profile. Equation \eqref{eq:center2} makes each such profile constant modulo $p$. It is zero at the origin and
its absolute values are less than $p$. All its line sums therefore vanish over the integers. The incidence
identity recovers the zero multiset. Thus an endpoint projection at these primes must be centrally symmetric
about the common center.

\subsection{Why a plane cap of four is impossible on both sides}

At cap four the third centered moment reduces to the difference of two histogram counts. It can therefore be
used to bound the square of each local energy before summing over directions. In this subsection $\sigma$
denotes the histogram statistic. $s$ continues to denote the minimum surface degree.

Fix an unordered chord of $Y$. Each of the other $2p-2$ points belongs to exactly one of the $p+1$ planes
through its affine line, since the cap excludes a third point on the line. At plane cap four, at least $p-1$
planes contain another point. Thus at most two of the planes have a balanced normal. Conversely each balanced
normal accounts for exactly $p$ unordered chords, one in each plane. It follows that

\begin{equation}\label{eq:hist7}
|D(X)|\le |Z_Y|\le \frac2p\binom{2p}{2}=4p-2.
\end{equation}

For $X$ put $Q=p^2+p+1$, $A=2p(2p-1)$, $T=\sum_u e_u$, and $V_2=\sum_u e_u^2$, summing over all projective
normals. Write $C(w)$ for the number of \textbf{ordered} distinct pairs of direction $w$. Each ordered pair
belongs to a common level for $p+1$ normals. For a pencil $K_w$ it does so for one normal, with $p$ extra when
its direction is $w$. Hence

\begin{equation*}
\sum_w C(w)=A,\quad T=(p+1)A-2pQ=2p(p^2-2),\quad
 \sum_{u\in K_w}e_u=M+pC(w).
\end{equation*}

Two distinct normals have exactly one common pencil and a single normal is in $p+1$ pencils. Squaring and
summing gives $\sum_w(M+pC(w))^2=T^2+pV_2$. Solving and substituting $M=2p(p-2)$ gives

\begin{equation}\label{eq:hist8}
\sum_w C(w)^2=\frac{V_2}{p}
 +\frac{T^2-QM^2-2MpA}{p^2}
 =\frac{V_2}{p}-4p(p-1)(p-4).
\end{equation}

Let $a_i$ count the levels of size $i$ for a single normal, $0\le i\le4$, and put $\sigma =a_4-a_0$. For
$x=n-2$ on a level, $\sum x=0$, $\sum x^2=e$, and $\sum(x^3-x)=6\sigma $. Since $6\binom n3=x^3+3x^2+2x$ and
every triple is coplanar in exactly one affine plane,

\begin{equation}\label{eq:hist9}
S_3:=\sum_u \sigma _u=\binom{2p}{3}-T/2
 =\frac{p(p-2)(p-4)}{3}.
\end{equation}

The pointwise inequality needed here is

\begin{equation}\label{eq:hist10}
\boxed{e^2\le4p\,e-12p\,\sigma }.
\end{equation}

Indeed $a_1-a_3=2\sigma $, $e=4(a_0+a_4)+a_1+a_3$, and $4p-e=3(a_1+a_3)+4a_2$. Thus $e\le4p$, which proves
\eqref{eq:hist10} when $\sigma \le0$. For $\sigma >0$ we have $e\ge6\sigma $, $4p-e\ge6\sigma $, and $3\sigma
\le p$ from $a_4\ge \sigma $, $a_1\ge2\sigma $. Therefore

\begin{equation*}
e(4p-e)-6\sigma (4p-6\sigma )=(e-6\sigma )(4p-6\sigma -e)\ge0,\qquad
 6\sigma (4p-6\sigma )\ge12p\,\sigma.
\end{equation*}

Combining \eqref{eq:hist8}--\eqref{eq:hist10} gives $\sum C(w)^2\le4T-12S_3-4p(p-1)(p-4)=44p^2-64p$.
Cauchy--Schwarz gives $|D(X)|\sum C(w)^2\ge A^2$. For $p\ge11$ the difference between the threshold required
by \eqref{eq:hist7} and this upper bound is

\begin{equation*}
\frac{A^2}{4p-2}-(44p^2-64p)
 =2p(2p^2-23p+32)>0.
\end{equation*}

The quadratic equals $21$ at $11$ and increases thereafter. This proves the contradiction without enumerating histograms.

The two smaller primes also have a Cauchy--Schwarz contradiction. At $p=5$, the half-field bound gives plane
cap three, so $\sum_t n(t)^2\le3\sum_t n(t)=6p$ and $e\le2p$. At $p=7$ the moment bounds of
Sections~\ref{sec:p1} and~\ref{sec:p4} give $d=4>m=3$, so the local energy lemma makes each $e$ a multiple of
14. Plane cap four implies $e<4p=28$, since equality would require every level to have size zero or four,
incompatible with total 14. Thus $e\le2p$ here as well. Using $V_2\le2pT$ in \eqref{eq:hist8} gives
respectively $\sum C^2\le380,812$. These are strictly below $A^2/(4p-2)=450,1274$. This also specifies exactly
where additional information enters at the boundary primes. $\square$

\section{Excluding small chord degrees at multiplier two}\label{sec:low}

For $p\le13$ the small-field closures apply \cite{Aten,Fallon,FergusonIosevich,PengWu}. At $p\ge19$ suppose
there is a chord form of degree at most five. Multiplication by a linear form if needed gives a quintic. The
two polar surfaces have total intersection degree at most $\lfloor 6^2/4\rfloor=9$. Since $2p>20$,
Lemma~\ref{lem:difference} limits their intersection to $36$ points, whereas $2p\ge38$. At $17$ the
independent quintic argument is given in Section~\ref{sec:p10}. This proves the first degree floor in
Theorem~\ref{thm:two}(d).

\subsection{A sextic forces two coprime cubics}

For $p\ge17$ the quintic exclusion makes any sextic direction form squarefree. The possibility of a sextic
over $K$ gives one over $\F_p$ by linear algebra. Lemma~\ref{lem:difference} gives the cap $5D$ on a curve of
degree $D$, since $2p>30$. We show that a sextic forces two coprime cubics on $S$. Throughout this argument
put $c_{\rm pl}=p-1-\lfloor p/3\rfloor$, the pencil bound of Appendix~\ref{sec:appA} and a plane cap by the
half-field bound. Write $F_{i,j}$ for the bidegree polar of $F$.

\textbf{Excluding a quadric.} We give an argument independent of the affine-quadric classification. Choose a
rational quadratic equation $B$, possible by linear algebra on $S$ even if the original coefficients are
geometric. It is geometrically irreducible since two planes contain at most $2c_{\rm pl}<2p$ points. Any
equation through $S$ of degree at most three outside the principal ideal $(B)$ would give a proper
intersection of total curve degree at most six, hence at most 30 points by the curve bound. Thus all equations
through degree three must be multiples of $B$. If its top part $Q$ is an irreducible conic, the middle-polar
lemma already gives a contradiction.

For the remaining types use the middle contraction including multiplicity. In bidegree $(3,3)$,
\begin{equation*}
F_{3,3}(u,v)\in(Q(u),Q(v)).
\end{equation*}
Indeed any linear functional on ternary cubics annihilating the cubic multiples of $Q$ descends to an
evaluation weight on $S$ killing all degrees below three. This follows by taking it on the cubic top parts of
affine polynomials, since the evaluation kernel through degree three consists of multiples of $B$. Contract
$F(x-x')$ with any two such weights. The resulting middle tensor is zero in the product of the two cubic
quotients, which is exactly the displayed ideal membership at this bidegree. Specializing $v=u$ shows
$Q\mid\binom63 F$, ruling out a repeated line by square-freeness.

If $Q$ is a pair of distinct lines, their intersection $P$ is rational because $Q$ is rational. In geometric
coordinates put $Q=XY$. Both $X,Y$ divide $F$. Now set $u=(0,y,z),\ v=(x',0,z')$. For a monomial $X^\beta
Y^\gamma Z^{6-\beta-\gamma}$ with $\beta,\gamma\le3$, its middle coefficient is
$\binom{6-\beta-\gamma}{3-\gamma}(x')^\beta y^\gamma z^{3-\gamma}(z')^{3-\beta}$.
These are distinct monomials with unit coefficients. Ideal membership forces all of them to be absent. Every
remaining monomial therefore has $\beta+\gamma\ge5$, so $F$ has multiplicity at least five at $P$. Every
rational projective line through $P$ other than a factor contains at most two distinct zeros of $F$. Every
corresponding affine plane contains at most two points of $S$, since three points of a cap give a triangle
with three directions. The $p$ parallel planes thus all have exactly two points.

If six rational factor lines pass through $P$, $F$ is binary in a rational coordinate system. Project along
$P$, use the line cap to obtain at least $p$ points, and select a noncollinear $p$-set. It has at most six
directions, contradicting the planar direction bound in Appendix~\ref{sec:appA}. Otherwise at most five
orientations in the resulting pencil of normals on $S$ can be unbalanced. We verify the contradiction here. In
the quotient plane represent each line-count profile by a univariate polynomial of degree below $p$ modulo
$p$. At a quotient point of multiplicity $m$, the pencil count gives the sum $2p+pm$. Hence the sum is the
zero polynomial in its two coordinates, by univariate interpolation in each coordinate. Some normal is
unbalanced by Fourier inversion, and its polynomial is nonconstant since its integer counts are all below $p$.
If the largest profile degree is $j>0$, the top term gives a nontrivial dependence of at most five distinct
binary $j$-th powers. Any $j+1$ or fewer are independent by the Vandermonde determinant in the slopes and the
unit binomial coefficients for $j<p$ (choose an affine chart containing these slopes). Thus $j\le3$. A
nonconstant profile of degree at most three has each residue at most three times. Filling residues in
increasing order, for $p=3m+r,\ 0\le r<3$, their integer sum is at least $3m(m-1)/2+mr\ge p(p-3)/6>2p$ for
$p\ge17$. This contradicts the cardinality and excludes the last possible quadric.

\textbf{Cubic equations.} Let $c$ be the dimension of the affine degree-$\le3$ evaluation kernel on $S$. Since
there are no quadrics, taking cubic top parts embeds this kernel into ternary cubics. The vectors of cubic
moments of all weights on $S$ annihilating degree-$\le2$ evaluations have codimension $c$ in the
ten-dimensional cubic dual. Indeed their annihilator consists exactly of cubic forms whose evaluation can be
represented in degree at most two. Contract $F(x-x')$ with two such weights. Only bidegree $(3,3)$ survives,
and its matrix pairs two subspaces of codimension $c$ to zero. Its rank is at most $2c$, by restricting first
the source and then the target. This matrix has the rank of the middle differential pairing of $F$, since the
row and column factorials are units.

The middle rank is at least three. First, $F$ has no linear differential annihilator. Otherwise it has a
rational one by linear algebra, and since $6<p$, in adapted coordinates $F$ is binary. Project $S$ along the
omitted direction. Its image has at least $p$ points by the line cap, is noncollinear by full affine span, and
has at most six directions. Select $p$ points including a noncollinear triple. A noncollinear planar $p$-set
determines at least $(p+3)/2>6$ directions by the elementary planar direction bound of
Appendix~\ref{sec:appA}.

For completeness let $h_t'$ be the dimension of the degree-$t$ part of the differential algebra
$K[\partial_1,\partial_2,\partial_3]/\operatorname{Ann}(F)$. The pairing into the sixth derivatives is perfect
in complementary degrees because some monomial derivative detects each nonzero derivative polynomial of the
remaining degree when $6<p$. Thus $h_5'=h_1'=3$ and $h_3'$ is the middle rank. If $h_t'\le2$ at $t\ge2$, then
$h_{t+1}'\le2$. To see this use the monomials outside an initial ideal as a basis, obtained by row reduction
in each degree. A surviving monomial has every divisor surviving. With only two allowed monomials of degree
$t$, a degree-$t+1$ monomial of support two must be their least common multiple, and support three is
impossible. Two pure powers among the allowed monomials cannot generate such a mixed successor when $t\ge2$.
If there is at most one pure power, there is at most one pure successor. This proves the assertion and rules
out $h_3'\le2$. Therefore $c\ge2$.

\textbf{Coprimality.} Take two independent equations. They have degree exactly three. If their greatest common
divisor is a plane, the points outside it lie in an intersection of two coprime quadrics. The curve bound
limits these by $5\cdot4=20$, whereas $2p-c_{\rm pl}>20$. If the common divisor is a quadric, the remaining
two independent affine linear equations put at most two points outside that quadric. There is at least one
outside point by the quadric exclusion above. Multiply the quadratic equation by at most one affine linear
separator to isolate one such point on $S$. The sum of this polynomial on $S$ is nonzero. But all polynomials
through degree three sum to zero on $S$, since the moment-degree bound at multiplier two is at least six, with
unit multinomial coefficients. This excludes the common quadric, including if it is reducible. A common cubic
would make the equations proportional. The argument also applies to geometric coefficients. The coprime cubics
now give $2p\le 5\cdot9=45$, proving the theorem. $\square$

At $p=17,19$ the last test reads $34,38\le45$. The small middle rank in a pairing of the two first forms
requires \emph{both} first forms to have degree six. It cannot be assigned to an arbitrary sextic through one
direction set. The cubic-rank argument uses the pairing valid for that arbitrary form.

The cubic dimensions in the two residual cases have useful upper bounds. In the intersection of the two
projectivized cubics, let $D_0$ be the degree sum of the distinct curve components on which all cubics through
$S$ vanish. The other components can be cut by a cubic. Hence $2p\le5D_0+3(9-D_0)$, giving $D_0\ge4,6$
respectively. A general plane avoids $S$ and cuts the fixed reduced curves in $D_0$ distinct points. For this
assertion avoid their finitely many singular points and intersections, and the planes containing a tangent at
a smooth point. The latter family has dimension at most two, one for the point and one for the planes
containing its tangent line, in the three-dimensional space of planes. Also avoid containing any component of
the original intersection. The two plane cubics then have finite intersection, so no four of the $D_0$ points
lie on a line. Restricting all cubics through $S$ to this plane is injective, since a kernel element would be
the plane equation times a quadric through $S$. Any four or six of these points impose that many independent
conditions on plane cubics. To separate one from up to five others, group the others by their line through it,
with group sizes at most two. Pad with dummy singletons to six and pair positions three apart in the
consecutive-group ordering. Each real pair or singleton can be covered by a line avoiding the chosen point.
The product of at most three lines separates it. Thus the cubic dimension is at most $10-4=6$ and $10-6=4$,
respectively.

\subsection{A septic at the last possible prime}

For $p\ge47$ it remains to rule out a septic. Its squarefree part must have degree seven, and
Lemma~\ref{lem:difference} bounds curve capture by $6D$. The two polar surfaces give $2p\le6s(8-s)\le96$,
excluding $p\ge53$. At $47$ the minimum surface degree is four because $6\cdot3\cdot5=90<94$. To discard the
remaining four points of slack, we use the length of the intersection of two plane quartics after a third
quartic is imposed.

At 47 use the full system $V$ of homogeneous projective quartics through $S$. The higher-polar construction of
Section~\ref{sec:p2} supplies two coprime members. Moreover $\dim V\ge3$. As in the cubic-rank argument a
binary septic would project to a noncollinear planar $p$-set with at most seven directions. For an essential
ternary septic, degree-three differential rank at most two would give degree-six rank at most two by the
monomial argument there, contradicting rank three in degree one. All cubic coefficient functionals can be
represented on $S$ since $s=4$. Thus the third-derivative quartics in the proof of the higher-polar
construction of Section~\ref{sec:p2} have at least three independent top parts.

Let $D_0$ now denote the degree sum of components of the two quartics fixed by all of $V$. The others can be
cut by degree four, so $94\le6D_0+4(16-D_0)$, or $D_0\ge15$. In a general plane as above these give $D_0$
distinct points, and restriction of $V$ is injective because the plane avoids $S$ and there is no cubic
through $S$.

We show that a third plane quartic independent of the two coprime ones can vanish at at most \textbf{13}
distinct points of their intersection. Choose a line at infinity avoiding the finite plane intersection. In
its affine chart the algebra of the two quartics has dimension 16 and associated graded algebra
$K[x,y]/(b_1,b_2)$ for their coprime binary quartic top parts. For the latter assertion, any cancellation of
highest terms in $U B_1+V'B_2$ comes from a multiple of the top relation $(b_2,-b_1)$. Subtract the same
multiple of $(B_2,-B_1)$ and continue in lower degree. The Hilbert series of the resulting graded quotient is
$(1+t+t^2+t^3)^2$. This argument also shows that a degree-$\le4$ member of the affine ideal is a constant
linear combination of the two quartics.

In the graded quotient, a nonzero homogeneous class $f$ of degree $r<6$ cannot satisfy $xf=yf=0$. Indeed write
$xf=U b_1+V'b_2,\ yf=W b_1+Z b_2$ for homogeneous representatives. The syzygy with coefficients $yU-xW,\
yV'-xZ$ must be zero coefficientwise, since each degree is $r-2<4$ and $b_1,b_2$ are coprime. Thus $x$ divides
$U,V'$ and cancellation gives $f=0$ in the quotient, a contradiction. Consequently the affine ideal generated
by a nonzero class of filtration degree at most four has dimension at least three. Starting with its nonzero
leading class, multiply successively by a choice of $x$ or $y$ to obtain nonzero classes at two successive
higher degrees. The lifted elements have distinct filtration degrees. The third independent quartic has such a
nonzero class. Imposing it reduces the affine algebra length from 16 to at most 13, bounding the number of
distinct common zeros. Applied to the general plane, this gives $D_0\le13$, contradicting $D_0\ge15$.
$\square$

Together with the half-field and interpolation estimates, these exclusions complete Theorem~\ref{thm:two}.

\section{A short pencil at seventeen}\label{sec:p5}

For the rest of the finite-field argument the two sides must pass the same tests in both orders. We first
dispose of full normals at multiplier six. A pencil with few admissible directions determines the geometry of
every section of its orientation.

\textbf{Five directions.} A noncollinear subset of $\F_{17}^2$ determining at most five directions has at most five points.

Normalize any triangle to $(0,0),(1,0),(0,1)$. Its directions are $0,-1,\infty$. Enlarge the direction set to
size five and try all $\binom{15}{2}=105$ choices for the remaining directions. Retain every point joined to
the triangle only in allowed directions. In each list enumerate its subsets in increasing lexicographic order,
adding a point only if all chords to previously added points are allowed. A branch whose length plus remaining
list size cannot improve the maximum can be discarded. The largest set, counting the triangle, has size five.
The verifier's planar enumeration implements this recurrence without an arc restriction. Four corners
$(\pm1,\pm1)$ and the origin already give five points in \textbf{four} directions. Thus a five-point
noncollinear layer at $k=5$ is a genuine obstruction to extending the short-pencil argument verbatim.

\textbf{The five-point exception over all prime fields of odd order $p\ge5$.} A noncollinear five-point set
with at most four directions is affinely equivalent to $\{0,\pm e_1,\pm e_2\}$. By the arc argument of
Section~\ref{sec:p4} some line contains three points. Four on one line and one off it would give five
directions, so take exactly three on the horizontal axis at abscissas $J$. Write the other points as
$(a,s),(b,t)$ with $st\ne0$. Each sees three distinct transverse directions to the axis, and the two triples
must agree. Thus $(J-a)/s=(J-b)/t$. If $s=t$, a nonzero translation would preserve a three-element subset of
the prime field, which is impossible. Otherwise $j\mapsto b+(t/s)(j-a)$ preserves $J$, and its unique fixed
point is the abscissa where the line through the two off-axis points meets the axis. Their mutual direction is
among the three transverse directions, so this fixed point belongs to $J$. The other two abscissas must be
interchanged, forcing $t/s=-1$. About the fixed point the four other points form two opposite pairs.
Conversely the two coordinate directions and the two diagonals are precisely the four directions of this set.

The six-point assertion of the five-direction lemma also depends on the field. When $p\equiv1\pmod3$ and
$\lambda\ne1$ is a cube root of unity, take the four axis points with abscissas $0,1,\lambda,\lambda^2$ and
the two off-axis points $(0,1),(0,\lambda)$. Their directions are horizontal, vertical and the three slopes in
$-\langle\lambda\rangle$. Thus five directions can support six noncollinear points at other primes.

\textbf{The six-point sections.} If a size-$102$ spectral pair existed at 17, neither member would have a full
normal, and every chord form on either side would have degree at least ten.

Suppose $K$ has $q=|D(Y)\cap K|\le5$. Every section of its orientation has size at most six by the
five-direction lemma and the line cap. Since the 17 sizes sum to 102, every section is a six-point line. Their
directions are among these $q$ points.

If $X$ has a full normal $u$, one of its 17-point layers is noncollinear and determines at least ten
directions by Appendix~\ref{sec:appA}'s planar direction lemma. For each repeating scalar projection of the
layer, Appendix~\ref{sec:appA}'s Fourier-minor lemma gives a distinct pencil through $u$ with at most five
balanced normals for $X$, hence at most five directions of $Y$. Thus there are at least ten families of 17
six-point lines partitioning $Y$. Lines from different families are distinct because their orientations
intersect only at $u$, which is missing from $D(Y)$. Fix one family. Each line of any other family meets six
distinct lines of the first in selected points. Two of the six are parallel by the five-direction bound.
Charge the transversal to such a pair. Two distinct transversals charged to the same pair lie in its plane.
The original parallel lines supply 12 points, the first transversal supplies four more, and the second
supplies at least three more. This exceeds the plane cap 17. Hence each pair receives at most one charge.
There would be $9\cdot17>\binom{17}{2}$ charges. Symmetry excludes full normals on both sides.

Now suppose a degree-nine form contains $D(Y)$. Smaller degrees can be increased to nine by multiplying by a
form. If the short $K$ above existed, group its 17 lines by their directions. In a group of size $t$ their
bases in the quotient by their common direction form an arc, since three collinear bases put 18 selected
points in a plane. They determine at least $t-1$ directions. Each forces a linear factor because two parallel
six-point lines give at least twelve chord directions in their plane by Cauchy--Davenport. It is a different
orientation from $K$, since the lines are in different $K$-sections. Factors from two groups meet $K$ at
different points. This gives at least $17-q\ge12$ distinct factors. Consequently $q_K\ge6$ on every line under
the degree-nine hypothesis.

The absence of a full normal of $X$ gives $q_K\le17-1-\lfloor17/7\rfloor=14$ by Appendix~\ref{sec:appA}'s
reduced-profile/rich-direction bound. Off factor lines $q_K\le9$. Write $n=|D(Y)|$. Counting incidences and ordered pairs on lines as in \eqref{eq:pA5} gives
\begin{equation*}
\sum_K(q_K-6)(q_K-9)=n^2-[1+(6+9-1)18]n+54\cdot307
                 \ \ge\ 2303/4.
\end{equation*}
At most nine terms are positive, each at most $8\cdot5$, for an upper bound of 360. This contradiction proves the degree assertion.

\section{Profile energies and mixed moment degrees at seventeen}\label{sec:p6}

Fix $p=17$ and $m=8$. At an unbalanced normal the leading scalar moment controls the energy in its pencil. We
first enumerate univariate polynomials with a possible integer lift, and then charge each pencil to the energy
of the opposite normal. The latter step retains the possibility that the two moment degrees differ.

\subsection{Univariate profiles and pencil partitions}

The reduced polynomial of $n_u(t)\bmod p$ has degree at most $\rho =16-d_S$. At a point with
$P_{S,d_S}(u)\ne0$ its degree is exactly $\rho $. This follows from $[t^{p-1-j}]n_u=-P_{S,j}(u)$ for $1\le
j\le p-2$. Constant residues give balanced or full profiles by the plane cap and total mass. For positive
exact degree $j\ge2$, translate the input to cancel the $t^{j-1}$ term. Input dilations reduce the leading
coefficient to representatives of the $j$-th-power cosets. Enumerate every lower coefficient, including the
constant. Degree one needs just the polynomial $t+c$ up to dilation. For its least residues $v_i$, a lift
exists precisely when $L=(kp-\sum v_i)/p$ is an integer with $0\le L\le\#\{i:v_i=0\}$. Choose $L$ zeros to
raise to $p$. Its energy is
\begin{equation*}
e=\sum_i(v_i-k)^2+Lp(p-2k).
\end{equation*}
If the value at the centered origin is required, either possible lift of that zero is tested. The C scanner
enumerates degrees through seven. Each output shift replaces the first two raw sums $S_1,S_2$ by $S_1+p-p
h_{p-1}$, $S_2+2S_1+p-p^2h_{p-1}$, using the old sums and the current top-residue count. Direct enumeration of
all unnormalized linear and quadratic polynomials gives the same records at all five test primes.

For $d_S>8$, all positive energies are multiples of 34 by Appendix~\ref{sec:appA}'s local lemma. Write
$z_S=e_S/34,\ H=M/34=k(17-k)/2,\ W=T/M=(289-k)/(17-k)$, and $w_S=z_S/H$. A full point has $z_S=H$. Other
positive weights are taken from the univariate table. On an injective pencil their sum is $H$. If the maximal
reduced degree on the pencil is $j>0$, at least $j+2$ profiles have this exact degree. Indeed the quotient
incidence identity is
\begin{equation}\label{eq:p3}
\sum_{u\in K}n_u(L_u(a))=kp+p\,1_U(a)
        \qquad(a\in\F_p^2)
\end{equation}
for the projected set $U$. Reduction modulo $p$ gives a relation of binary powers in grade $j$. Any $j+1$
distinct powers are independent by Vandermonde. The same relation holds for a noninjective pencil with the
corresponding multiplicity in place of $1_U$.

For each $j\le \rho $, form all nondecreasing lists of positive weights of degrees $\le j$, of sum $H$, length
at most $p$, with at least $j+2$ weights available in exact degree $j$. The length bound follows because each
pencil has a balanced point. These lists give necessary conditions. On an injective pencil a full point
has weight $H$ and exhausts the sum, so all other weights vanish. Call an injective pencil \textbf{ordinary} when $j=\rho $. All other injective
pencils are line factors of $P_{S,d_S}$, including the full pencils. There are at most $d_S$ exceptional
pencils. If there were no ordinary injective pencil, the blocking set $B_{\rm opposite}$ would have at most
$d_S<p+1$ points. A point outside such a set has $p+1$ lines through it, so it cannot be blocking.

\subsection{Weighted pencil inequalities}

For any function $\phi$ with $\phi(0)=0$, interchanging two finite sums gives
\begin{equation}\label{eq:p4}
\sum_u\phi(z_X(u))=
       \sum_{v\in B_Y}w_Y(v)\sum_{u\in K_v}\phi(z_X(u)).
\end{equation}
For each $u\in B_X$ the incident $Y$-weights sum to one by \eqref{eq:p1}. In particular the total $Y$-weight
of injective pencils containing an $X$-full point is \textbf{exactly $f$}, the number of full points of $X$.
Each such pencil contains just one full point, and the pencils incident with that point have total opposite
weight one.

Write $d=d_X,D=d_Y,f=f_X,F=f_Y$. Among ordinary nonfull lists on the $X$ side let $a_o,b_o,V_o$ be the minimum
length, maximum length and maximum sum of squared entries. Over all nonfull lists define $a,b,V$ in the same
way, and let $m_-,m_+$ be the minimum and maximum individual weights. Write $m'_+$ for the opposite maximum.
Since the injective pencils cover all points, every nonfull unbalanced point is represented. The total
opposite weight of exceptional pencils is at most
\begin{equation*}
E=\min\left(W,\,\min(d,F)+(d-\min(d,F))m'_+/H\right).
\end{equation*}
Discard $E<f$. With $B=|B_X|$, $U_X=\sum z_X^2$, apply \eqref{eq:p4} to support size and squares, splitting off the full pencils, to get
\begin{equation}\label{eq:p5}
\begin{split}
 B&\ge\max\{ f+(W-f)H/m_+,\ f+(W-f)a_o-(E-f)(a_o-a)\},\\
 B&\le\min\{ f+(W-f)H/m_-,\ f+(W-f)b_o+(E-f)(b-b_o)\},\\
 U_X&\le U^*=\min\{fH^2+(W-f)H m_+,\
             fH^2+(W-f)V_o+(E-f)(V-V_o)\}.
\end{split}
\end{equation}
The first term in each expression also follows by summing over individual points. Cauchy--Schwarz on the
nonfull points gives $B\ge f+((W-f)H)^2/(U^*-fH^2)$ when the denominator is positive.

Insert $34^2\lfloor U^*\rfloor$ in \eqref{eq:p1} to obtain the rounded-up lower bound $L_X$ on $|D(X)|$. A
nonpositive variance denominator at an upper bound is infeasible. Put $\theta=\min(D,f)+(D-\min(D,f))m_+/H$.
The line-factor incidence estimate in Appendix~\ref{sec:appA} gives
\begin{equation}\label{eq:p6}
|D(X)|\le\min\{17D,\,DW+(18-D)\theta-17(N-1)/(p-k)\}.
\end{equation}
The factor weight sum of the opposite degree-$D$ form is at most $\theta$. Check \eqref{eq:p5} and
\eqref{eq:p6} in both orders, with integer ceilings/floors, and $B\le307-L_Y$ since $D(Y)\subset Z_X$.

The range for $f$ is $0\le f\le k$ by the full-normal multiplicity bound. A full normal implies $d\le k-1+8$
by Appendix~\ref{sec:appA}'s full-layer lemma. Two imply $d\le 2k-2$. The following test sharpens the second
restriction.

\subsection{Two full normals at multipliers eight and nine}

Let $I,J$ be their occupied level sets. The $k$-by-$k$ intersection counts have row and column sums 17 and
entries at most $h$. Interpolation on $I$ isolates a row at degree $k-1$. Its entries $m_j$ annihilate all
powers $j^a$ with $a<d-k+1$. If $d\ge2k-4$, every row is therefore among
\begin{equation}\label{eq:p7}
m_j=\left[\frac{A+Bj+Cj^2}{\prod_{v\in J,\ v\ne j}(j-v)}\right]_{17}.
\end{equation}
For $d=2k-4$, the tests are $a=0,\ldots,k-4$. The displayed three-dimensional subspace satisfies them by
Lagrange interpolation, since $a+2\le k-2$, and is the full nullspace by the Vandermonde rank $k-3$. Higher
$d$ only adds tests. The entry cap is below 17, so its residue fixes its integer value.

Enumerate $J$ up to $j\mapsto aj+b$, $a\ne0$, which preserves the tests. Try the $17^3$ triples in
\eqref{eq:p7}, keeping rows of sum 17 and maximum at most $h$. Try every multiset of $k$ surviving rows,
allowing repetitions, and test column sums. Row order does not affect these sums.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
$k$ & Orbits of $J$ & Largest row list & Orbits admitting the column sums \\
\midrule
8 & 95 & 7 & 0 \\
9 & 95 & 2 & 0 \\
\bottomrule
\end{tabularx}
\end{center}

Thus $f\le1$ for $d\ge12$ at eight, and for $d\ge14$ at nine. Omitting further consistency conditions on $I$ only enlarges the search.

\subsection{Degree-pair results}

The initial lower bounds are the size-$102$ full-normal obstruction at six and Theorem~\ref{thm:polar}(a) at
$8,9,10,12$. For the upper bounds use Appendix~\ref{sec:appA}'s first moment lemma
$d\le16-\lceil17/(2h+1)\rceil$, or the absence of a low positive profile degree. Some nonconstant residue
profile always exists. At $k=12$ there are no linear or quadratic profiles of mass $204$, even allowing lifts.
This gives $d\le13$, contrary to $d\ge14$. At $6,10$ a linear profile is impossible, since its residues have
mass $8\cdot17$ and the one zero permits only $9\cdot17$ after lifting.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l>{\hsize=.8\hsize\linewidth=\hsize}>{\raggedright\arraybackslash}X>{\hsize=1.2\hsize\linewidth=\hsize}>{\raggedright\arraybackslash}X@{}}
\toprule
$k$ & Degrees tested on each side & Unordered degree pairs passing \eqref{eq:p5}, \eqref{eq:p6} and the support tests \\
\midrule
6 & $10,\ldots,14$, $f=F=0$ & $(10,10),(13,13)$ \\
8 & $10,\ldots,15$ & none \\
9 & $11,\ldots,15$ & none \\
10 & $12,\ldots,14$ & none \\
\bottomrule
\end{tabularx}
\end{center}

For each unordered degree pair the verifier tests every ordered choice of the two full counts, including both
choices on the diagonal, and rejects a degree with no ordinary list.

\textbf{Eliminating $(10,10)$ at six.} Here $H=33,\ W=283/11$. The ordinary lists have length at least eight
and squared sum at most 389. The exceptional lists have length at least four and squared sum at most 279. No
weight exceeds 19. Write $w$ for the opposite weight of exceptional pencils. Then $w\le10\cdot19/33$ and
$B_X\ge8W-4w$, hence $B_X\ge183$. Using $U_X\le389W$ in \eqref{eq:p1} gives $|D(X)|\ge123$, so $B_X\le184$ by
symmetry. Now $w\ge(8W-184)/4$. Keeping the lower square budget on exceptional pencils gives
\begin{equation*}
U_X\le389W-110w\le 103487/11.
\end{equation*}
Equation \eqref{eq:p1} now yields $|D(X)|\ge129$, incompatible with $|B_Y|\ge183$ in a plane of 307 points.

\textbf{Eliminating $(13,13)$ at six.} An ordinary injective pencil has one of the following cubic weight
lists. Every listed entry must belong to an exact cubic because five terms are required in top grade.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Weights & Minimum sum of the five centered profile values \\
\midrule
$6,6,6,6,9$ & 60 \\
$6,6,6,7,8$ & 52 \\
$6,6,7,7,7$ & 43 \\
\bottomrule
\end{tabularx}
\end{center}

Choose coordinates $L_i=x+s_i y$ for the five distinct unbalanced forms (choose infinity outside the five).
Let $a_i,b_i$ be their cubic and quadratic coefficients. Equation \eqref{eq:p3} gives $\sum a_i L_i^3=\sum b_i
L_i^2=0$. The first kernel has dimension one, with all $a_i\ne0$. The second has dimension two with basis
$(a_i)$ and $(s_i a_i)$, by the cubic equations and Vandermonde. Thus $b_i/a_i=A+B s_i$. At
$(x,y)=(-A/3,-B/3)$, all five inputs equal their centering values $-b_i/(3a_i)$. The centered cubic
enumeration gives minimum values $14,5,5,4$ at weights $6,7,8,9$. But \eqref{eq:p3} requires the sum at this
point to be $102-13\cdot6=24$ or $41$. All three minima exceed 41. This completes the exclusion of 102 points.

\textbf{Odd and upper multipliers.} The nonzero squares modulo 17 are $1,2,4,8,9,13,15,16$. The determinant
argument of de Launey and Peng--Wu, recalled in Section~\ref{sec:p1} \cite{DeLauney,PengWu}, therefore
excludes the odd multipliers $3,5,7,11$. For $k=13,14,15,16$, Theorem~\ref{thm:polar}(a) gives lower degrees
$15,16,17,18$, respectively, whereas Section~\ref{sec:p1} gives upper degrees $14,13,12,10$. The line cap
$h=1$ also excludes $k=16$. No classification at a different prime is used here.

For $k=12$, the normalized profile enumeration excludes nonconstant profiles of degree one or two, giving
$d_S\le13$. Thus $b\ge k+2$ together with the respective upper bounds gives a separate exclusion at every
$k=12,\ldots,16$. Pullagurla's Corollary~4(1) already excludes $k=11,\ldots,16$ \cite{Pullagurla}. Its simpler
condition $2r^3\le p^2$ alone covers $k=12,\ldots,16$.

\subsection{Initial degree ranges at multipliers two and four}

At size 34, $b=4$ would give $34\le4\lfloor25/4\rfloor=24$ by Theorem~\ref{thm:polar}(a). Both degrees are at
least five. The profile enumeration at cap nine gives minimum nonconstant degree six (see the four triples
below), hence each pencil has at least eight unbalanced profiles by \eqref{eq:p3}. If $d\ge10$, each costs at
least 68 by Appendix~\ref{sec:appA}, exceeding 510 on an injective pencil. Thus $d\le9$. Suppose one member
$S$ has $d=9$. Its plane cap is nine by the half-field pencil bound. The enumeration of nonconstant profiles
of degree at most seven, mass 34 and cap nine gives the following triples of degree, energy and largest entry.
\begin{equation*}
(6,68,6),\quad(7,34,4),\quad(7,68,6),\quad(7,102,8).
\end{equation*}
Summing the third moment over affine planes gives an additional congruence.

For a nonconstant profile write $a_t=n_t-2$, and let $\chi$ be the quadratic character with $\chi(0)=0$. The
vector $c=(\chi*a)/17$ is integral since $\chi(t-x)\equiv(t-x)^8\bmod17$ and all moments through degree eight
vanish. It has sum zero, $a=\chi*c$, and $\sum c_t^2=e/17\le6$. Indeed at 17 the character is even and its
autocorrelation equals 16 at zero and $-1$ elsewhere. At a nonzero shift the character-ratio map counts each
nontrivial argument once after omitting the vanishing term, giving $-1$. Convolution and the zero sum give the
two identities.

The positive and negative parts of $c$ each have mass at most three since $\sum|c_t|\le\sum c_t^2\le6$.
Normalize one positive index to 0 and one negative index to 1 by an affine input change. Scaling the argument
can change the sign of $\chi$, so try both signs in reconstructing $n$. Enumerate both multisets of the
remaining at most two indices with repetition, keeping disjoint supports and square norm at most six. The
resulting third sums are classified by the local first moment index $j$ and $e/34$.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
$(j,e/34)$ & Values of $\sum_t(n_t-2)^3$ \\
\midrule
$(9,1)$ & 0 \\
$(9,2)$ & 60, 108 \\
$(10,2)$ & 84, 96 \\
$(9,3)$ & 276 \\
\bottomrule
\end{tabularx}
\end{center}

Every value is divisible by 12. On the other hand all triples of $S$ are noncollinear and each lies in exactly
one affine plane. With $x=n_t-2$, $6\binom{n_t}{3}=x^3+3x^2+2x$. Sum this over all planes and use
\eqref{eq:p1} to get
\begin{equation*}
\sum_{u,t}(n_t-2)^3=6\binom{34}{3}-3\cdot34(289-2)=6630
          \equiv6\pmod {12}.
\end{equation*}
Thus $5\le d_X,d_Y\le8$. The unique plane through a noncollinear triple gives the displayed integer total.

At size 68, Appendix~\ref{sec:appA} gives $d\ge8$. No positive profile of degrees one through three exists at
mass 68, giving $d\le12$. At $d=12$ there is no full normal since $12>k-1+8$. Every injective pencil has
maximal reduced degree four, so \eqref{eq:p3} requires at least six positive quartic entries. Their weights
are at least four, so the budget of 26 permits at most six positive entries. Equation \eqref{eq:p4}, applied
to the support indicator, now gives $B=6W=6\cdot285/13$, which is not an integer. Here \eqref{eq:p4} uses the
opposite weights $e/M$ as real rational numbers and does not require a degree hypothesis on the opposite side.
Consequently $8\le d_X,d_Y\le11$.

\section{Planar arcs and simultaneous pencil equations}\label{sec:p8}

An allowed direction set $A\subset\PP^1$ means that every difference direction is in $A$. A direction in $A$
need not occur. Write $0,\ldots,16$ for the slopes and 17 for infinity, and encode $A$ by $\sum_{s\in A}2^s$.
For a projective orbit use its least mask. The table gives \textbf{every orbit} for each indicated size and
its maximum arc size (no three collinear). The entries within a cell are mask/maximum.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Allowed directions & Orbit representatives and exact maxima \\
\midrule
5 & 31/4, 47/4, 55/4, 79/4 \\
6 & 63/4, 95/4, 119/4, 159/4, 183/6, 187/4, 287/4, 343/4, 559/4, 633/4 \\
7 & 127/5, 191/6, 223/5, 319/5, 351/5, 375/5, 381/5, 575/5, 635/5, 815/5 \\
8 & 255/6, 383/6, 447/6, 479/6, 639/5, 703/6, 751/6, 763/5, 765/6, 831/5, 879/6, 887/5, 891/5, 943/5, 951/6, 1501/8, 1879/5 \\
9 & 511/6, 767/6, 895/6, 959/6, 991/6, 1407/6, 1503/8, 1663/6, 1727/6, 1787/9, 1887/6, 1903/6, 1911/5, 2687/6, 2799/6, 3695/8, 5099/6 \\
\bottomrule
\end{tabularx}
\end{center}

For four through eleven allowed directions the successive maxima under line cap four are $5,5,8,8,9,9,12,12$.
The last bound will matter even for a quotient of a space cap. The exceptional mask 1501 is projectively
equivalent to the eight nonzero square slopes.

\textbf{Completeness of the planar calculation.} Enumerate invertible two-by-two matrices up to their first
nonzero entry being 1, acting on the 18 directions. There are 4896. For every yet-unmarked mask mark its whole
orbit. For each stabilizer orbit of allowed anchor directions, put the first two points at $(0,0),(1,s)$ or
$(0,0),(0,1)$ by translation and scalar dilation. Keep all remaining points whose joins to both anchors are
allowed. Edges join admissible pairs. Extend a clique by a point precisely if no line through it is at
capacity. Remove candidates on any newly saturated line. Color the candidate graph greedily in independent
sets. On a prefix using $j$ colors no continuation has more than $j$ new points. Process vertices in reverse
coloring order, deleting each processed vertex from the current list. Induction on the list covers every
admissible extension. Collinear sets give the starting bound equal to the line cap. No choice of a shape or
stabilizer excludes an unexamined anchor. The enumeration checks the sums of orbit cardinalities against
$\binom{18}q$.

\textbf{Simultaneous profiles.} Fix an injective projection of $S$ along
$v$ and suppose that its pencil $K_v$ contains no full normal. Put
$\nu=|K_v\cap B_S|$.
Put a balanced direction at infinity and choose the nonconstant functionals
as $L_i=x+s_i y$. Write $c_{ij}$ for the coefficient of $t^j$ of the $i$th reduced profile. For $j>0$ the argument of \eqref{eq:center2} gives
\begin{equation*}
\sum_i c_{ij}s_i^a=0\quad(0\le a\le j),\qquad
 c_{ij}=w_i A_j(s_i),\quad
 w_i=\prod_{h\ne i}(s_i-s_h)^{-1},\quad \deg A_j\le \nu -j-2.
\end{equation*}
Indeed $\sum_iw_i s_i^a=0$ through $a=\nu -2$, by taking the leading coefficient in Lagrange interpolation.
These vectors span the required nullspace by dimension. In grade zero $\sum c_{i0}=k(\nu -1)$ in the field.

The coefficient relations also hold for projections with multiplicities,
by \eqref{eq:p3} with the multiplicity function in place of the indicator.
For the integer energy constraint we use injectivity, which gives $C_S(v)=0$. Thus
\eqref{eq:p1} becomes
\[
                   \sum_{u\in K_v}e_S(u)=17k(17-k).
\]
Let $\rho$ be the maximum reduced degree. At least $\rho+2$ profiles
attain it by the Vandermonde relation. In the searches below $\rho\ge4$,
so the relations apply in both grades $\rho$ and $\rho-1$.
If $\nu=\rho+2$, then $A_\rho$ is a nonzero constant and $A_{\rho-1}$
has degree at most one. Write $-A_{\rho-1}(s)/(\rho A_\rho)=a+bs$.
The centers $-c_{i,\rho-1}/(\rho c_{i\rho})$ are therefore $L_i(a,b)$
for all $i$. Translate $(a,b)$ to the origin.
If $\nu>\rho+2$, the first two degree-$\rho$ profiles
can still be centered together, since their two linear forms are independent. Simultaneous dilation allows the leading coefficient at the first exact-degree
slope to be taken least in its coset of $\rho $th powers. Both transformations preserve the budget and all
pencil identities.

For fixed slopes and grade, retain matching prefixes (coefficients from top to bottom) of the allowed
univariate profiles at each slope. For $j>0$, choose $\nu-1-j$ positions and try every coefficient value
still possible there. These values determine $A_j$ by interpolation. Require
a matching prefix at every other position. Trying the shortest lists first
only changes the order. Discard a branch if the pencil budget lies outside
the interval between the sums of the minimum and maximum compatible energies. At grade zero test both the field constant identity and the exact energy budget. A surviving
configuration would satisfy necessary conditions only. In all the following rows there are \textbf{zero}
configurations.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Mass & $\nu $ & Exact maximum $\rho $ & Projective orbits tested & Distinct univariate records in the search \\
\midrule
68 & 6 & 4 & 10 & 48 \\
68 & 7 & 5 & 10 & 896 \\
34 & 9 & 7 & 17 & 64 \\
34 & 10 & 8 & 17 & 272 \\
34 & 10 & 7 & 17 & 1088 \\
34 & 11 & 9 & 10 & 3008 \\
34 & 11 & 8 & 10 & 5712 \\
34 & 11 & 7 & 10 & 1088 \\
\bottomrule
\end{tabularx}
\end{center}

Changes of projective chart are induced by invertible linear maps of the quotient. The independent scalings of
its $L_i$ are included in the univariate tables. For the mass-34 rows take complements of the balanced masks
in the arc table, then send one balanced direction to infinity. For mass 68 enumerate the unbalanced masks
themselves. The listed representatives for sizes six and seven do not contain infinity.

At mass 68 degrees one through three are impossible. The minimum energies at four and five are respectively
136 and 102 by the profile scan. On the six-profile pencil each entry is an exact quartic of energy at most
$884-5\cdot136=204$. With seven profiles either all are quintics of energy at most $884-6\cdot102=272$ or all
are quartics and already cost too much. These statements justify the centered searches in the first two rows.

At mass 34, the half-field pencil bound starts with at most nine balanced normals. When there are nine,
Section~\ref{sec:p6} gives only sextics and septics, and the all-sextic cost $9\cdot68$ exceeds 510. Nine
septics must share a center. To generate them, use $\beta=\chi*(n-2)/17$ as in Section~\ref{sec:p6}, of square
norm at most six. Mark one positive and one negative site, move these to 0 and 1, and try both character
signs. Enumerate disjoint positive and negative multisets, each of mass at most three. Reconstruct $n$,
enforce cap nine and center its polynomial. Restore all dilations. This gives the 64 records in the third row.
Consequently an injective pencil at mass 34 has at most eight balanced normals, and its opposite space set has
plane cap eight by the arc direction bound. The last five table rows use cap six, proved in
Section~\ref{sec:p10}, and their catalogue is specified there.

\section{Sixty-eight points and a four-term progression}\label{sec:p9}

The separate profile tests do not exclude the diagonal pair $(8,8)$. We use all balanced normals of one
member, including those not realized as chords of the other. This gives a statistic with known first and
second moments on every projective line. A sparse line then supplies an actual affine progression, which can
be counted from each of its incident planes.

\textbf{First remove full normals.} Consider opposite full normals that annihilate each other. Write $u$ for
the full normal of $X$, as a direction in the space of $Y$. Projection of $Y$ along $u$ is injective. Its four
full layers project onto four entire parallel affine lines. In suitable coordinates $Y=\{(j,t,h_j(t)):j\in I,\
t\in\F_{17}\}$, $|I|=4$, with height in direction $u$. One full layer of $X$ determines at least twelve
directions because it has 17 points and line cap four, whereas eleven allowed directions support at most
twelve points by Section~\ref{sec:p8}. For every repeated scalar projection of this layer the full-layer
Fourier minor lemma of Appendix~\ref{sec:appA} supplies a different line through $u$ with at most three
balanced normals of $X$. In the associated plane classes of $Y$ each section uses at most three directions.
Four noncollinear points require at least four directions. Together with the line cap this makes every section
a collinear quadruple, by averaging. The $j$-layer class cannot be one of these. Consequently for at least
twelve parameters $a$ and every $t$, $j\mapsto h_j(t+aj)$ agrees with an affine function on $I$.

For any three distinct $j$ let $w_j$ be nonzero weights annihilating $1,j$. If the greatest degree $m$ of the
three reduced heights is at least two, compare $t^{m-i}$ for $i=0,1,2$ in $\sum w_j h_j(t+aj)=0$. Its
coefficient is a polynomial of degree at most $i$ in $a$. Its leading term is $\binom mi\sum w_j j^i
[t^m]h_j$. It vanishes at twelve values, so the three leading equations give $[t^m]h_j=0$ by Vandermonde. This
contradicts the choice of $m$. All heights are affine, putting a whole 17-point line in $Y$. Thus there is no
such incident pair.

If $X$ has a full normal $u$, an injective $Y$-pencil on $K_u$ contains at least twelve balanced normals from
a full $X$-layer. A nonfull pencil there would have length at most six on its unbalanced part, impossible by
Section~\ref{sec:p8} and the minimum degree four. A full point on it is the opposite incident full normal just
excluded. This proves $f_X=f_Y=0$.

Every injective pencil therefore has at least eight unbalanced points. In grades $9,10,11$ the ordinary
pencils require at least $9,8,7$, respectively, before this improvement. Their integer weight budget is 26. At
degree eight ordinary pencils require at least ten positives. A factor pencil can have smaller maximum reduced
degree, which is why the count of exceptions in \eqref{eq:p5} matters. Exact application of
\eqref{eq:p5}--\eqref{eq:p6} to degrees 9 through 11 alone leaves $(9,9),(9,10),(10,10),(10,11),(11,11)$
before imposing the eight-point minimum. The following incidence proof treats the mixed cases with degree
eight as well.

For exact reduced degree eight and mass 68 the smallest positive energy is 16, attained for $n(t)=4+\chi(t)$.
Under peak at most 12 the largest such energy is 426. The exhaustive coefficient shift and lifting recursion
of Section~\ref{sec:p6} computes these extrema, retaining degree exactly eight. Lower positive degrees under
the same peak give at most 426 as well, by the degree-one-through-seven scan. Hence $V=\sum e^2\le426T$ once
the plane cap 12 below is known. We use a joint incidence inequality retaining the number of allowed
directions of each section.

In fact an exact application of \eqref{eq:p4}--\eqref{eq:p6} in \emph{unscaled} energies gives the surviving
unordered pairs $(8,8),(8,9),(9,9),(9,10),(10,10)$ before the joint incidence test. For maximum profile grade
$j$ in a pencil, reserve $j+2$ entries of exact grade $j$, followed by entries of grades up to $j$. Dynamic
programming on length and total energy $0,\ldots,884$ stores the maximum sum of squared energies and the
smallest and largest individual energy attained. Each statistic is optimized separately. Only length
$8,\ldots,17$ and total 884 are admitted, using Section~\ref{sec:p8}. At cap twelve there are 91 attainable
energies of exact grade eight. Across all pencil grades the maximum sums of squares at $d=8,9,10,11$ are
respectively $288784,221952,161840,101728$. These bounds may be used after proving the cap twelve below. For
$(8,8)$ they give $|B|\ge212$, $V\le6331033$, and $|D|\ge57$ by \eqref{eq:p1}. The two support bounds alone
are compatible since $307-212=95$. The incidence argument that follows supplies the missing contradiction.

\subsection{The balanced set and its weighted incidences}

Set

\begin{equation*}
M=884,\qquad T=19380,\qquad S=68\cdot67=4556,\qquad W=T/M=285/13.
\end{equation*}

Let $C_X(v)$ count ordered pairs of distinct points with direction $v$. Counting pairs in parallel planes gives

\begin{equation}\label{eq:p9.1}
\sum_u e_X(u)=T,\qquad
 \sum_{u\in K_v}e_X(u)=M+17C_X(v).
\end{equation}

Indeed $e_X(u)=\sum_{v\in K_u}C_X(v)-204$, since $\sum n_u(t)=68$ and $17\cdot4^2=272$. Every projective
direction occurs on 18 lines. Within the pencil through $v$, that direction occurs 18 times and every other
direction once. This proves both equalities.

For $v\in B_Y$, put $w_v=e_Y(v)/M$. Through each $u\in B_X$ these weights sum to one by \eqref{eq:p9.1} for
$Y$, since $u\notin D_Y$. Their total is $W$. Counting with these weights gives

\begin{equation}\label{eq:p9.2}
b_X=\sum_{v\in B_Y}w_v|K_v\cap B_X|\ \ge\ 8W,\qquad b_X,b_Y\ge176.
\end{equation}

This also recovers the degree-eleven exclusion. At $d_X=11$ every positive energy is at least $102$ by the
character-energy bound of Appendix~\ref{sec:appA}. The total on every weighted pencil is $884$ by
\eqref{eq:p9.1}, so each has exactly eight positive entries. Equation \eqref{eq:p9.2} before the inequality
would give $b_X=2280/13$.

For the rest of the proof, take

\begin{equation*}
Z=Z_Y,\qquad z=|Z|=307-b_Y,\qquad q(u)=|K_u\cap Z|,\qquad e=e_X(u).
\end{equation*}

We have $1\le z\le131$. Spectrality puts every chord of $X$ in $Z$. This yields the following four exact sums.

\begin{equation}\label{eq:p9.3}
\sum_u q(u)=18z,\qquad \sum_u q(u)(q(u)-1)=z(z-1),\qquad
 \sum_u e=T,\qquad \sum_u q(u)e=Mz+17S.
\end{equation}

The first two count point-line incidences and ordered pairs of distinct points on their unique line. For the
last equality sum \eqref{eq:p9.1} over $v\in Z$. The sum of $C_X(v)$ there is exactly $S$. Each $K_u$ contains
a chord direction of $X$, since at least two points occur in one of the 17 parallel planes, so $q(u)\ge1$.

If $g\ge d_Y$, at most $g$ lines have $q>g$. Each such line divides the nonzero homogeneous form $P_{Y,d_Y}$,
by restriction to the line. For $e>0$, $K_u$ is a weighted pencil for $Y$, hence $q\le10$. At every $u$ one
has $q\le12$. For this last bound, project $Y$ along $u$, retaining multiplicities, and let $c=18-q$. At a
quotient point of multiplicity $m$, the counts on its 18 lines sum to $68+17m$. They cannot all be four.
Modulo 17 their sum is constant, and in homogeneous degree $j>0$ the $j$th powers of at most $j+1$ distinct
projective linear forms are independent by Vandermonde. Thus every nonconstant profile has degree at most
$c-2$. There is an unbalanced profile, and a constant residue for such a profile would be full. Degrees one,
two and three have minimum sums of least residues $136,102,85$, all above 68. These three numbers follow by
testing a linear permutation, $at^2+s$ with $a=1,3$, and $t^3+bt+s$. Translation removes the next-to-leading
term and dilation normalizes the leading coefficient. Hence $c\ge6$.

In particular the global plane cap is 12. At an unbalanced normal, a section uses at most $q\le10$ directions
and the planar bound applies. At a balanced normal the section size is four.

\subsection{Energy by pencil size}

The following closed intervals contain every possible positive energy. A dash means that the normal is balanced. All $q\ge11$ are balanced.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
$d_X$ & $q\le3$ & $q=4,5$ & $q=6,7$ & $q=8,9$ & $q=10$ \\
\midrule
8 & --- & $[16,62]$ & $[16,256]$ & $[16,320]$ & $[16,512]$ \\
9 & --- & --- & $[34,238]$ & $[34,306]$ & $[34,442]$ \\
10 & --- & --- & $[68,238]$ & $[68,306]$ & $[68,408]$ \\
\bottomrule
\end{tabularx}
\end{center}

For $q\le3$, each section has at most four points and their mean is four. For $q\le5$, each section has at
most five. At $d_X\ge9$ such a normal is balanced by the following Newton argument. Briefly, the deficits
$m_t=5-n_u(t)$ sum to 17 and have zero field moments through grade eight. Newton's identities give
$\prod_t(U-t)^{m_t}=U^{17}+R(U)$ with $\deg R\le8$. Unless $U+R=0$, there are at most eight distinct roots. A
nonzero derivative must then have degree at least nine, whereas $\deg R'\le7$. A zero derivative would force
all nonzero multiplicities to be divisible by 17, contrary to $m_t\le5$. The remaining polynomial $U^{17}-U$
gives $m_t=1$ everywhere.

The five-point cross attains the planar maximum for four directions. Four collinear points and a fifth point
outside their line give the maximum for five directions. For a section cap $H$, maximizing $\sum_t
n_u(t)^2-272$ with mass 68 fills as many entries to $H$ as possible and puts the remainder in one entry. For
$H=5,8,9,12$ this gives $62,256,320,512$. The last value is a convenient upper bound from
the cap alone. The sharper value $426$ above also uses the degree of the
profile. The Newton lower bound at degree eight is $2d_X=16$. At degrees nine
and ten the quadratic-character convolution gives $e=17\sum_t\beta_t^2$ for integers $\beta_t$ satisfying
$\sum_t\beta_t=0$. Thus $34\mid e$, and the positive floors are 34 and 68, respectively.

Writing $\chi$ for the quadratic character with $\chi(0)=0$, the same convolution gives $n_u-4=\chi*\beta$. At
$e=34$ the vector $\beta$ has one $+1$ and one $-1$, so the section peak is at most six. At $e=68$ it has two
$+1$ and two $-1$, giving peak at most eight. At degree ten the additional condition $\sum t\beta_t=0\bmod17$
excludes the first pattern.

At degree nine a positive-energy profile is a nonconstant polynomial modulo 17 of degree at most seven, hence
has at least ten positive entries. With cap 12 the largest possible squared sum under this additional
constraint is $5\cdot12^2+4^2+4\cdot1^2=740$. One reserves ten unit entries and puts the remaining mass into
the largest entries up to cap. Thus $e\le468$ and divisibility gives $e\le442$. At degree ten, every $u\in
B_X$ belongs to a weighted pencil by the weight sum through $u$. That pencil has at least seven other energies
of at least 68 and total 884, giving $e\le408$. At pencil size eight the top-grade Vandermonde relation
permits either eight sextics or profiles all of degree at most five. The energy bound covers both
alternatives.

\subsection{Ten integer inequalities}

The first two moments of $q$ control how the balanced normals lie on
lines, but leave open where the energy is concentrated. The mixed sum
$\sum_u q(u)e_X(u)$ in \eqref{eq:p9.3} fixes the cost of placing energy
on lines with many balanced normals. We combine these totals so that
each orientation contributes a nonnegative amount while their sum
excludes a range of $z$.

For an indicated range of $q$ and a row of coefficients $(a,b,c,d,h,f,g_1)$, use

\begin{equation}\label{eq:p9.4}
L(q,e)=a+bq+cq(q-1)+(d-hq)e-f\,\mathbf1_{e>0}
                  +g_1\,\mathbf1_{q>g}.
\end{equation}

Each row below has $L(q,e)\ge0$ for every allowed $(q,e)$ from the preceding energy table. For each integer
$q$ between the indicated minimum and 12, check $e=0$ and the two endpoints of its positive interval when
present. Linearity in that interval proves the claim for every intermediate value.

Write $b_0=176$ in the unrestricted rows. In the rows marked ``ordered'', both degrees agree and we exchange
$X,Y$ if necessary so that $b_X\ge b_Y$. Then $b_0=307-z$. By \eqref{eq:p9.3}, $f,g_1\ge0$, and the
factor-line bound,

\begin{equation}\label{eq:p9.5}
0\le\sum_u L(q(u),e_X(u))\le
 U(z)=307a+18zb+z(z-1)c+19380d-(884z+77452)h-fb_0+g_1g.
\end{equation}

The last column gives the maximum of this integer polynomial over the inclusive range in that row. The first
three rows allow \textbf{every} opposite degree at most ten and use $g=10$.

\begin{center}
\footnotesize\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}rrrrrrrrrrrr@{}}
\toprule
$d_X,g$ & Ordered & Min $q$ & $z$ & $a$ & $b$ & $c$ & $d$ & $h$ & $f$ & $g_1$ & $\max U$ \\
\midrule
10,10 & no & 1 & 1--84 & 64 & -64 & 32 & 6 & 1 & 640 & 0 & -2084 \\
10,10 & no & 1 & 85--106 & 300 & -150 & 25 & 19 & 2 & 626 & 0 & -118 \\
10,10 & no & 1 & 107--131 & 140 & -56 & 7 & 10 & 1 & 208 & 0 & -330 \\
9,8 & no & 1 & 1--83 & 68 & -68 & 34 & 6 & 1 & 680 & 0 & -3536 \\
9,8 & no & 1 & 84--131 & 804 & -402 & 67 & 79 & 10 & 1034 & 7502 & -1900 \\
9,9 & yes & 1 & 1--94 & 330 & -220 & 55 & 13 & 2 & 694 & 708 & -726 \\
9,9 & yes & 1 & 95--131 & 384 & -192 & 32 & 44 & 5 & 654 & 1962 & -102 \\
8,8 & yes & 1 & 93--131 & 18 & -12 & 3 & 8 & 1 & 66 & 922 & -266 \\
8,8 & yes & 4 & 1--86 & -1856 & 632 & -56 & 8 & 1 & 64 & 1664 & -84 \\
8,8 & yes & 4 & 87--92 & -64 & 16 & 0 & 8 & 1 & 64 & 992 & -56 \\
\bottomrule
\end{tabular}
\end{center}

For example, the last local expression is $16(q-4)+(8-q)e-64\mathbf1_{e>0}+992\mathbf1_{q>8}$. At $q=4$ its
minimum over positive energies is attained at $e=16$. At $q=8$ it is zero for every positive energy. At $q=10$
its minimum is zero at $e=512$. Equation \eqref{eq:p9.5} in this row is $46228-532z$, already negative at
$z=87$. The remaining rows use the identical endpoint and integer-interval checks.

This proves the exclusions of $(9,10),(10,10),(8,9),(9,9)$ and also recovers $(8,10)$. At $(8,8)$ the eighth
row gives $z\le92$. The last two rows show that some line $K_0$ satisfies $|Z\cap K_0|\le3$. Both conclusions
concern the same choice of $X,Y$.

\subsection{Four-point lines in the diagonal case}

For this section write $q_K=|Z\cap K|$. An affine plane of orientation $K$ has a two-dimensional direction space whose projectivization is $K$.

\textbf{Two planar calculations.} For four-element subsets $A,B\subset\F_{17}$ one has $|B-A|\ge7$. If
equality holds, $A$ is a four-term arithmetic progression. To verify both assertions directly, apply a common
nonzero dilation and independent translations to arrange $0,1\in A$ and $0\in B$. Take $A=\{0,1,a,b\}$ with
$2\le a<b\le16$, and $B=\{0,i,j,k\}$ with $1\le i<j<k\le16$. Form the union of the four translates $y-A$,
$y\in B$. In the $105\cdot560=58{,}800$ pairs its minimum size is seven. Exactly 24 attain seven, and in all
24 cases $A$ belongs to the explicit list $\{\{s,s+h,s+2h,s+3h\}:h\ne0\}$. Consequently two parallel
four-point lines in an affine plane force at least eight projective directions, including their common
direction. The transverse directions are indexed by $B-A$ after taking the two lines at heights zero and one.

We also need the following refinement. \textbf{A planar section containing a four-term arithmetic progression,
with line cap four and at most six directions, has size at most seven.} Put its progression at
$(0,0),(1,0),(2,0),(3,0)$. An exterior point can be put at $(0,1)$ by a shear and a vertical dilation fixing
the horizontal axis pointwise. Index nonhorizontal directions by $\Delta x/\Delta y$. The directions already
used are horizontal and the four values $0,16,15,14$. Pad with a fifth value $j\in\{1,\ldots,13\}$. For a
further point $(x,y)$, $y\ne0$, the four values $(x-a)/y$ for $0\le a\le3$ must all be allowed. If $y\ne1$, so
must $x/(y-1)$. Omitting the anchor $(0,1)$, the counts in order of $j$ are

\begin{equation*}
(2,0,0,0,0,0,1,0,0,0,0,0,2).
\end{equation*}

Thus at most two points can be added to the five anchors. The count only tests joins to the anchors, which suffices for an upper bound.

\textbf{Seventeen parallel four-point lines are impossible when $z\le92$.} Suppose $X$ consists of such lines
in direction $v$. Their 17 bases in the quotient plane form a set $R$ of line cap three by the global plane
cap 12. Each direction of $R$ gives a different projective line through $v$ with $q_K\ge8$, by the
two-parallel-line calculation. Since $v\in D_X\subseteq Z$, $a$ quotient directions imply $z\ge1+7a$. In
particular some quotient direction is missing. Take it vertical and write $R=\{(t,G(t)):t\in\F_{17}\}$, using
the reduced polynomial for $G$.

Every monomial of total degree at most seven sums to zero on $R$, since its pullback sums to four times that
value on $X$. Testing $t^iG$, $0\le i\le6$, gives $\deg G\le9$. Indeed the sums successively extract the
coefficients of degrees 16 through 10 by the field power sums. For degree $s=3,\ldots,8$, put
$j=\lfloor16/s\rfloor$ and $i=16-js$. In each case $i+j\le7$, whereas $t^iG^j$ has degree 16 and nonzero sum.
At degree nine, translate $t$ and scale the output to make $G$ monic with zero coefficient of $t^8$. Testing
$t^iG^2$ for $0\le i\le5$ kills the coefficients of degrees 16 through 11 of $G^2$. In descending order these
force the coefficients of degrees 7 through 2 of $G$ to vanish, each with pivot 2. Thus $G=t^9+\alpha
t+\beta$. At zero and the eight nonzero squares one has $t^9=t$, violating line cap three. The affine and
constant cases violate the same cap. A quadratic of degree two determines all 17 finite slopes, since the sum
of two distinct arguments ranges over the field. This gives $z\ge1+7\cdot17=120$, a contradiction.

In particular $q_K\ge2$ for every $K$. If $q_K=1$, each of the 17 sections parallel to $K$ would have at most
four points, all collinear in the single allowed direction. Their mean four would produce precisely the
forbidden family.

\textbf{Forcing a progression.} In the orientation $K_0$ from the preceding table, each section has at most
four points and each four-point section is collinear, since four noncollinear points require four directions.
Thus all 17 sections are four-point lines. Some direction $v\in Z\cap K_0$ occurs at least six times. Project
these parallel lines along $v$. Their bases have line cap three, hence contain six noncollinear points and
determine at least six quotient directions. Each of these directions gives a projective line $K$ through $v$
with $q_K\ge8$.

Let $\ell$ be the number of distinct rational line factors of $F=P_{Y,8}$ through $v$. On a nonfactor line
through $v$, at most $8-\ell$ zeros of $F$ occur away from $v$, by dividing out those $\ell$ factors and
restricting the residual form. If $\ell\ge2$, all six of the lines just found are factors, so $\ell\ge6$. Fix
one of the four-point lines $L$ in direction $v$. Each point of $X\setminus L$ gives four distinct chord
directions off $v$ on the projective line of its plane with $L$. A nonfactor now has at most two such zeros.
The $\ell$ factor planes through $L$ must therefore cover all 64 outside points. Each holds at most eight
outside points, so $\ell\ge8$.

It follows in this case that $F$ is the product of eight lines through $v$, up to scalar. The full projection
of $X$ along $v$ determines at most eight quotient directions, because each projected chord comes from $D_X$.
A missing direction makes this projection have at most 17 points. The four-point fiber cap and $|X|=68$ force
exactly 17 fibers of size four, already excluded. Hence $\ell\le1$.

At least one of the six quotient directions of the rich bases now gives a nonfactor line. On that line
$q_K\le8$, and some affine plane of its orientation contains two parallel four-point lines of $X$ in direction
$v$. Their transverse difference set has at most seven elements. The first planar calculation forces a
four-term arithmetic progression on one of those lines. Fix that affine line $L$.

\textbf{Counting through the progression.} For each of the 18 projective lines $K\ni v$, let $m_K$ be the size
of the unique affine $X$-section of orientation $K$ containing $L$. The planes through $L$ partition
$X\setminus L$, and the projective lines through $v$ partition $Z\setminus\{v\}$ away from $v$. Hence

\begin{equation}\label{eq:p9.6}
\sum_{K\ni v}(m_K-4)=64,\qquad \sum_{K\ni v}(q_K-2)=z-19.
\end{equation}

On every nonfactor line through $v$ we have $q_K\le8$, so $m_K\le9$. The minimum values of $q_K$ needed for
$m_K=4,5,6,7,8,9$ are bounded below respectively by $2,5,6,6,7,8$. The entry for five counts the four joins
from an outside point and the direction of $L$. The entries for six and seven use the six-point lemma, the
entry for eight uses the progression refinement, and the entry for nine uses the cap eight at seven
directions. Each of these six bounds gives

\begin{equation*}
5(q_K-2)\ \ge\ 6(m_K-4).
\end{equation*}

The same inequality holds on a factor when $m_K\le9$. If $10\le m_K\le12$, then $q_K\ge10$ by the cap nine at
nine directions, and $5(q_K-2)\ge6(m_K-4)-8$. There is at most one factor through $v$. Summing with
\eqref{eq:p9.6} gives

\begin{equation*}
5(z-19)\ \ge\ 6\cdot64-8=376,\qquad z\ge95.
\end{equation*}

This contradicts $z\le92$. It excludes $(8,8)$ and completes the theorem. $\square$

\section{Thirty-four points and parallel matchings}\label{sec:p10}

At this size both members are caps. A large plane section therefore determines many chord
directions on a single projective line. We use that fact first to restrict every plane section, and then to
count the lines through just one balanced normal. The final incidence test treats all feasible moment-degree
pairs together.

\subsection{Excluding a quintic chord equation}

\textbf{A quintic at seventeen.} No nonzero ternary quintic vanishes on $D(Y)$ at $p=17$, and likewise on $D(X)$.

Suppose $F$ is such a quintic. Call a plane orientation exceptional if one of its $Y$-sections has at least
five points, and write $t$ for their number. Any five of these points need at least six directions by the
five-direction arc computation of Section~\ref{sec:p8}. Hence every exceptional orientation gives a distinct
rational line factor of $F$. We bound the effect of the exceptions on the variance identity.

For \emph{any} profile define $\sigma=\sum_a ((n_a-2)^3-(n_a-2))/6$. The triple identity in
Section~\ref{sec:p4} gives exactly the same global $\sum_u\sigma_u=1105$ irrespective of cap. Put
$\Delta=e^2-68e+204\sigma$. Only exceptional orientations can have $\Delta>0$, by enumerating the nonnegative
counts $a_0,\ldots,a_4$ with $\sum a_i=17$, $\sum i a_i=34$, and substituting their power sums. At cap nine
and total 34 the sum of squares of the occupancies is at most $3\cdot9^2+7^2=292$. Indeed moving one unit from
a smaller positive entry to a larger entry below nine increases the sum of squares until at most one entry is
strictly between zero and nine. Hence $e\le224$. For $0\le n\le9$,

\begin{equation*}
\frac{(n-2)^3-(n-2)}{6}+1
 =\frac{n(n^2-6n+11)}{6}\le\frac{19}{3}n.
\end{equation*}

For $n>0$ the quadratic factor takes its maximum on $[1,9]$ at nine. Thus $\sigma\le(19/3)\,34-17=595/3$. On
$0\le e\le224$ the convex function $e(e-68)$ is at most $224\cdot156$. It follows that
$\Delta\le75404<17\cdot4436$. Squaring the pencil identity gives $\sum C^2=\sum e^2/17-14144$. Substitution of
$\sum e=9758$ and $\sum\sigma=1105$ gives

\begin{equation}\label{eq:p10.13}
\sum_w C_Y(w)^2\le11628+4436t,\qquad
 |D(Y)|\ge\left\lceil\frac{1122^2}{11628+4436t}\right\rceil.
\end{equation}

First suppose $F$ splits completely into rational lines, with $l\le5$ distinct lines. Every affine plane of
one of these orientations holds at most $2(l-1)$ points of $Y$. From an outside point, which exists by the
plane cap, chords to that plane must use the other $l-1$ orientations. Their planes through the outside point
cut the given plane in lines of occupancy at most two. Since $|D(Y)|\ge33>\binom52$, choose a chord whose
direction lies on exactly one factor line. Outside the affine plane of that factor through the chord, a point
must join the two endpoints using two \emph{different} other factors. Each ordered choice specifies the
intersection of two distinct planes, an affine line holding at most two points. Including the original plane
gives $|Y|\le2(l-1)+2(l-1)(l-2)=2(l-1)^2\le32$, a contradiction.

Otherwise strip every rational linear factor with multiplicity. Let $l$ be the number of distinct such
factors. The residual form has no rational line factor and degree $r$ with $2\le r\le5-l$, so $0\le t\le
l\le3$. Its projective zero set has at most $1+18(r-1)$ points, by counting through any one of its rational
zeros (the empty set satisfies the bound as well). Each stripped line contributes at most 11 points of $D(Y)$
by \eqref{eq:pA3}, and an exceptional one contributes at most nine by the half-field pencil bound.
Consequently

\begin{equation}\label{eq:p10.14}
|D(Y)|\le1+18(4-l)+11(l-t)+9t=73-7l-2t.
\end{equation}

For $t=0,1,2,3$ the lower bounds in \eqref{eq:p10.13} are $109,79,62,51$ respectively. Since $l\ge t$, the
corresponding upper bounds from \eqref{eq:p10.14} are at most $73,64,55,46$. All four comparisons are strict.
This finishes the proof. In particular $6\le d_X,d_Y\le8$. $\square$

\subsection{Excluding first moment degree eight}

Write $V_j(A)$ for the space of evaluations on $A$ of polynomials of
degree at most $j$, and put $H_A(j)=\dim V_j(A)$. For either member $S$
we have $H_S(2)=10$. Otherwise a nonzero polynomial of degree at most
two would vanish on $S$. For this assertion we use only the reduction
in Appendix~\ref{sec:appB} and the exclusion of a $34$-clique in the
unrestricted graph at $17$ in Section~\ref{sec:p7}. Neither argument
uses the plane-section bounds proved below.

\begin{lemma}[Separation]\label{lem:separation}
For $j\ge1$ we have $H_A(j)=|A|$ in either case below.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $A$ is a planar arc of size at most $2j+1$.
\item $A$ is a cap in three-space of size at most $3j+1$ with at most
$2j+1$ points in any plane.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix $a\in A$. It suffices to find a polynomial of degree at most $j$
which vanishes on $A\setminus\{a\}$ and is nonzero at $a$.
In (a), pair the remaining points and take the product of the equations
of their joining lines. No such line contains $a$. If one point remains,
use another such line through it.

For (b), we partition the vectors $x-a$, $x\in A\setminus\{a\}$, into
at most $j$ linearly independent groups. For each group a linear form
can be prescribed to take value one on every vector of that group.
The corresponding affine plane through the points $x$ avoids $a$,
so the product of the plane equations separates $a$.

To obtain the partition, observe that every subcollection $T$ of the
vectors satisfies $|T|\le j\dim\langle T\rangle$. In dimensions one,
two and three this follows from the line, plane and total bounds,
respectively. In a direct sum of $j$ copies of the ambient space,
associate to $v$ the subspace
$W_v=\{(c_1v,\ldots,c_jv):c_i\in\F_{17}\}$.
The sum of the $W_v$ for $v\in T$ has dimension $j\dim\langle T\rangle$.

These dimension inequalities give independent representatives by
induction on the number of subspaces. The cases of zero or one subspace
are immediate. If a proper nonempty subfamily attains equality, choose
its representatives first. In the quotient by its span the remaining
inequalities follow by adjoining that subfamily to each test set.
Otherwise choose any nonzero representative from one subspace and
quotient by its line. Strictness for the remaining subfamilies absorbs
the possible loss of one dimension. In either case lift the resulting
representatives. Finally expand their nonzero exterior product by
summands. A nonzero term assigns each vector to one summand, and the
vectors assigned to any one summand are independent.
\end{proof}

Let $A=S\cap\{g=0\}$, where $\deg g=\ell$. Restriction from $V_j(S)$
onto $V_j(A)$ is surjective. Its kernel contains the products of $g$
with all polynomials of degree at most $j-\ell$. Since $g$ is nonzero
on $S\setminus A$, this gives
\begin{equation}\label{eq:p10.3}
H_S(j)\ge H_A(j)+H_{S\setminus A}(j-\ell) \qquad(j\ge\ell).
\end{equation}
Moreover, the weights $g(x)$ on $S\setminus A$ annihilate all evaluations through degree $d_S-1-\ell$.
Consequently a nonempty complement cannot impose independent conditions in that degree.

We will also use $|D(S)|\le127$ while both degrees are at most eight. Each line contains at most 15 directions
of $S$, since opposite pencil profiles are nonfull and at least three are unbalanced by the positive-grade
pencil identity and the pointwise incidence identity. If there are no balanced directions on a pencil this
bound on $D$ is immediate. Strip the $l$ distinct rational line factors of the opposite direction form, with
multiplicities. The residual degree $\rho \le8-l$, if positive, supplies at most $1+18(\rho -1)$ zeros, by
counting through one rational zero. The lines contribute at most $15l$. With no residual, $15l\le120$
suffices.

Suppose now that $d_S=8$. The field dot product pairs $V_3(S)$ and $V_4(S)$ to zero, since every product has
degree at most seven. Thus $H_S(3)+H_S(4)\le34$. This is also the case $D=7$, $r=3$ of
Pullagurla's evaluation bound \cite[Theorem~2(1)]{PullagurlaTwo}.

\textbf{No two quadrics cover $S$.} For any nonzero quadric $g$ (degree at most two), its complement on $S$ is
nonempty. It carries nonzero weights annihilating degrees through five. Lemma~\ref{lem:separation}(b) with $j=5$ and
the plane cap nine shows that this complement has at least 17 points. If two quadrics cover $S$, their
complements must therefore be disjoint 17-sets. Let $R$ be one of these complements. If four of $R$ lie in a
plane, multiply its weights by the plane equation. The remaining nonempty support has at most 13 points and
annihilates degree four, contradicting separation with $j=4$. Consequently $R$ has no four coplanar. Its
$\binom{17}{2}=136$ chords have distinct directions, since two disjoint parallel chords would be coplanar, and
two sharing an endpoint cannot be parallel. This contradicts the bound 127.

Deletion of \textbf{any one plane} also leaves quadratic rank ten. Otherwise the complement of a quadric is
contained in that plane and carries nonzero weights annihilating degree five. At most nine arc points in the
plane impose independent conditions already in degree four. If the largest plane section has size $c\ge8$,
\eqref{eq:p10.3} now gives $H_S(3)\ge7+10$ and $H_S(4)\ge c+10$. Their sum is too large. Thus we can assume
$c\le7$.

\textbf{A quadric through ten points.} Take any eight points of $S$ and two independent quadrics through them.
The pencil they span contains 18 rational members. Each remaining point belongs to at least one member,
whether or not it is a base point. Since $26>18$, some member contains at least ten points of $S$. Any ten of
these impose independent conditions in degree three by the three-dimensional separation estimate. The
complement of this quadric has quadratic rank ten by the two-quadric argument. Equation \eqref{eq:p10.3} gives
$H_S(4)\ge20$. Thus $H_S(3)\le14$, and $H_S(3)-H_S(2)\le4$.

The last two bounds contradict the elementary growth of polynomial evaluations. Order affine monomials by a
graded monomial order and retain those outside the leading monomials of the vanishing ideal. In each degree
$j$ they count $H_S(j)-H_S(j-1)$ by row reduction. All divisors of a retained monomial are retained. Any
selection of at most four degree-three monomials in three variables can therefore support at most five
degree-four monomials. One explicit check takes each of the $\binom{10}{4}=210$ four-subsets and counts the
quartics all of whose cubic divisors belong to it. The maximum is five. Hence $H_S(4)\le14+5=19$. This
excludes global degree eight.

With $d\le7$ on both sides one gets $|D(S)|\le106$. With at least one factor and a positive residual the
preceding bound becomes $109-3l\le106$, and the completely split case gives at most 105. Without a line factor
put $n=|D(S)|$ and $q_K=|K\cap D(S)|$. Then $1\le q_K\le7$, and counting incidences and ordered pairs gives
\begin{equation*}
0\ge\sum_K(q_K-1)(q_K-7)=n^2-127n+2149 ,
\end{equation*}
which excludes integers $n\ge107$.

\subsection{Seven- and eight-point sections}

Suppose a plane section $A$ of $Y$ has size seven or eight. The normal gives an injective projection of $X$,
on whose pencil there are at most eight balanced directions by the nine-profile test in Section~\ref{sec:p8}.
By the exact orbit calculation of Section~\ref{sec:p8}, among eight-element subsets of $\mathbf P^1(\F_{17})$
the only orbit supporting a seven-point arc is equivalent to the nonzero square slopes. No seven-element
subset supports seven points. Consequently the directions of $A$, and all directions of \textbf{every parallel
section of $Y$}, are contained in the same eight square slopes. Indeed the section determines eight directions
and they exhaust the available balanced normals. A linear coordinate change on the plane realizes the
projectivity and extends to three dimensions. Take the section as $z=0$, with coordinates $(x,y)$ and slope
$\Delta y/\Delta x$.

Since $d_X\le7$, its homogeneous direction form on the space of $Y$-differences is divisible by $z$. Write
$F_X=z^kG$, where $k\ge1$ is maximal, $\rho =\deg G\le6$, and $g(x,y)=G(x,y,0)$ is nonzero. A nonzero constant
$G$ is impossible, since $Y$ has a chord across two planes. For points in different $z$-sections, $G(P-Q)=0$.
Thus the matrix of $G(P-Q)$ on $Y$ splits into square blocks, one per occupied level. On a section $A$ its
block is exactly $K_g(P,Q)=g(P-Q)$.

\textbf{Degree constraint on each block.} For any polynomial $f$ of degree at most $j$,
\begin{equation}\label{eq:p10.4}
P\longmapsto\sum_{Q\in Y}G(P-Q)f(Q)
   \quad\text{has degree at most }j+\rho -d_Y.
\end{equation}
A coefficient at $P$-degree $a$ sums a polynomial in $Q$ of degree at most $j+\rho -a$, so it vanishes when
that degree is below $d_Y$. Restrict \eqref{eq:p10.4} to $A$. Every bivariate polynomial there extends without
increasing degree. Therefore $K_g V_j(A)\subseteq V_{j+\rho -d_Y}(A)$, with negative indices denoting zero.
This test uses points outside the projected plane through their moment equations.

Here is the complete small linear calculation. Any nonzero chord with square slope can be sent to
$(0,0),(1,1)$ by translation and separate scalings of the two coordinates whose ratio is a square. A third
point $(x,y)$ has $x,y\ne0,1$, $x\ne y$, $\chi(x)=\chi(y)$, $\chi(x-1)=\chi(y-1)$. There are 42 choices.
Permute the triangle, renormalize its first chord, and allow exchange of coordinates. For each remaining
triangle representative extend by points from these 42, testing every new chord and triple determinant.
Deduplicate complete sections by the same chord normalization and coordinate exchange. The unique
representatives of the two sizes are
\begin{equation*}
A_7=\{(0,0),(1,1),(2,9),(5,3),(6,11),(7,12),(9,16)\},\qquad
 A_8=A_7\cup\{(15,13)\}.
\end{equation*}
In particular the seven-point conclusion here is checked directly, including possible incomplete arcs.

For each $g=\sum_{i=0}^\rho  g_i x^{\rho -i}y^i$ impose \eqref{eq:p10.4} by field-linear equations. For every
monomial value vector $f$ in degree $j$ and each $v$ in a basis of $V_{j+\rho -d_Y}(A)^\perp$, the row has
entries $\sum_{P,Q\in A}v_P f_Q(P_x-Q_x)^{\rho -i}(P_y-Q_y)^i$. Checking $0\le j\le|A|-1$ suffices here even
if the terminal target is smaller than the full space, since by that point the source is the full space and
subsequent targets only grow. The table gives kernels in the stated coordinates. Increasing $d_Y$ only
strengthens the test.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
$\rho $ & $d_Y$ tested & $A_7$ & $A_8$ \\
\midrule
1 through 5 & 6 & zero & zero \\
6 & 7 & zero & zero \\
6 & 6 & zero & $\langle x^3y^3\rangle$ \\
\bottomrule
\end{tabularx}
\end{center}

The only remaining case has $|A|=8$, $d_Y=6$ and, after scalar normalization, $g=x^3y^3$. By \eqref{eq:p10.4}
the rows on the \textbf{whole set $Y$} have a common sum, equal to 6 in the displayed chart. It can be checked
at $(0,0)$ in $A_8$ by summing $(xy)^3$ over the displayed points. Equivalently, in coordinates $(t,1/t)$ on
the square subgroup it is $8\binom63$ up to the common coordinate scaling. The calculation in the displayed
chart fixes the scalar. For every horizontal chord $\Delta x\Delta y$ is a nonzero square, so every
off-diagonal entry in each block is a nonzero square. In particular the row sum at the displayed origin is a
\textbf{nonsquare} (this square class is all that is needed).

There is no singleton block since its row sum would be zero. A two-point block would have a nonsquare
off-diagonal entry. In a three-point block symmetry and the three row sums force all off-diagonal entries to
be $6/2$, also nonsquare since 2 is a square. Therefore every occupied level has at least four points. There
are at most $1+\lfloor(34-8)/4\rfloor=7$ occupied levels. There are at least seven, since the nonzero counts
on six or fewer levels cannot annihilate the first six power sums by Vandermonde. Hence there are exactly
seven levels. The possible multisets of positive counts are
\begin{equation*}
(8,6,4,4,4,4,4),\qquad (8,5,5,4,4,4,4).
\end{equation*}
Translate the eight to height zero and scale one exceptional height to one. For the first multiset the five
height-four positions have power sums $-6/4$ in grades 1 through 5. Their Newton polynomial, with coefficients
in descending order, is $(1,10,4,16,1,13)$ and has just one field root. For the second multiset, try the 15
positions $b\ne0,1$ of the other five. The four remaining positions have power sums $-5(1+b^j)/4$, $1\le
j\le5$. Reconstruct the quartic from the first four, require four distinct roots outside $\{0,1,b\}$ and check
the fifth sum. There are zero hits. This excludes eight as well as seven and gives \textbf{plane cap six on
both sides}. The argument excludes three-dimensional sections even if planar projections satisfying only a
subset of their constraints exist.

\subsection{All mass-34, cap-six profiles of moment index at least six}

Set $a_t=n_t-2$ and $C_t=\sum_x\chi(t-x)a_x$, an integer. The even character at 17 satisfies $\chi*\chi=17\mathbf1_{\{0\}}-\mathbf1$. Hence
\begin{equation*}
\sum C_t=0,\qquad \chi*C=17a,\qquad \sum C_t^2=17e.
\end{equation*}
Since $d_X,d_Y\ge6$, the residue of $C_t$ is the quadratic-or-lower polynomial $\sum_x(t-x)^8a_x$. The
coefficient of $t^{8-j}$ is $(-1)^j\binom8j\sum_xx^ja_x$. Thus the quadratic, linear, nonzero constant and
zero cases give local moment indices $6,7,8,\ge9$, respectively. Under the change $a'_t=a_{\lambda t+v}$ one
has $C'_t=\chi(\lambda) C_{\lambda t+v}$. For quadratics, translate to remove the linear term. The action on
the leading coefficient multiplies it by $\lambda^{10}$, whose image is the nonzero squares. Take the
resulting polynomial as $t^2+c$ or $3t^2+c$ with arbitrary $c$. In the linear case translate the constant to
zero. $\lambda^9$ runs through the whole group, so use $t$. Take constants $1,\ldots,8$ to represent sign, and
include zero.

For each of these residue vectors enumerate all integral lifts of sum zero and squared norm at most
$17\cdot128$. Indeed filling the levels up to six at mass 34 gives $e\le 5\cdot36+4^2-68=128$. Recursively
choose the lift at the next site, subtract its square from the remaining budget, and reserve the sum of the
minimum possible squared lifts at all unfilled sites. At the end invert the convolution, keep entries $0\le
n\le6$, and discard the balanced row. This is a finite sphere enumeration over prescribed residue classes. Its
only prior restriction comes from the six vanishing moments. The numbers of retained profiles in these
normalized families are respectively 6658, 188, 2312, 1088. These are counts of records after the stated
normalizations, not counts of affine orbits. Every admissible profile has an affine image in the catalogue.
The verifier independently interpolates each output and checks its energy, third sum, mass, peak and local
index.

This catalogue completes the last five pencil tests in Section~\ref{sec:p8}. For eight balanced normals the
maximum degree is at most eight. For seven it is at most nine. Grades one through five cannot occur at all and
a sextic costs 68. If the maximum grade is six, the cost would be $10\cdot68$ or $11\cdot68$, whereas the
budget is 510. In a tight case translate the common center to zero. Otherwise restore every input dilation and
translation of the catalogued profiles before checking coefficient prefixes. The zero outputs in
Section~\ref{sec:p8} prove
\begin{equation*}
|K_v\cap Z_X|\le6\quad(v\in B_Y),
           \qquad |K_u\cap Z_Y|\le6\quad(u\in B_X).
\end{equation*}

\subsection{A projective line containing just one balanced normal}

Choose $Y$ so that $z=|Z_Y|\ge|Z_X|$, and set $q(u)=|K_u\cap Z_Y|$ on the 307 orientations for $X$. Since
$D(X)\subseteq Z_Y$, all difference directions in a plane of this orientation belong to these $q(u)$ points.
Each line meets $D(X)$, so $q\ge1$. Appendix~\ref{sec:appA} gives $q\le11$ everywhere. For $e_X(u)>0$, $q\le6$
by the last pencil test. For $q=1,2$ each section contains at most two points (a noncollinear triple needs
three directions). At $q=3$ it has at most three, by the odd-characteristic arc direction lemma. At $q=4,5$ it
has at most four by the arc table. At $q=6$ the global cap is six. A balanced normal always has constant
profile two.

If $q(u)=1$, all 17 sections have exactly two points, since their mean is two. Their 17 pair directions are
the same point $w$ of $Z_Y$. The pairs partition $X$. The line cap makes each pair the entire intersection of
its line with $X$. Thus $X$ admits a perfect parallel matching of direction $w$.

Two different matching directions $w,w'$ are impossible. In each plane of their span, take the occupied
$w$-lines and $w'$-lines as two classes of vertices and its selected points as edges between them. This is a
simple bipartite graph with degree two at every occupied vertex. Every nonempty component is an even cycle of
length at least four. By the plane cap, every count in this class would belong to $\{0,4,6\}$. The balanced
profile fails this condition, and the character catalogue contains \textbf{no} nonconstant profile with values
contained in this set. A change of parameter permutes the entries, so the check is independent of chart. Hence
all one-point lines, if present, pass through the same $w$.

The 17 pairs in direction $w$ have 17 distinct bases in the quotient plane. A line of that quotient supports
at most three bases, by the plane cap six. Each of the projective lines through $w$ with $q=1$ gives a missing
direction of the bases. In fact two bases determining that quotient direction would give a chord transverse to
$w$ in the corresponding plane, contradicting $q=1$. Distinct lines give distinct missing directions. Seven
such lines would leave at most eleven directions to support the 17 bases. But Section~\ref{sec:p8} gives size
at most twelve even with relaxed line cap four. Therefore
\begin{equation}\label{eq:p10.1}
|\{u:q(u)=1\}|\le6.
\end{equation}

\subsection{Two integer inequalities}

For every $v\in B_Y$ its injective $X$-pencil has at least twelve unbalanced normals. The weighted identity
\eqref{eq:p4} gives $|B_X|,|B_Y|\ge\lceil12\cdot287/15\rceil=230$, so $z\le77$. Moreover the 33 chords through
a fixed point of $X$ have distinct directions, giving $z\ge33$.

For an orientation of $X$ write $e=e_X(u)$ and $\sigma=\sum_t((n_t-2)^3-(n_t-2))/6$. Sum over all 307
orientations. The count of projective incidences and of ordered pairs of balanced normals gives $\sum q=18z$
and $\sum q(q-1)=z(z-1)$. From \eqref{eq:p1}, $\sum e=9758$ and
\begin{equation*}
\sum qe=\sum_{v\in Z_Y}\sum_{u\in K_v}e_X(u)
        =510z+17\cdot1122,
\end{equation*}
since all chords of $X$ are represented in $Z_Y$. Finally $\sum\sigma=6630/6=1105$ by Section~\ref{sec:p4}. At size $34$ the third moment thus gives one more fixed total.
The last column below records the orientations that force a parallel
matching. Their number is bounded by \eqref{eq:p10.1}, even though
each of them is allowed by the local profile tests. Form the eight columns
\begin{equation*}
(1,\ q,\ q(q-1),\ e,\ qe,\ \sigma,\ \mathbf1_{e>0},\ \mathbf1_{q=1}).
\end{equation*}
The dot product with either integer row in the following table is nonnegative \textbf{at every orientation}.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}l>{\hsize=1.4\hsize\linewidth=\hsize}>{\raggedright\arraybackslash}X>{\hsize=.6\hsize\linewidth=\hsize}>{\raggedright\arraybackslash}X@{}}
\toprule
Balanced count $z$ & Coefficients in column order & Maximum of the summed upper bound \\
\midrule
33--60 & $(-2530,1380,-115,9,-4,6,-848,1150)$ & $-210$ \\
61--77 & $(-88,48,-4,6,-1,0,-80,40)$ & $-28$ \\
\bottomrule
\end{tabularx}
\end{center}

For the pointwise check take each integer $1\le q\le11$, first with the balanced profile, then with every
positive-energy profile whose peak obeys the above limits for that $q$. For $q>6$ only the balanced profile is
possible. Evaluate the two dot products as integers. The least values are nonnegative. This procedure checks
the inequalities on a superset of the geometric possibilities. For the summed upper bound, the penultimate
coefficient is negative and $|B_X|\ge307-z$ by the ordering. The last coefficient is positive, so use
\eqref{eq:p10.1}. The remaining six sums are exact. In other words take the dot product with
\begin{equation*}
(307,18z,z(z-1),9758,510z+19074,1105,307-z,6).
\end{equation*}
The maxima on the two integer intervals occur at 60 and 61 respectively. Both are negative, contrary to the
pointwise inequalities. This excludes size 34. The proof covers all projections with at most six balanced
normals together, including the cases with five and six.

Sections~\ref{sec:p5}--\ref{sec:p6}, \ref{sec:p9} and~\ref{sec:p10} now exclude each multiplier from 2 to 16.
The boundary-size argument in Section~\ref{sec:p1} proves the stated spectral--tiling equivalence for every
nonempty subset of $\F_{17}^3$.

\section{Multiplier five at nineteen and thirty-one}\label{sec:p11}

Here the issue is the degree of an arbitrary chord form for a hypothetical $5p$-point pair. The projection
estimates force either a plane orientation using four directions or a form with several rational factors. At
$31$ counting the intersections of the factors eliminates the second possibility at degree nine.

For $k=5$, the determinant condition of Section~\ref{sec:p1}, the cube-root bound and the discrete capacity in
\eqref{eq:p2} leave only $p=19,31$ below degree ten. Indeed $p\le45$ by Theorem~\ref{thm:polar}(a). The
results through $13$ \cite{Aten,Fallon,FergusonIosevich,PengWu} and Theorem~\ref{thm:closure} dispose of the
smaller primes. For each prime from $19$ through $43$ at which $5$ has odd multiplicative order, test $7\le
b\le9$ and $0\le l\le b$ in \eqref{eq:p2} with the integer chord capacity. The surviving lowest degrees are
seven at $19$ and eight at $31$.

At $p=31$ degree eight is also impossible. The curve cut out by the two polar equations in
Section~\ref{sec:p2} has degree at most $\lfloor(8+1)^2/4\rfloor=20$. Since $155>8\cdot7$ and $h=5$,
Lemma~\ref{lem:difference} allows at most $7\cdot20=140$ points on that curve. Multiplication by a linear form
extends the contradiction to every smaller degree.

At $p=19$, the minimum mass of a cubic residue profile is exactly $95=5p$, so the small-degree residue
exclusion stops at degree two there. At $p=31$ the consecutive minima through degree seven are
$465,372,310,279,186,186,186$, all above 155. Thus any nonfull pencil there with a nonconstant profile has at
least ten unbalanced normals. These restrictions and the factor-charging bounds do not by themselves give the
target degree ten. The rigorous remaining chord-form degrees below ten are $7,8,9$ at $p=19$ and $9$ at $p=31$
under the further structural restrictions below. The result at 17 is independent of these gaps.

A short pencil imposes a further geometric restriction at both primes. Write $q_K=|D(S)\cap K|$ for a member
with a chord equation of degree $b\le9$. For $q_K\le4$, each section has at most five points by the line cap
and the planar direction lemma $n\le2q_K-3$ for a noncollinear section. All sections therefore have five
points. Any noncollinear one is the cross $\{0,\pm e_1,\pm e_2\}$ up to affine equivalence by
Section~\ref{sec:p5} and uses all four directions. Group the collinear sections by direction. A group of $t$
parallel five-point lines has a set of $t$ bases in the quotient with line cap $\lfloor p/5\rfloor$. It forces
at least
\begin{equation*}
A_p(t)=\begin{cases}
 0&t\le1,\\1&2\le t\le\lfloor p/5\rfloor,\\
 \lceil(t+3)/2\rceil&t>\lfloor p/5\rfloor
 \end{cases}
\end{equation*}
distinct factor lines through the group direction. Each two bases give a plane containing at least ten
directions by Cauchy--Davenport. Different groups force disjoint lists because their lines meet $K$ in
different points and none equals $K$. Thus $\sum_{i=1}^4 A_p(t_i)\le b$, using empty groups if necessary.
Maximizing $\sum t_i\le p$ over four nonnegative integers gives $14,16,18$ at $p=19$ for $b=7,8,9$. It gives
27 at $(p,b)=(31,9)$. Consequently $q_K\ge4$ everywhere. At $q_K=4$ there must be at least $5,3,1$ cross
sections in the respective cases at 19 and at least four at 31. The four allowed directions form a harmonic
quadruple, as is seen from the two axes and their two diagonals.

If no such four-direction line occurs, then $q_K\ge5$ everywhere. The full-layer minor excludes a full normal
on the partner, since its noncollinear full layer gives a pencil with at most four balanced directions. At 19,
\eqref{eq:pA3} gives $U=15$ as an upper bound on $q_K$. At 31 the residue minima and the absence of full
profiles give $U=22$. For $(a,b_0)=(5,b)$, formula \eqref{eq:pA5} then gives
\begin{equation*}
4l(U-5)(U-b)\ \ge\ 20b(p^2+p+1)-[1+(b+4)(p+1)]^2 ,
\end{equation*}
where $l$ is the number of distinct rational factor lines. At $p=19$ this would require at least fifteen,
eleven, or two factors for $b=7,8,9$, respectively. Hence a degree-seven or degree-eight chord form at 19 must
have a four-direction pencil, with at least five or three cross sections, respectively. At $p=31,b=9$ it
forces at least six factors. These alternatives quantify both remaining obstructions without assuming that
each five-point plane section is collinear.

At 31 we can exclude the entire alternative with no four-direction line. Assume $q_K\ge5$ everywhere, so
$U=22$, and let $N_D=|D(S)|$. Write $\Phi(n)=n^2-417n+44685$ for the right side of \eqref{eq:pA5}. We already
have $l\ge6$ for a degree-nine chord form. For six or seven factors, any nonlinear residual has degree at most
$9-l$ and at most $1+32(8-l)$ rational zeros. Thus $N_D\le197,187$ for $l=6,7$, respectively, also covering
complete splitting with repetitions. At eight factors the form splits, giving $N_D\le176$. At these three
upper endpoints $\Phi$ has values $1345,1675,2269$. All are strictly greater than $221l$, while \eqref{eq:pA5}
bounds the sum by $221l$. The polynomial decreases throughout the intervals in question. Consequently the
equation splits into nine distinct rational lines covering all of $D(S)$.

On any pencil of the partner with $z\ge21$ balanced normals there is a nonconstant profile, by absence of
fulls. The pencil bound gives local moment index at least $z$ on every nonconstant profile. If the pencil is
injective, Appendix~\ref{sec:appA} and the energy budget would give $(z-15)(32-z)\le65$. The only
possibilities $z=21,22$ give $66,70$. Hence an orientation $u$ of $S$ with $q_K\ge21$ must satisfy $e_S(u)=0$.
Let $m_0$ of the nine factors have $q_K\ge21$. With the other factors containing at most twenty directions,
\begin{equation*}
N_D\le180+2m_0,\qquad \Phi(N_D)\le1485+56m_0.
\end{equation*}
Indeed a factor with at most twenty points contributes at most $(20-5)(20-9)=165$ to \eqref{eq:pA5}, and the
remaining factors contribute at most 221 each. For $m_0=0,1,2,3$ the corresponding lower bounds on $\Phi$ are
$2025,1915,1813,1719$, all too large. Therefore $m_0\ge4$.

On the other hand a factor of weight $w_i=e_S(u_i)/M$ covers $155(4+26w_i)$ ordered chords. Together all nine
cover all $155\cdot154$ chords, so $\sum w_i\ge118/26>4$. Thus at least five factors have positive weight and
$m_0=4$. The five active weights have sum at least $118/26$, so every two sum to at least $118/26-3>1$. Each
intersection of two active lines therefore lies in $D(S)$ by the pencil energy identity \eqref{eq:p1}. Within
the five active lines, the sum of their sizes on $D(S)$ overcounts their union by at least four, since each
successive line after the first repeats at least one point. This holds even when all five are concurrent.
Consequently $N_D\le188-4=184$. Now $\Phi(N_D)\ge1813>1709=1485+4\cdot56$, a contradiction. A degree-nine
example at 31 would therefore have a harmonic four-direction line and at least four cross sections in its
orientation. This argument does not exclude that case.

\section{The elliptic quadric and the searches at 17 and 19}\label{sec:p7}

Appendix~\ref{sec:appB} reduces the affine-quadric problem to $z^2-xy=\delta$ with $\delta$ nonsquare. In the
dual model the points of $A$ are binary quadratics, and every difference splits into two distinct linear
factors. The root graph records one edge for each direction. Its multiplicative labels furnish both an
incidence estimate and a test for partial cliques.

\textbf{An incidence consequence of the product identity.} Let $S$ lie on the smooth elliptic quadric in the
affine model of Appendix~\ref{sec:appB} and let $A$ be its spectrum. Put $\gamma=\gcd(k,p-1)$. For $n=p+1$,
let $I_p(n)$ be the maximum number of incidences of $n$ distinct affine points and $n$ distinct affine lines
over $\F_p$. Then
\begin{equation}\label{eq:p8}
2|D(A)|\le\gamma I_p(p+1),\qquad
      (k+1)(p-1)\le2\gamma I_p(p+1).
\end{equation}

To prove \eqref{eq:p8}, use the root graph on the $p+1$ projective linear factors of binary quadratics. There is one
edge per chord direction of $A$. Write $F_u\overline{F_v}=C[u,v]^k$ on oriented edges, as proved in
Appendix~\ref{sec:appB}, using a fixed representative vector for each vertex. For fixed $v$, all its neighbors
have a prescribed class modulo $\F_p^\times$ in $\F_{p^2}^\times$, namely the class of $C/\overline{F_v}$.
Choose one representative $\alpha$ per class, and write
\begin{equation*}
F_u=\alpha_u a_u r_u^k,\qquad r_u\in\F_p^\times,
\end{equation*}
where $a_u$ is a representative modulo $(\F_p^\times)^k$ in $\F_p^\times$. The edge equation also prescribes
$a_u$ for all neighbors of $v$, because $\alpha_u\overline{\alpha_v}a_u a_v/C$ must be a $k$-th power in the
prime field. Set $P_u=u/r_u$. Along an edge, $[P_u,P_v]^k=\alpha_u\overline{\alpha_v}a_u a_v/C$, independent
of the neighbor. There are at most $\gamma$ possible nonzero brackets for each $v$, each prescribing one line
for $P_u$. The $P_u$ are distinct, and the line families for different $v$ have different directions. Place
the first line for each $v$ in one collection, its second in another, and so on. Each collection has at most
$p+1$ lines. Its incidences are at most $I_p(p+1)$ by padding with unused lines if necessary. Every oriented
edge appears, proving the first inequality.

For fixed $a\in A$, every other quadratic agrees with it at two distinct projective arguments. For each root
vertex $v$ the fiber through $a$ has at most $k$ points if collinear, and at most $2\deg_E(v)-1$ otherwise, by
the planar fiber bound in Appendix~\ref{sec:appB}. Therefore
\begin{equation*}
2(kp-1)\le\sum_v\max\{k-1,2\deg_E(v)-2\}
      \le(p+1)(k-1)+4|D(A)|.
\end{equation*}
After subtracting $(p+1)(k-1)$, the left side is $(k+1)(p-1)$.
This proves \eqref{eq:p8}.

\textbf{Incidence bounds.} For $n=p+1$ the point and line sets have equal
size and $n^{11}\ll p^{15}$. Thus the theorem of Stevens and de~Zeeuw
\cite[Theorem~3]{Stevens} gives $I_p(n)\ll n^{22/15}$, hence
$|S|\ll\gamma p^{22/15}$. A sharper estimate is available here because
the two sets are small relative to the characteristic. For $m$ distinct
affine points and $n$ distinct affine lines over $\F_p$ with $mn\le p^3$,
Lewko \cite[Theorem~1, (3)]{Lewko} bounds the number of incidences by
$3(mn)^{2/3}+m+n$. Since $(p+1)^2\le p^3$ for every odd prime,
\[
 I_p(p+1)\le J_p,\qquad J_p=3(p+1)^{4/3}+2(p+1).
\]
Substituting in \eqref{eq:p8} gives
\[
 |D(A)|\le\frac{\gamma J_p}{2},\qquad
 |S|=kp\le\frac{2p}{p-1}\gamma J_p-p.
\]
Both quantities are therefore $O(\gamma p^{4/3})$, with an absolute
implied constant. In particular, $k=2$ gives $\gamma=2$ and
$|D(A)|\le J_p$. The two possible brackets at a vertex are then opposite. In fact,
if $u,u'$ are distinct common neighbors of $v,w$ with $v\ne w$, the
ratios $[P_u,P_v]/[P_u,P_w]$ and $[P_{u'},P_v]/[P_{u'},P_w]$ have
equal squares. They are distinct because the ratio is a projective
coordinate. Thus they are negatives of one another, so the four points
form a harmonic quadruple.
The finite exclusions below use the root graph directly and are
independent of either incidence theorem.

\textbf{Complete quadric exclusion at 17.} Appendix~\ref{sec:appB} reduces the remaining quadric case to a
spectrum of binary quadratics with every nonzero difference of nonzero square discriminant. We find no clique
of size 34 in this graph at 17, even with no cap or root-product restrictions. The following gives a
reproducible finite proof.

Translate two clique members and change binary variables and scalar to make them $0,UV$. This is possible
since their difference splits into distinct linear factors. The common neighbors are exactly the triples
$(a,b,c)$ for which both $b^2-4ac$ and $(b-1)^2-4ac$ are nonzero squares. Two such triples are adjacent
precisely when their difference passes the same discriminant test. The transformations $(a,c)\mapsto(sa,c/s)$,
interchange of $a,c$, and $b\mapsto1-b$ preserve adjacency and the unordered anchors. Process their orbits in
lexicographic order of least remaining vertex. Fix that vertex as a third clique member, search its remaining
neighbors for $2p-3$ more, then remove its whole orbit. For the first occupied orbit of any proposed clique
the change to the representative preserves all earlier deletions.

At a search node, greedily partition candidates into independent color classes in order, always selecting the
least available vertex. A prefix ending before color $t$ cannot contain a clique of size $t$. Visit the
vertices of colors at least $t$ in reverse order, intersecting the remaining candidates with the chosen
vertex's neighbors, decreasing $t$ by one, and deleting the vertex after its branch. Any target clique is
tested at its last vertex in the coloring order. An empty required clique would signal success. No branch
reached it.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
$p$ & Common neighbors & Anchor-pair orbits & Recursive calls & Excluded clique size \\
\midrule
5 & 31 & 5 & 6 & 10 \\
7 & 89 & 9 & 35 & 14 \\
11 & 349 & 20 & 8,162 & 22 \\
13 & 575 & 27 & 136,096 & 26 \\
17 & 1,279 & 44 & 18,592,013 & 34 \\
\bottomrule
\end{tabularx}
\end{center}

The last row alone excludes all intermediate multipliers on $\Qd$ at $17$, since a larger clique contains a
clique of size $34$. The following second computation uses a different necessary condition at size $2p$. At
$19$ it is combined with a raw clique bound beginning at $3p$.

\subsection{A root-label test on partial cliques}

For $k=2$ the constant $C=(-2\eta)^k\prod_{s\in S}x_s$ of Appendix~\ref{sec:appB} is rational and nonzero. The
edge equation implies $F(u)/\overline{F(u)}=F(v)/\overline{F(v)}$ along every edge. On a connected component
all labels therefore have the form $\alpha f_u$ with $f_u\in\F_p^\times$. After dividing by the norm of
$\alpha$, the edge equations have the form $f_u f_v=c[u,v]^2$ for a nonzero scalar $c$. This admits an exact
test for each component. Root a spanning tree, set $\beta_{\rm root}=1$, and propagate
$\beta_v=[u,v]^2/\beta_u$. With root label $t$, the labels are $\beta_u t$ at even depth and $\beta_u c/t$ at
odd depth. Hence, writing $\lambda=t^2/c$, each edge imposes one of
\[
 \beta_u\beta_v=[u,v]^2,\qquad
 \lambda=[u,v]^2/(\beta_u\beta_v),\qquad
 \lambda=\beta_u\beta_v/[u,v]^2
\]
according as the parities are opposite, both even, or both odd. All prescriptions for $\lambda$ in a component
must agree. Allowing a free nonzero scalar for each component is necessary for realizability. Failure safely
discards a clique. Conversely these conditions solve the formal label problem because the norm map
$\F_{p^2}^\times\to\F_p^\times$ is surjective, so the component scaling can realize the required scalar for
fixed $C$.

A root has at most $c_p=p-1-\lfloor p/3\rfloor$ neighbors, since their edges give different quadratic
directions on the one projective line of forms divisible by its linear factor, and Appendix~\ref{sec:appA}
bounds their number. Each evaluation fiber also has at most $c_p$ points by the plane cap at multiplier two.
Fix either of the anchors $0,UV$. Each other form in a clique of size $2p$ agrees with that anchor at exactly
two arguments. If $n_u$ is the number of other chosen or still admissible forms agreeing there, a necessary
condition is
\[
              \sum_{u\in\PP^1(\F_p)}\min\{c_p-1,n_u\}\ge4p-2.
\]
These counts can decrease when candidates are removed. Deleting candidates which already violate the line cap,
degree cap or label test never removes a feasible continuation.

For the admissible search discard a third point on the anchor line. Partition the remaining vertices into orbits under
\[
 (a,b,c)\mapsto(ta,b,c/t),\quad(c,b,a),\quad(-a,1-b,-c),\qquad t\ne0.
\]
For a candidate clique select its first occupied orbit, take its representative, and retain every other vertex
from that orbit and the later ones. Greedy independent color classes give the same upper bound on extensions
as in the raw search. All four searches terminate by exhaustion.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}\toprule
$p$ & Target & Candidates & Orbits & $c_p$ & Calls & Maximum depth\\\midrule
11 &22&340&15&7&294&5\\
13 &26&564&21&8&3,195&5\\
17 &34&1,264&36&11&147,940&6\\
19 &38&1,764&45&12&739,327&7\\\bottomrule
\end{tabular}
\end{center}
Depth counts selected forms including the two anchors. In the raw graph $G_+(p)$ on all binary quadratics,
distinct vertices are adjacent when the discriminant of their difference is a nonzero square. The following
rows use no occupancy or root-label restrictions. The candidate counts refer to the common neighbors after two
anchors have been fixed. Each exhaustion proves $\omega(G_+(p))$ is strictly below the indicated target.
\begin{center}\small
\begin{tabular}{@{}rrrrrr@{}}\toprule
$p$ & Target & Candidates & Orbits & Calls & Maximum depth\\\midrule
17&68&1,279&44&12,542&6\\
17&51&1,279&44&320,378&7\\
19&57&1,781&54&2,789,832&8\\
19&76&1,781&54&92,639&6\\\bottomrule
\end{tabular}
\end{center}
The rows with targets $51$ and $57$ exclude all $k\ge3$ at the respective primes. Together with the admissible
searches and the classification in Appendix~\ref{sec:appB}, this proves Theorem~\ref{thm:surfaces}(b).

\section{Polynomial rulings, cones and changes of spectrum}\label{sec:rules}

\subsection{Cylinders and the missing slopes of a polynomial graph}

A cylinder has exactly $p$ generating lines with a common direction. Equality between their combined capacity
and $kp$ forces the occupation of every ruling. Missing slopes in a two-dimensional chart can consequently be
counted twice, once through the base polynomial and once through an equation on the partner.

Let $2\le d=\deg f<p$, take $J_i\subset\F_p$ with $|J_i|=k$, and set
\begin{equation*}
S=\{(i,f(i),s): i\in\F_p,\ s\in J_i\}.
\end{equation*}
No spectral hypothesis is needed for the missing-slope estimate below. In the direction chart $(1,m,l)$, let $L_m=\{l:[1:m:l]\notin
D(S)\}$, $\beta_m=|L_m|/p$, and $\alpha=k/p$. Put $g_m(i)=f(i)-mi$. Call $m$ exceptional if $g_m$ permutes the
field. Then
\begin{equation}\label{eq:cyl1}
\#\{\text{exceptional }m\}\le (p-1)\bmod d,\qquad
 \sum_{m\ {\rm nonexceptional}}\beta_m
 \le (d-1)\left(\frac{dp}{2(p-1)}\right)^2
                \left(\frac{1-\alpha}{\alpha}\right)^2.
\end{equation}
In particular, the number of missing chart directions is at most $p$ times the sum of the two right sides.

\textbf{Base chords.} Write $p-1=dq+r$, $0\le r<d$, and put $j=q+r$. Then $1\le j\le p-2$. For an exceptional
$m$, $\sum_i(f(i)-mi)^j=0$ in $\F_p$. As a polynomial in $m$, this sum has degree exactly $r$. The coefficient
of $m^r$ is $(-1)^{r+1}\binom jr\operatorname{lc}(f)^q\ne0$, since $i^r f(i)^q$ has degree $p-1$. Every higher
coefficient sums a polynomial in $i$ of degree less than $p-1$. Here the field power sums vanish in degrees
$0,\ldots,p-2$ and equal $-1$ in degree $p-1$. This proves the first assertion, including $r=0$.

Let $t_m=\#\{(i,j):i\ne j,\ g_m(i)=g_m(j)\}$. For every nonexceptional $m$,
\begin{equation}\label{eq:cyl2}
t_m\ge 2(p-1)/d.
\end{equation}
To see this, let $b_z$ be the number of preimages of $z$ and $a$ the number of missing values. The multiset of
excess values, with multiplicities $(b_z-1)_+$, and the set of missing values both have size $a>0$. Their
power sums agree through every positive degree $s<(p-1)/d$, by summing $g_m(i)^s$ and $i^s$. If $a<(p-1)/d$,
their first $a$ power sums agree. The recursion $j e_j=\sum_{s=1}^j(-1)^{s-1}e_{j-s}P_s$ for elementary
symmetric functions and power sums then identifies their two monic root polynomials, since $a<p$. This
contradicts disjoint support. Now $t_m=\sum_z b_z(b_z-1)\ge2a$, proving \eqref{eq:cyl2}. For prescribed $m$
and $\Delta\ne0$, at most $d-1$ ordered pairs counted by $t_m$ have $i-j=\Delta$. The equation
$f(j+\Delta)-f(j)=m\Delta$ has degree $d-1$ and leading coefficient $d\Delta\operatorname{lc}(f)\ne0$.

\textbf{Fourier estimate.} Use normalized cyclic coefficients $\widehat A(u)=p^{-1}\sum_{a\in A}\zeta^{ua}$,
so $\sum_{u\ne0}|\widehat A(u)|^2=(|A|/p)(1-|A|/p)$. For a base pair $(i,j)$ of slope $m$, the equation
\begin{equation*}
s-s'=(i-j)l,\qquad
                    (s,s',l)\in J_i\times J_j\times L_m
\end{equation*}
has zero solutions. Character orthogonality, divided by $p^2$, bounds its zero-frequency term by
\begin{equation*}
\alpha^2\beta_m\le
       \sum_{u\ne0}|\widehat J_i(u)|\,|\widehat J_j(u)|\,
                              |\widehat L_m((i-j)u)|.
\end{equation*}
Sum only over base pairs with nonexceptional slope. Write $W=\sum_{m\ {\rm nonexceptional}}\beta_m$. At fixed
$u\ne0$, apply Cauchy--Schwarz over these ordered pairs. The square root of the sum of $|\widehat
J_i(u)|^2|\widehat J_j(u)|^2$ is at most $\sum_i|\widehat J_i(u)|^2$. Each fixed $(m,(i-j)u)$ occurs at most
$d-1$ times by the displacement bound. The other square root is consequently at most
\begin{equation*}
\sqrt{(d-1)\sum_{m\ {\rm nonexceptional}}
                                  \beta_m(1-\beta_m)}
                    \le\sqrt{(d-1)W}.
\end{equation*}
Summing over $u\ne0$ and applying \eqref{eq:cyl2} gives
\begin{equation*}
\frac{2(p-1)}d\,\alpha^2 W
       \le \alpha^2\sum_{m\ {\rm nonexceptional}}t_m\beta_m
       \le p\alpha(1-\alpha)\sqrt{(d-1)W}.
\end{equation*}
For $W=0$ the assertion holds immediately. Otherwise division and squaring give \eqref{eq:cyl1}. This proof
allows different, arbitrarily chosen fibers $J_i$.

\textbf{Cylinder estimate.} If a member of an intermediate spectral pair lies in an affine image of $y=f(x)$,
with $z$ free and $2\le d=\deg f<p$, then $k\le2d^2\sqrt p$.

\emph{Proof.} There are $p$ vertical generating lines, each carrying at most $k$ points. Equality in $N=kp$
forces exactly $k$ on every line. The vertical direction occurs, so the spectral partner $A$ has $k$ points in
each plane $a_3=t$. A difference inside any such plane has direction $[a:b:0]$. Balance on $S$ says $i\mapsto
ai+bf(i)$ is a permutation, since each base index represents exactly $k$ points. By \eqref{eq:cyl1} at most
$d$ projective directions can occur in any of these planes combined, including $[1:0:0]$.

A noncollinear planar set determining $s$ directions has size at most $(s-1)^2$. In fact an outside point sees
all points of any occupied line in distinct directions different from the line's own direction. Thus every
such line through two points has at most $s-1$ points. Counting from one point gives $1+s(s-2)$. We may assume
$k>(d-1)^2$ and $k\ge2d$, since otherwise the asserted bound holds since $k<p$ and $d<p$. All $p$ layers of
$A$ are now collinear $k$-sets. For some direction $w$, $q_0\ge p/d$ of their lines are parallel to $w$.

Quotienting by $w$ sends these $q_0$ lines to distinct points of an affine plane, since their $a_3$
coordinates are distinct. Each quotient line contains at most $\lfloor p/k\rfloor$ of these points by the
original plane cap. Fix one base point $b$. The other $q_0-1$ points can be covered by $\lfloor q_0/2\rfloor$
lines avoiding $b$. Indeed, group them by direction from $b$. Each group has at most $\lfloor
p/k\rfloor-1\le\lfloor q_0/2\rfloor$ elements. If necessary, pad with one dummy singleton to obtain $2\lfloor
q_0/2\rfloor$ entries. In a list with each group consecutive, pair entries half a list apart. No pair lies on
the same line through $b$. A real point paired with the dummy uses any line through it avoiding $b$.

Multiply the equations of those covering lines, pulled back to three-space, by the $p-q_0$ equations $a_3-t$
of the remaining layers. The polynomial obtained has degree at most $p-\lceil q_0/2\rceil$. On $A$ it is zero
except on the $k$ points over $b$, on which it has one common nonzero value. Its sum over $A$ is nonzero
modulo $p$.

We may assume $p\ge4d^2$, since otherwise $k<p<2d\sqrt p$. The degree just obtained is at most $p-2$. Some
homogeneous moment $P_j(u)=\sum_{a\in A}(u\cdot a)^j$, with $1\le j\le p-\lceil q_0/2\rceil$, is a nonzero
polynomial. Indeed the constant sum is zero and the multinomial coefficients for each relevant monomial are
units. Every $u\in D(S)$ is balanced for $A$, hence $P_j(u)=k\sum_t t^j=0$. Homogeneity implies $P_j(1,m,l)$
is a nonzero polynomial of degree at most $j$. It vanishes at at most $jp$ pairs $(m,l)$. For the last bound,
take its degree $a$ in $l$. Its leading coefficient has at most $j-a$ exceptional values of $m$, and at all
remaining values there are at most $a$ roots. Thus
\begin{equation*}
\sum_m\beta_m\ge p-j\ge p/(2d).
\end{equation*}
Deleting the at most $d-1$ exceptional slopes leaves $W\ge p/(4d)$. By \eqref{eq:cyl1}, $W\le
d^2(d-1)p^2/k^2$. Together these yield $k^2\le4d^3(d-1)p\le4d^4p$, as claimed. $\square$

\subsection{A pencil of varying ruling directions}

\textbf{Linear ruling estimate.} Suppose an intermediate spectral set
$S$ lies on $z=xy+g(x)$. The multiplier $k=2$ is impossible for every
function $g\colon\F_p\to\F_p$. For a polynomial $g$ of degree
$3\le d<p$, put $R_{3,p}=0$ and, for $d\ge4$, set
\[
 R_{d,p}=\min\left\{(d-3)\sqrt p,\,
             p\left(\frac{d-3}{p}\right)^{1/2^{d-3}}\right\}.
\]
Then
\begin{equation}\label{eq:lin4}
 k\le 1+\sqrt{\frac{2p}{p-2}}\,\Lambda_d,\qquad
 \Lambda_d=\sqrt{p+(p-1)R_{d,p}}.
\end{equation}
For a cubic this reads $k\le1+\sqrt{2p^2/(p-2)}$. For every fixed
$d\ge4$ we obtain $k=O_d(p^{3/4})$ and $|S|=O_d(p^{7/4})$.
The second term in the minimum gives the elementary estimate
$k=O_d(p^{1-1/2^{d-2}})$ on its own. The two exponents agree at
$d=4$, and the first improves the exponent for every fixed $d\ge5$.

A normal that is constant on one ruling and balanced on $S$ uses
its entire quota for that value on the ruling. No selected point on
any other ruling can have the same value. The divided difference of
$g$ turns these exclusions into disjointness of translates.

\textbf{The partner and the projections of its layers.} The $p$ generating lines each carry precisely $k$
points, written $(j,s,js+g(j))$ for $s\in J_j$. Accordingly $[0:1:i]\in D(S)$ for every $i$. The projection of
the partner $A$ onto $(a_2,a_3)$ has multiplicity independent of $a_2$, by Fourier inversion. On each plane $a_3=z$ the total is therefore a
multiple of $p$ and at most $p$. Thus for some $k$-set $Z\subset\F_p$
and functions $b_z\colon\F_p\to\F_p$,
\begin{equation*}
A=\{(b_z(t),t,z):z\in Z,\ t\in\F_p\}.
\end{equation*}
Each occupied layer has $p$ points, so $[0:0:1]$ is a full normal of $A$.
This excludes $k=2$ by Theorem~\ref{thm:two}(a). More generally, on
$z=a(x)y+g(x)$ saturation puts $|\operatorname{im}(a)|$ distinct directions on a single projective line. The
pencil bound of Appendix~\ref{sec:appA} excludes $k=2$ whenever $|\operatorname{im}(a)|>p-1-\lfloor
p/3\rfloor$, including every permutation $a$. Assume henceforth $k\ge3$.

Fix $i$. In the plane $a_2+i a_3=h$ the $k$ points of $A$ are indexed by $z\in Z$, with $t=h-iz$. There are at
most \textbf{two} indices $i$ for which every such $h$-section is collinear. To prove this, assume there are
three. Fix any distinct $z_1,z_2,z_3\in Z$, and set $c_1=z_2-z_3,\ c_2=z_3-z_1,\ c_3=z_1-z_2$. For each of the
three $i$'s and every $h$, collinearity yields
\begin{equation*}
\sum_{a=1}^3 c_a b_{z_a}(h-iz_a)=0.
\end{equation*}
Represent the functions by polynomials of degrees at most $p-1$, so this identity in $h$ is polynomial. Let
$m$ be the greatest of the three degrees and let $B_a$ be their coefficients of degree $m$. If $m\ge2$, the
coefficient of $h^{m-r}$, for $r=0,1,2$, is a polynomial in $i$ of degree at most $r$, vanishing at three
distinct values. Its degree-$r$ coefficient gives $\sum_a c_a B_a z_a^r=0$, since $\binom mr\ne0\bmod p$. The
Vandermonde matrix is invertible, contradicting the choice of $m$. Thus all three functions are affine, which
would put $p$ points of $A$ on a line. This proves the assertion.

The planar direction estimate of Appendix~\ref{sec:appA} gives at least half as many directions as points in any noncollinear section.

Let $U_i$ be the set of all $-a$ for which $[a:-i:1]\in D(A)$. Directions within any one $h$-section have this
form since distinct points have distinct $z$. Put $\beta_i=|U_i|/p$ and $B=\sum_i\beta_i$. For at least $p-2$
indices the planar estimate applies to a noncollinear $k$-point section. Hence
\begin{equation}\label{eq:lin5}
B\ge (p-2)k/(2p).
\end{equation}
For such a normal $(a,-i,1)$, the entire $i$-th generating line of $S$ projects to $ai+g(i)$ and exactly fills
the quota there. Thus for \textbf{every} $i\ne j$, including exceptional indices,
\begin{equation}\label{eq:lin6}
(J_j+G(i,j))\cap U_i=\varnothing,\qquad
              G(i,j)=\frac{g(j)-g(i)}{j-i}.
\end{equation}
This follows by evaluating the normal on $(j,s,js+g(j))$. No point from a different line can take that value.

\textbf{Fourier estimate for the divided difference.} The exclusions in
\eqref{eq:lin6} concern only $i\ne j$. To obtain complete character
sums, extend $G$ by its polynomial value $G(i,i)=g'(i)$ and account for
the diagonal separately. For $u\in\F_p^\times$ let
$K_u(i,j)=\zeta^{uG(i,j)}$, with no normalization. For $i\ne i'$,
\[
 (K_uK_u^*)_{ii'}=\sum_{j\in\F_p}\zeta^{P(j)},\qquad
 P(j)=u\bigl(G(i,j)-G(i',j)\bigr).
\]
The top term of $g$ contributes
$\operatorname{lc}(g)(j^{d-1}+ij^{d-2}+\cdots+i^{d-1})$ to $G(i,j)$.
The $j^{d-1}$ terms cancel, as do the $j^{d-2}$ terms from the next
coefficient of $g$. Thus $P$ has degree exactly $m=d-2$, with leading
coefficient $u\operatorname{lc}(g)(i-i')\ne0$. Since $1\le m<p$,
the degree is prime to $p$. The Weil bound for a nontrivial additive
character \cite[Theorem~5.38]{LidlNiederreiter} gives
\[
               |(K_uK_u^*)_{ii'}|\le(m-1)\sqrt p=(d-3)\sqrt p.
\]
For $d=3$ this is the vanishing of a nonconstant linear sum, so
$K_uK_u^*=pI$. For $d=4$ the bound is $\sqrt p$.

For $m\ge2$ one can also bound the correlation by
$p((m-1)/p)^{1/2^{m-1}}$ using only differencing.
To see this for a degree-$m$ phase $P$, iterated Cauchy--Schwarz gives
\begin{equation*}
|\mathbb E_t\zeta^{P(t)}|^{2^r}\le
   \mathbb E_{h_1,\ldots,h_r}
     |\mathbb E_t\zeta^{\Delta_{h_1}\cdots\Delta_{h_r}P(t)}|.
\end{equation*}
Squaring the average groups the terms by $h=t'-t$. Each repetition applies Cauchy--Schwarz to the existing
increments. For $r=m-1$ the last phase is nonconstant linear whenever every increment is nonzero, since $m<p$.
The exceptional probability is at most $(m-1)/p$. The diagonal entries of the Gram matrix are $p$ and the off-diagonal
entries have modulus at most $R_{d,p}$. Its maximum absolute row sum
therefore gives $\|K_u\|_{\mathrm{op}}^2\le p+(p-1)R_{d,p}=\Lambda_d^2$.

Sum the intersections in \eqref{eq:lin6} over all $i,j$, including the diagonal, and divide each size by $p$.
The total is at most $B$ by \eqref{eq:lin6} and the diagonal bound $|U_i|/p$. In cyclic Fourier coordinates
the constant term is $p(k/p)B=kB$. At nonzero $u$, the remaining bilinear sum is bounded by
$\Lambda_d\|(\widehat U_i(u))_i\|_2\|(\widehat J_j(u))_j\|_2$, using the cyclic normalization above. Summing
in $u$, Cauchy--Schwarz and Parseval bound the total error by $\Lambda_d\sqrt{Bk}$, since
$\sum_{i,u\ne0}|\widehat U_i(u)|^2\le B$ and $\sum_{j,u\ne0}|\widehat J_j(u)|^2\le k$. Therefore $(k-1)^2
B\le\Lambda_d^2 k$. Substitution of \eqref{eq:lin5} proves \eqref{eq:lin4}. $\square$

\subsection{Quadratic and general polynomial slopes}

With nonlinear ruling slope, comparison of two rulings involves a dilation as well as a translation of the
fiber coordinate. For the quadratic model this gives a multiplicative-character matrix with an explicit Gram
matrix. For a general slope we instead count coincidences among affine maps parametrized by a plane curve.

\textbf{Exceptional plane orientations.} Let $A$ have $kp$ points in $\F_p^3$, plane cap $p$, and line cap
$k<p$. Fix an axis direction $w$ and consider the plane orientations containing it. Call an orientation
exceptional if every parallel plane contains exactly $k$ collinear points of $A$. If $\binom{k+2}{3}>kp$,
either $A$ is a union of $k$-point sets on parallel $w$-lines, or there are at most
$\lfloor(p-1)/(k-1)\rfloor$ exceptional orientations in this pencil.

\emph{Proof.} Remove all $k$-point $w$-lines from $A$, and call the remainder $A'$. In an exceptional
orientation a plane meeting a removed line contains that whole line, which exhausts its quota. Every point of
$A'$ therefore lies on a $k$-point line in $A'$ in that orientation, of direction different from $w$. For
different orientations these lines through the point are distinct, since the two plane direction spaces
intersect in $w$. If their number $M$ satisfies $1+M(k-1)>p$, they cannot all lie in one plane. Thus at every
point of $A'$ these line directions span three-space.

If $A'\ne\varnothing$, take a nonzero polynomial of least degree vanishing there. Its degree is at most $k-1$
by the strict monomial count in the hypothesis. Its restriction to each indicated line vanishes identically by
univariate interpolation. All three first derivatives therefore vanish at every point of $A'$. At least one
derivative is a nonzero polynomial of smaller degree, since the degree is positive and $<p$. This contradicts
minimality. $\square$

In particular when $k^2>6p$, the total number of exceptional orientations, over the entire dual projective
plane of \textbf{any} spectral member, is at most $(p+1)\lfloor(p-1)/(k-1)\rfloor$. At most one axis $w$ can
make $A'$ empty. If two axes did, a full line of the first direction and the $k$ full parallel lines of the
second direction through its points would put at least $k^2>p$ points in their common plane. Choose a
projective point outside the one possible exceptional pencil line in the dual plane. Its $p+1$ lines cover
that plane and each satisfies the exceptional-orientation lemma. When $h<k$ there are no such orientations at
all.

\textbf{The quadratic slope.} If a member is contained in $z=a(x)y+g(x)$, $\deg a=2,\ \deg g\le3$, then
$k^2\le6p$. In particular its size is at most $\sqrt6\,p^{3/2}$.

\emph{Proof.} Translation in $x$ completes the square in $a$. Rescale $z$ and subtract a constant multiple of
$y$ to make the leading coefficient one and the constant term zero in $a$. A shear of $y$ by an affine
function of $x$ absorbs the cubic and quadratic terms of $g$, and a shear and translation of $z$ absorb the
rest. These are affine changes. Thus take $z=x^2y$. Work by contradiction with $k^2>6p$. This implies $k\ge8$,
since $p>k$ suffices for $k\le6$ and the next prime after seven is 11. In particular $\binom{k+2}{3}>kp$.

All $p$ ruling lines must attain the cap $k$. Write
\begin{equation*}
S=\{(j,s,j^2s):s\in J_j,\ j\in\F_p\},
                 \qquad |J_j|=k.
\end{equation*}
For each square $m$, including zero, $[0:1:m]\in D(S)$. Thus on $A$ all planes $a_2+ma_3=t$ contain exactly
$k$ points. They have common axis direction $w=[1:0:0]$. If $A$ consisted entirely of full $w$-lines, their
quotient bases would form a noncollinear $p$-set (otherwise $A$ is planar). Each of the $(p+1)/2$ choices of
$m$ would give an injective functional on those bases. The planar lemma leaves at most $(p-1)/2$ injective
orientations. Thus the second conclusion of the exceptional-orientation lemma applies.

For $i\in\F_p$, define
\begin{equation*}
T_i=\{b\in\F_p^\times:[-b:-i^2:1]\in D(A)\},
            \qquad B=\sum_i |T_i|.
\end{equation*}
For all but at most $2\lfloor(p-1)/(k-1)\rfloor$ indices $i$, one of the planes with $m=i^2$ has $k$
noncollinear points. At least $(k+3)/2$ directions occur in this plane, by the planar lemma. Of these only the
axis $w$ and the direction with $b=0$ are lost in defining $T_i$. Consequently
\begin{equation}\label{eq:rule2}
B\ge [p(k-3)+2]/2.
\end{equation}

For $b\in T_i$ the corresponding projection of $S$ takes value $-bi$ on the entire $i$-th ruling, using all
$k$ places at that value. A different ruling $j$ cannot supply another such point. Solving the equality on
that ruling therefore gives
\begin{equation}\label{eq:rule3}
T_i\cap(i+j)J_j=\varnothing\quad(i\ne j).
\end{equation}
This is the multiplicative constraint specific to the quadratic ruling slope.

Put $J_j^*=J_j\setminus\{0\}$ and sum $I=\sum_{i+j\ne0}|T_i\cap(i+j)J_j^*|$. By \eqref{eq:rule3} only diagonal
terms can remain, whence $I\le B$. Expand in multiplicative characters $\chi$ of $\F_p^\times$, extended by
zero at zero. The trivial character contributes
\begin{equation*}
\frac1{p-1}\sum_i|T_i|\sum_{j\ne-i}|J_j^*|
             \ \ge\ (k-1)B.
\end{equation*}
For every nontrivial character the matrix $K_\chi(i,j)=\chi(i+j)$ has operator norm $\sqrt p$. Its row Gram
matrix is $pI_p-\mathbf J$. Diagonal entries are $p-1$, and for distinct rows the ratios $(i+j)/(i'+j)$ on the
common nonzero columns take every nonzero value except one, namely $1$. Character orthogonality gives the
stated off-diagonal entry $-1$.

Explicitly the character term, before division by $p-1$, is $u_\chi^T K_\chi v_\chi$, where
$u_\chi(i)=\sum_{b\in T_i}\overline{\chi(b)}$ and $v_\chi(j)=\sum_{s\in J_j^*}\chi(s)$, by the indicator
formula for $(i+j)s/b=1$. Their squared norms summed over all characters are $(p-1)B$ and
$(p-1)\sum_j|J_j^*|$, by multiplicative orthogonality. Cauchy--Schwarz over the characters bounds the total
nonprincipal error by $\sqrt{pB\sum_j |J_j^*|}\le p\sqrt{kB}$. Thus $(k-2)^2 B\le p^2k$. With \eqref{eq:rule2}
this gives
\begin{equation*}
(k-2)^2(k-3+2/p)\le 2pk.
\end{equation*}
For $k\ge8$, $(k-2)^2(k-3)/k\ge(3/4)^2(5/8)k^2>k^2/3$, contradicting $k^2>6p$. $\square$

\textbf{General polynomial slopes.} Let $S$ lie on $z=a(x)y+g(x)$, let $m=\deg a\ge2$, and bound both
polynomial degrees by $D$. Suppose $g\notin\operatorname{span}_{\F_p}\{1,x,a(x),xa(x)\}$. Then
$k=O_D(p^{7/8})$, unless the partner $A$ is a union of $p$ full $k$-point lines in direction $[1:0:0]$. That
exception is impossible if $|a(\F_p)|>(p-1)/2$. In particular, for \textbf{every} quadratic $a$ and
fixed-degree $g$, intermediate spectral density tends to zero with the stated power saving. For quadratic $a$
the displayed span is exactly the polynomials of degree at most three, already treated by the quadratic-slope
estimate.

\emph{Proof.} We can take $p>2D,\ k^2>6p,\ k\ge 2(m+1)$ because outside these ranges the bound follows
directly from $k<p$ or $k^2\le6p$ or $k<2(m+1)$, respectively. The rulings are saturated as before. Write
their parameters as $s\in J_j$, $|J_j|=k$. Define $T_i$ as before using $m_i=a(i)$ in place of $i^2$, namely
the nonzero $b$ with $[-b:-a(i):1]\in D(A)$. In the nonexceptional case of the theorem, the
exceptional-orientation lemma and the planar lemma give
\begin{equation*}
B=\sum_i |T_i|\ \ge\ [p(k-1)-m(p-1)]/2\ \ge\ pk/4.
\end{equation*}
Each slope value has at most $m$ preimages. If all axis lines are full, their $p$ quotient bases are
noncollinear, with an injective functional for each distinct $a(i)$, impossible above $(p-1)/2$ as in the
quadratic-slope estimate.

Introduce the polynomials in $j$
\begin{equation*}
D_i(j)=\frac{a(j)-a(i)}{j-i},\qquad
     G_i(j)=\frac{g(j)-g(i)}{j-i}
\end{equation*}
with their polynomial values on the diagonal. When $D_i(j)\ne0$ write $h_{ij}(s)=D_i(j)s+G_i(j)$, an
invertible affine map of the field. The quota at the $i$-th ruling now gives $T_i\cap h_{ij}(J_j)=\varnothing$
for $i\ne j$. Indeed equality would make $-bj+(a(j)-a(i))s+g(j)=-bi+g(i)$. Therefore the sum of these
intersections, with all admissible diagonal terms included, is at most $B$.

On complex functions on the field use counting norm and $U_h f(t)=f(h^{-1}t)$. Form the block matrix
$M_{ij}=U_{h_{ij}}$ for $D_i(j)\ne0$, zero otherwise. Let $\sigma$ be its norm on the direct sum of the
mean-zero spaces. Constants in each block supply at least $kB(p-m+1)/p$ to the intersection sum, because $D_i$
has at most $m-1$ zeros. The mean-zero contribution has absolute value at most $\sigma\sqrt{Bpk}$ by
Cauchy--Schwarz. As $p>2D$ and $k\ge 2(m+1)$, subtracting the upper bound $B$ gives $kB/4\le\sigma\sqrt{Bpk}$,
and hence $k\le8\sigma$.

We prove $\sigma=O_D(p^{7/8})$. For two row indices $i,i'$, the corresponding block of $MM^*$ on the mean-zero
spaces is the sum over admissible $j$ of the permutations for $h_{ij}h_{i'j}^{-1}$. At most $m$ indices $i'$
per $i$ have $a(i')=a(i)$, and their blocks have norm at most $p$. For all other pairs identify the affine map
$s\mapsto us+v$ with the plane point $(u,v)$. The block parameters run along
\begin{equation}\label{eq:rule3a}
u=D_i(j)/D_{i'}(j),\qquad v=G_i(j)-uG_{i'}(j).
\end{equation}
The parameter $u$ is nonconstant. Otherwise the same leading coefficients would give $D_i=D_{i'}$, and
clearing denominators would make $(i-i')a(j)$ affine in $j$. Each point of \eqref{eq:rule3a} occurs with
multiplicity at most $m-1$.

The Zariski closure over $K=\overline{\F_p}$ of the rationally parametrized image (with parameter in $K$) is
an irreducible plane curve of degree $e\le2D$. Indeed the projective parametrization has coordinates $D_i,\
G_iD_{i'}-D_iG_{i'},\ D_{i'}$, of degrees at most $2D$. Homogenize and cancel any common factor to obtain a
map from the projective parameter line. A general line cuts the image in $e$ distinct points and its pullback
has degree at most $2D$, giving the bound. The image cannot be a line. A nonvertical line would give $v=c+du$,
hence
\begin{equation*}
\big(g(j)-g(i)-c(j-i)\big)\big(a(j)-a(i')\big)
 =\big(g(j)-g(i')+d(j-i')\big)\big(a(j)-a(i)\big)
\end{equation*}
identically in $j$. The coefficient of $g(j)$ after canceling $g(j)a(j)$ is $a(i)-a(i')\ne0$, and the
remaining terms lie in the span of $1,j,a(j),ja(j)$. The same span over $K$ intersects rational polynomials in
the rational span, by row reduction. This contradicts the hypothesis.

Write $\nu$ for the multiplicities of the maps in this block and $r(h)=\sum_t\nu(t)\nu(h^{-1}t)$, now with
$h,t$ ranging over the affine \textbf{group}. Left multiplication by $h=(c,d)$ acts on its parameter plane by
$(u,v)\mapsto(cu,cv+d)$. The stabilizer of the nonlinear curve has order at most $e$ by the homothety argument
of Lemma~\ref{lem:capture}, which applies since $e<p$. For each stabilizing map, $r(h)\le(m-1)p$. For any
other map, B\'ezout gives $r(h)\le (m-1)^2 e^2$. Since $\sum_h r(h)=(\sum_t\nu(t))^2\le p^2$, we get
\begin{equation*}
\sum_h r(h)^2\le(m-1)^2(e+e^2)p^2.
\end{equation*}

Here is the operator estimate turning this count into a power saving. In the orthonormal additive character
basis indexed by $w\ne0$, $U_{c,d}$ sends the character at $v$ to that at $w=v/c$, multiplied by
$\zeta^{-wd}$. Thus
\begin{equation*}
\left\|\sum_h r(h)U_h\right\|_{\rm HS}^2
 =\sum_{c\ne0,w\ne0}\left|\sum_d r(c,d)\zeta^{-wd}\right|^2
 \le p\sum_h r(h)^2.
\end{equation*}
Here $\|\cdot\|_{\rm HS}^2$ sums squared matrix entries. For $L=\sum_t\nu(t)U_t$, the operator inside the norm
is $LL^*$. Therefore $\|L\|^4\le p\sum_h r(h)^2=O_D(p^3)$. Every nonexceptional block of $MM^*$ has norm
$O_D(p^{3/4})$. The operator norm of a self-adjoint block matrix is at most the maximum row sum of block
norms, by comparison on the vector of norms and the scalar row-sum bound. Hence $\sigma^2\le mp+O_D(p^{7/4})$.
This proves the theorem. $\square$

\subsection{Ordinary lines through an exterior point}

\textbf{Exterior identity.} For any $c\notin X$,
\begin{equation}\label{eq:cone7}
\sum_{x\in X} e_Y([x-c])=N(N-k).
\end{equation}
At least $s_0=\lceil k(p-1)/(p-k)\rceil$ of the lines through $c$ meet $X$ in a single point and have
direction in $B_Y$. If $R$ lines through $c$ cover $X$, then
\begin{equation}\label{eq:cone8}
\begin{array}{ll}
 c\notin X: & R\ge \left\lceil (N+(h-1)s_0)/h\right\rceil,\quad R\ge p+k,\\[2pt]
 c\in X: & R\ge\lceil(N-1)/(h-1)\rceil>p+1.
 \end{array}
\end{equation}

\emph{Proof.} Count triples $(y,y',x)$ with $y\ne y'$ and $(y-y')\cdot(x-c)=0$. For each ordered pair there
are $k$ choices of $x$, by exact balance even for the plane through $c$. For each $x$ there are $\sum_t
n_{Y,[x-c]}(t)(n_{Y,[x-c]}(t)-1)=N(k-1)+e_Y([x-c])$ choices of the ordered pair. Subtracting gives
\eqref{eq:cone7}. Every nonzero summand is at most $M=N(p-k)$ and belongs to a direction outside $D(X)$. Thus
no two summands of positive weight come from the same line through $c$, and each of these lines is ordinary.
This proves the count of singletons. Using the line cap gives $N\le hR-(h-1)s_0$. Using just the cap $k$
instead yields
\begin{equation*}
R\ge p+\frac{(k-1)(p-1)}{p-k}>p+k-1.
\end{equation*}
For an internal vertex, the $N-1$ other points contribute at most $h-1$ per line. Even with $h=k$,
$(p+1)(k-1)<kp-1$ since $k<p$. This proves \eqref{eq:cone8}. $\square$

For $x\ne0$, put $t=y/x$ in the equation $x^{d-1}z=y^d$. Its points then lie on the lines of directions
$[1:t:t^d]$. The points with $x=0$ lie on the $z$-axis. This gives the asserted cover by $p+1$ lines for every
$d\ge2$.

\subsection{Two spectra of the same set}

\textbf{Separation of distinct spectra.} Suppose $S,S'$ are two distinct spectra for the same $N$-point member
$A$. Put $\rho =|S\setminus S'|=|S'\setminus S|$. Then
\begin{equation}\label{eq:hom4}
\rho \ge 1+\sqrt{N/h}.
\end{equation}
In particular this holds for $S'=\lambda S+c$ whenever $\lambda\ne0$ and $S'\ne S$.

\emph{Proof.} For each $u\in D(A)$, the two projection histograms are identical. Cancel the common points. Fix
$x\in S\setminus S'$. For every such $u$ there must be a $y\in S'\setminus S$ with $u\cdot(x-y)=0$. Hence
$D(A)$ is covered by $l\le \rho $ distinct projective lines $K_i$, one possible line $(x-y)^\perp$ per $y$.
Full affine span gives $l\ge2$.

If all directions belong to at least two lines of this cover, there are at most $\binom l2$ directions.
Looking from one point of $A$ gives $N\le1+(h-1)\binom l2\le h(l-1)^2$. Otherwise choose a chord $ab$
belonging to just $K_i$, and let $H$ be its affine plane of that orientation through $a,b$. An outside point
exists by the plane cap. Its joins to $A\cap H$ can use only the other $l-1$ orientations. The corresponding
affine planes cut $H$ in at most $l-1$ lines, giving $|A\cap H|\le(l-1)h$. Now any point outside $H$ uses one
of those other orientations to $a$ and a \emph{different} one to $b$, since a common orientation would contain
$ab$. Each ordered choice specifies one affine line. Thus there are at most $(l-1)(l-2)h$ outside points.
Addition proves $N\le h(l-1)^2\le h(\rho -1)^2$. An invertible homothety permutes the bins of every balanced
histogram, giving the stated application. $\square$

On $\mathcal Q_\delta=\{(x,z,y):z^2-xy=\delta\}$, with $\delta$ nonsquare, $0$ is exterior. If $S=-S$, every
occupied line through 0 contains a pair, contradicting the positive exterior identity just proved. Thus
\eqref{eq:hom4} applies to $\rho =a_0=|\{s\in S:-s\notin S\}|$. At $k=2$ the number is even and
\begin{equation}\label{eq:hom5}
a_0\ \ge\ 2\left\lceil\frac{1+\sqrt p}{2}\right\rceil.
\end{equation}
This argument also applies away from quadrics. For an exterior center $c$, $S'=2c-S$ differs from $S$ by the
exterior identity, and every unpaired point contributes to the left side of \eqref{eq:hom4}. In unrestricted
three-space distinct unpaired points can share a ray. On this quadric the radial line contains only the two
antipodes.

\subsection{Additional restrictions on the root graph}

For $k=2$, write the component equation from Section~\ref{sec:p7} as $f(u)f(v)=c_0[u,v]^2$. A nonsquare $c_0$
makes the signs of the quadratic characters of the two labels opposite, giving a bipartition. At a vertex
represented by $(1,0)$, represent its neighbors by $(t,1)$. Every neighbor has the same label $b_0$, so a pair
of adjacent neighbors satisfies $(t-t')^2=b_0^2/c_0$. If this is solvable, all these edges belong to a single
additive step cycle of length $p$. The neighborhood has at most $c_p<p$ vertices and therefore induces a union
of paths and isolated vertices. In particular the graph contains no wheel, even as a noninduced subgraph.

For completeness the component bound combines with \eqref{eq:hom5} as a maximum. Remove antipodal pairs from
$F$. Each removed product is rational because $L_{-s}=-\overline{L_s}$. In the remaining product $G$ of degree
$a_0>0$, a linear factor and a conjugate linear factor cannot agree projectively because the ratio
$(z-\eta)/x$ recovers $x,z$ from its two field coordinates, and conjugation corresponds exactly to replacing
$s$ by $-s$. Thus $G-\theta\bar G$ is nonzero and has at most $a_0$ projective zeros for every phase $\theta$.
Each component has constant phase and hence at most $a_0$ vertices. The exterior singleton lower bound from
the exterior identity also applies. None of these lower bounds exceeds $2p$ automatically.

There is also a section bound on $\Qd$. For a chord equation of degree $b\ge3$, a section with more than
$2(b-1)$ points lies on a geometrically irreducible conic, since the elliptic model has no rational lines.
From one of its points the other points determine more than $b$ directions on its projective line. Remove that
line factor from the chord equation. The conic image from each outside point meets the residual form in more
than $2(b-1)$ points and so is a component. The homothety argument in Lemma~\ref{lem:capture} allows at most
two centers per conic. There would be at most $b-1$ exterior selected points, contradicting $N-p\ge p$. Thus
each plane contains at most $2(b-1)$ selected points.

\section{The role of dimension and the remaining obstructions}\label{sec:dimension}

The use of three-space enters when two coprime surfaces cut out curves. In four-space they can have a
two-dimensional intersection. A family of actual spectral pairs makes the difference visible already at degree
three.

For odd $p$ and a nonsquare $\nu$, use the pair constructed by Ferguson and Sothanaphan \cite{FergusonSothanaphan}
\begin{equation*}
\begin{array}{ll}
 X_1(s)=(s^2,s,s,0),& X_2(s)=(\nu s^2,\nu s,s,1-\nu),\\
 Y_1(t)=(0,2t,0,t^2),&Y_2(t)=(1,0,-2\nu t,\nu t^2).
\end{array}
\end{equation*}
An intra-branch frequency difference is a nonconstant affine function on each spatial branch. For the cross
difference $Y_2(t)-Y_1(u)$ the two restrictions are $(s-\nu t-u)^2-(\nu t+u)^2$ and $\nu(s-t-u)^2-(\nu
t+u)^2$. Squares together with nonsquare multiples of squares take every value twice, including zero. Both
branches on either side are parabolas in parallel layers, hence their union is a cap. For coordinates
$(a,b,c,h)$ the two nonzero cubics
\begin{equation*}
h(b^2-\nu c^2+ah),\qquad a(c^2-\nu b^2-4\nu ah)
\end{equation*}
vanish on $D(X)$ and $D(Y)$, respectively. Within a branch the first factor vanishes. Between branches direct
substitution kills the second factor. Thus a genuine cap of size $2p$ in dimension four has a cubic chord form
for every odd $p$. The verifier checks every ordered-side balance histogram, the cap condition, and both
cubics for $p=5,7,11,13,17$.

On both members of this pair the first nonzero moment has degree $m+1=(p+1)/2$. Below $m$, every monomial
restricts on each branch to a univariate polynomial of degree $<p-1$, whose sum vanishes. At $m$ the only
potentially contributing monomials are $x_1^m$ and $y_4^m$ on the respective sides. Their leading coefficients
on the two branches sum to $1+\nu^m=0$. At $m+1$, $x_4x_1^m$ and $y_1y_4^m$ each isolate the second branch
with a nonzero coefficient of the power $p-1$. Thus at $17$ the four-dimensional pair realizes the degree nine
excluded for a three-dimensional cap by the triple count in Section~\ref{sec:p6}.

Both four-dimensional members are Sidon sets. On $X$ a nonzero within-branch difference recovers $s-t$ and
$s+t$ from the linear and quadratic coordinates, and the two linear coordinates distinguish the branches. For
a cross difference the fourth coordinate specifies the orientation, and the two linear coordinates recover
both parameters. On $Y$ the first coordinate distinguishes cross differences and the linear coordinates
isolate their two parameters. Within either branch its linear and quadratic terms recover the ordered pair.
Thus for each member of size $N$, the additive energy is exactly $2N^2-N$. Dimension-free arguments that
require a positive energy increment at a spectral pair already fail on this example.

\subsection{Light planes and the degree of a complete intersection}

For $p>3,\ 2\le k\le p/3$, let $J\subset\F_p$ have size $k$, and take
\begin{equation*}
X_J=\{(i,i^2,i^3+a):i\in\F_p,\ a\in J\}.
\end{equation*}
Vertical lines have at most $k$ points, and all other lines have at most two since their projections meet the
base parabola in at most two points. A plane with nonzero third coefficient meets each of the $k$ cubic
branches in at most three points. A plane with zero third coefficient meets at most two generating lines. Thus
the plane cap is $3k\le p$, and every plane above $3k$ can be removed with no loss of variance. The total
variance is $T$ by \eqref{eq:p1}.

For a normal $(a,b,c)$ with $c\ne0$, balance is equivalent to $ci^3+bi^2+ai$ permuting the field. In fact the
projection histogram is the convolution of the value histogram with $\mathbf1_{cJ}$. At every nonzero
frequency the latter has nonzero Fourier coefficient by the cyclotomic minimal polynomial and $0<k<p$. For
$p\equiv2\pmod3$ a translation of $i$ removes the quadratic term. Among $i^3+ui$ at most one can be a
permutation by the exceptional-slope calculation in Section~\ref{sec:rules} with $d=3$, and $u=0$ works since
cubing permutes the field. Thus the balanced projective normals are exactly $3ac=b^2$, including $[1:0:0]$
when $c=0$. For $p\equiv1\pmod3$, the same power-sum argument gives zero finite permutation slopes for
$i^3+ui$, leaving only $[1:0:0]$. In the former case there are $p+1$ balanced normals spanning three
dimensions. Nevertheless the smooth projective conic meets each projective line in at most two points, whereas
a noncollinear triple in a candidate spectrum gives three distinct directions on the projective line of its
affine plane. A collinear spectrum has size at most $p$. This explains exactly why $X_J$ fails as a spectral
example in both congruence classes.

For an arbitrary finite set $A$, let $r_A(w)=|\{(a,a'):a-a'=w\}|$ and $E(A)=\sum_w r_A(w)^2$. In the preceding
example a nonzero difference of first coordinates together with the second-coordinate difference recovers the
two ordered base parameters, since $p$ is odd. For equal base parameters the last-coordinate differences
instead have multiplicities $p r_J(w)$. Consequently
\begin{equation*}
E(X_J)=\big(p(p-1)+p^2\big)E(J).
\end{equation*}

Rich-plane incidence inequalities, including the point-plane estimates of Rudnev \cite{Rudnev}, do not use the
realizability of all balanced normals as the direction set of a common partner. Here every plane is light and
the balance locus can still be a smooth conic.

\textbf{The cubic Hilbert bound.} Let $m=(p-1)/2$, and let $H_S(t)$ denote the rank of evaluation through
total degree $t$. On every intermediate spectral member
\begin{equation*}
N\le H_S(m)+H_S(m-1).
\end{equation*}
Indeed, on $S\times S$ the matrix with entries $P_{A,p-1}(x-x')$ equals $-k(J-I)$ by the exact histograms. It
has rank $N$ over $\F_p$, since $J^2=0$. In the binomial expansion each term either has $x$-degree at most $m$
or $x'$-degree at most $m-1$. The first sum has column rank at most $H_S(m)$, the second row rank at most
$H_S(m-1)$. If a cubic contains $S$, its multiples give
\begin{equation*}
H_S(t)\le \binom{t+3}{3}-\binom{t}{3}
                       =(3t^2+3t+2)/2.
\end{equation*}
Thus $kp\le3m^2+2$, including reducible cubics. More generally the difference is
$\binom{t+3}{3}-\binom{t+3-s}{3}$ for degree $s$, with a binomial interpreted as zero if its top index is
below three. For fixed $s$ the resulting bound has leading term $sp^2/4$.

\textbf{Sharp order of the ordinary three-surface count.} There exist sets in affine three-space over
arbitrarily large prime fields, with line cap two and plane cap three, having $q^3$ points, minimum equation
degree at least $q/3$, and lying in a proper intersection of three surfaces of degrees $O(q)$. Thus supplying
independent cuts of degrees comparable to $d$ and the geometric caps cannot improve the exponent in the bare
product-of-degrees bound. This statement concerns that counting step. Whether the full chord identity forces a
better exponent at intermediate cardinality remains open.

To construct the sets, start with the integer grid $\{0,\ldots,q-1\}^3$, $q\ge2$. Choose an invertible
rational linear change $(t,y,z)$ with all grid heights $t$ distinct, by avoiding finitely many hyperplanes.
Apply the polynomial automorphism
\begin{equation*}
(t,y,z)\longmapsto(t,y+\lambda t^2,z+\mu t^3).
\end{equation*}
For each triple the determinant in columns $1,t,y+\lambda t^2$ has nonzero leading coefficient in $\lambda$,
by Vandermonde. For each quadruple the determinant in the four coordinate columns has nonzero $\lambda\mu$
coefficient by the same argument. Choose rational $\lambda,\mu$ avoiding these finitely many zeros. Reduction
at all sufficiently large primes preserves the nonvanishings and the coordinate change. A polynomial of degree
$<q/3$ on the image pulls back to degree $<q$ on the grid. Successive univariate interpolation makes that
pullback zero identically, and the change is invertible. Conversely all functions on the grid interpolate in
total degree $3(q-1)$ by tensor interpolation, hence in degree $9(q-1)$ on the image by the inverse change.
Put $R=9(q-1)+1$. For each of the three coordinates subtract from its $R$-th power a degree-$<R$ interpolant.
The resulting equations have pure-power top parts with no common projective zero and finite common affine
locus (reduce any monomial containing an $R$-th power to lower total degree). This proves the claim. Here the
primes can be much larger than the sets, and no degree-$O(q)$ chord form or spectral partner is asserted.

\subsection{Balanced normals as a polynomial system}

\textbf{The lower-moment equations.} On $\mathbf P^2(\F_p)$, the common zeros of $P_1,\ldots,P_{p-2}$ are
exactly the balanced and the full normals, assuming the plane cap. Over $K=\overline{\F_p}$ the projective
system consisting of these forms and
\begin{equation}\label{eq:ideal2}
\Gamma_i(u)=u_i^p+k^{-1}P_{p-1}(u)u_i,\qquad 1\le i\le3,
\end{equation}
cuts out exactly the balanced rational normals as reduced points.

\emph{Proof.} The functions $1,t,\ldots,t^{p-2}$ on $\F_p$ are independent. Their common perpendicular is the
line of constants, since $\sum_t t^j=0$ for $0\le j\le p-2$. Thus the lower equations, including $P_0=0$, say
that the integer histogram is constant modulo $p$. A nonzero constant and the plane cap force identical
integer counts, hence balance. A zero constant forces a full normal. For a constant residue $c$, the critical
power gives $P_{p-1}=-c$. On the chart $u_l=1$, subtracting $u_i\Gamma_l$ from $\Gamma_i$ gives $u_i^p-u_i$.
The quotient by these two coordinate equations is a product of copies of $K$, by their distinct linear roots.
Adding equations keeps exactly the surviving factors, so the result is reduced. The equation $\Gamma_l=0$
selects $c=k$. In fact that selection suffices even without the plane cap, because each count congruent to $k$
is at least $k$, and their sum is $kp$. $\square$

\textbf{Tangent directions.} At a rational balanced $u$, let
\begin{equation*}
c_t=k^{-1}\sum_{u\cdot x=t}x,\qquad
    W=\operatorname{span}_K\{c_t-c_0:t\in\F_p\}.
\end{equation*}
The affine tangent space of the cone cut out by $P_1,\ldots,P_{p-2}$, expressed in displacement vectors at
$u$, is $Ku+W^\perp$. Its projective tangent dimension is $3-\dim W$. In particular if the centroids span
affine three-space, $u$ is an isolated reduced projective point of the lower-moment system.

\emph{Proof.} The derivative in direction $v$ of $P_j$ at $u$ is $jk\sum_t t^{j-1}v\cdot c_t$. The common
perpendicular of $1,t,\ldots,t^{p-3}$ on $\F_p$ is spanned by $1,t$, by independence, dimension and the power
sums. Thus $v\cdot c_t=A+Bt$. Since $u\cdot c_t=t$, this is equivalent to $v-Bu\in W^\perp$. The summands are
disjoint for the same reason. Taking the projective tangent quotient by $Ku$ proves the formula. In dimension
zero for the tangent space the local maximal ideal is its own square and hence zero by Nakayama's lemma.
$\square$

For $k=2$ this says that a positive-dimensional projective component of the common zero locus of
$P_1,\ldots,P_{p-2}$ through a balanced $u$ forces all the paired midpoints into one plane. If all the
gradients vanish, the midpoints lie on one affine line. In the planar-midpoint case there is an independent
$v$ with $v\cdot c_t=A+Bt$. In the planar projection with coordinates $u\cdot x,v\cdot x$, the two values in
each fiber are exchanged by $(t,s)\mapsto(t,2A+2Bt-s)$, including coincident projected values.

A comparison of numerical ranks of coordinatewise lower sets supplies no chord identity $H(x-x')=0$ of a
prescribed degree on the Cartesian square. The argument for Lemma~\ref{lem:capture} uses this identity at
every selected vertex. A common curve in the lower-moment locus also need not survive after the degree-$p$
equations are imposed.

\subsection{A coupled pairing through degree one less than the characteristic}

Let $w=T-1$ in $\F_p[T]/(T^p-1)$ and $M_{yx}=T^{y(x)}$ with conjugation $T\mapsto T^{-1}$. The cyclotomic
histogram identity gives $M^*M=kw^{p-1}(J-I)$ since $\sum_tT^t=w^{p-1}$. The top coefficient contributes even
when all the lower mixed moments vanish.

\textbf{Weighted pairing.} Write $e=p-1$ and $V_j(X)$ for evaluations through degree $j$, with $V_{-1}=0$. For
$f\in V_{r-1}(X)^\perp$, $0\le r\le e$, define the ternary form
\begin{equation*}
A_r(f)(y)=\frac{1}{r!}\sum_{x\in X} f(x)(y\cdot x)^r.
\end{equation*}
For $g\in V_{s-1}(X)^\perp$ and $r+s\le e$,
\begin{equation}\label{eq:pair8}
(-1)^r\sum_{y\in Y} A_r(f)(y)A_s(g)(y)=
 \begin{cases}
  0,&r+s<e,\\[2pt]
  k\big((\sum_X f)(\sum_X g)-\sum_X fg\big),&r+s=e.
 \end{cases}
\end{equation}
For $d_X=d_Y=d\le p-2$, put $i=\lfloor d/2\rfloor,\ j=\lceil d/2\rceil,\ q_t=\binom{t+2}{2}$. Let $a,b$ be the ranks of the matrices
\begin{equation*}
B_X^{i,j}=\left(\sum_{x\in X}x^{\alpha+\beta}\right)_{|\alpha|=i,\ |\beta|=j},
       \qquad B_Y^{i,j}=\left(\sum_{y\in Y}y^{\alpha+\beta}\right)_{|\alpha|=i,\ |\beta|=j}.
\end{equation*}
These are the middle catalecticant ranks of the two leading forms, namely the ranks of the maps obtained by
taking all partial derivatives of order $j$. They satisfy
\begin{equation}\label{eq:pair9}
2a+b\le q_i+q_j,\qquad a+2b\le q_i+q_j.
\end{equation}

\emph{Proof.} In the equal-characteristic group algebra use $\tau=\log(1+w)$ truncated through degree $e$. The
inverse exponential, the binomial identity $T^c=\sum_{j=0}^e c^j\tau^j/j!$, and $\overline{\tau}=-\tau$ hold
through that degree by the formal identities with denominators prime to $p$. In particular $w^e=\tau^e$. The
vector $Mf$ starts in order at least $r$ with coefficient $A_r(f)|_Y$. Contract $M^*M=kw^e(J-I)$ with $f,g$
and take the coefficient of $\tau^{r+s}$. This proves \eqref{eq:pair8}, including $r=0$ or $s=0$.

For $D=d_X\le p-2$ and $0\le t\le D$, take $f$ to be the evaluation of a homogeneous polynomial of degree
$D-t$ on $X$. Its product with any polynomial of degree below $t$ sums to zero, by the multinomial expansion
in degrees below $D$. Thus $f$ is admissible in \eqref{eq:pair8}. Let $U_t$ be the space of all forms $A_t(f)$
so obtained. In the monomial bases the map has matrix $D_t B_X^{t,D-t}$, with
$(D_t)_{\alpha\alpha}=1/\alpha!$. Equivalently $A_t(f)=f(\partial)P_{X,D}/D!$ for the polynomial defining $f$.
This identifies the catalecticant and gives $\dim U_t=\dim U_{D-t}$.

In the equal-degree case $D=d=i+j$, both $U_i,U_j$ have dimension $a$. The bilinear form on degrees $i,j$
given by multiplication and summation over $Y$ has matrix $B_Y^{i,j}$. By \eqref{eq:pair8} it vanishes on
$U_i\times U_j$. As a map from the degree-$j$ space into the dual degree-$i$ space, it takes $U_j$ into an
annihilator of dimension $q_i-a$. The other columns span at most $q_j-a$ further dimensions. Thus $b\le
q_i+q_j-2a$. Exchanging the sides proves \eqref{eq:pair9}. In even degree $2r$ the matrix identities are
$ABA=BAB=0$ with $A=B_X^{r,r}$ and $B=D_r B_Y^{r,r}D_r$. $\square$

For unequal first degrees $D=d_X>d_Y$, both at most $p-2$, the middle catalecticant of $P_{X,D}$ has rank
strictly less than $q_m,\ m=\lfloor D/2\rfloor$. Otherwise $U_m$ contains every ternary $m$-form, hence $U_t$
contains every $t$-form for $t\le m$ by taking further derivatives. Each monomial of degree $t$ is such a
derivative up to a nonzero scalar because $m<p$. Split $d_Y=i'+j'$ with both indices at most $m$, possible
since $d_Y<D$. By \eqref{eq:pair8} all products of degree-$i'$ and degree-$j'$ forms sum to zero on $Y$. Those
products span the degree $d_Y$ forms, contradicting its first nonzero moment.

The upper bounds on the middle ranks complement Pullagurla's apolarity inequality
\cite[Theorem~2]{PullagurlaTwo}. They concern the two first moment forms at a common degree. A lower set with
the same ranks need not supply any direction form of that degree.

\subsection{Open cases}

At fixed $k$, every plane section of a bounded-degree surface without geometric plane components contains
$o(p)$ selected points. Bounding the total density on every smooth projective cubic, with $k$ allowed to vary,
remains open. The ruled cubic $ZW^2=X^2Y$ is singular at infinity and its proof uses the occupied rulings. The
general cardinality deficit $p-k>5p/21$ of Wu and Peng \cite{WuPeng} is not improved by these arguments. In
particular neither the quadric exclusion over $\F_{19}$ nor the growing degree bound decides whether an
unrestricted spectral pair of size $2p$ exists in prime three-space.

\appendix

\section{Direction and pencil estimates}\label{sec:appA}

We collect the direction estimates used in the finite proof and in the linear bound. Here $K_v$ is always the
projective annihilator, $r=p-k$, $w_S=e_S/M$, and $W=T/M$. The distinction between ordinary projective lines
and line factors is necessary in both the weighted incidence count and the parallel-layer argument.

Throughout the appendices write $Q=p^2+p+1$, $m=(p-1)/2$, $w_S=e_S/M$ and $W=T/M$. Line factors refer to
distinct projective lines defined over the prime field.

\textbf{Charging chords to line factors.}  Suppose a degree-$d$ form, $d<p$, vanishes on $D(Y)$. For its $l$
distinct rational line factors $K_{u_i}$ put $\rho =d-l$, $\delta_0=\sum_i(1-w_Y(u_i))$, and
$B(l)=l(p-1)-(r/p)\binom l2$. Then
\begin{equation*}
|D(Y)|+p(N-1)/r\le dW+(p+1-d)\sum_i w_Y(u_i).
\end{equation*}

The number of ordered chords covered by the factors, divided by $N$, is at most $B(l)-(r/p)(p-l+1)\delta_0$. In particular $d\ge k+1$.

\emph{Proof.} Sum \eqref{eq:p1} over $D(Y)$. An ordinary line meets the zero set in at most $d$ points, and a
factor contains at most $p+1$, proving the displayed factor inequality. Before subtraction of overlaps, factor
$i$ covers $N(k-1)+e_Y(u_i)=N(p-1)-M(1-w_Y(u_i))$ ordered chords. At a point $v$ on $a\ge2$ factors,
\eqref{eq:p1} gives
\begin{equation*}
C_Y(v)\ge(M/p)\Big(a-1-\sum_{i:v\in K_{u_i}}(1-w_Y(u_i))\Big).
\end{equation*}

Subtract $(a-1)C_Y(v)$ for each such point. Use $(a-1)^2\ge\binom a2$, $\sum_v\binom a2=\binom l2$, and
$\sum_{v\in K_{u_i}}(a-1)=l-1$ on each factor. This gives the stated covered-chord bound.

If $z$ directions are left and $A$ is their chord count divided by $N$, the line cap gives $A\le(h-1)z$. After
removing one copy of each factor, any ordinary line meets the remaining directions in at most $\rho $ points.
Summing \eqref{eq:p1} over these directions yields $rz+pA\le \rho (p^2-k-rl+r\delta_0)$. Combining the two
bounds gives

\begin{equation*}
\begin{split}
 N-1\le B(l)&+\frac{\rho (h-1)(p^2-k-rl)}{p(h-1)+r}\\
 &-r\delta_0\left(\frac{p-l+1}{p}
                  -\frac{\rho (h-1)}{p(h-1)+r}\right). \end{split}
\end{equation*}

The parenthesis is positive since $\rho +l<p$. Also $(h-1)(p^2-k)/(p(h-1)+r)<p-1$, since $h<p$. It follows that $kp-1\le d(p-1)$, excluding $d\le k$.

\textbf{Full layers and Lagrange interpolation.}  For a full normal $u$ of $Y$ put $s_u=|K_u\cap B_X|$. Then
$s_u\ge1$, $|Z_Y|\ge ps_u$, and $\sum_{u\ {\rm full}}s_u\le d_Y$. For every full normal $s_u\le(p-1)/2$ and
$d_Y\le k-1+(p-1)/2$. Two distinct full normals imply $d_Y\le2k-2$. If their occupied level sets are $I,J$,
their cell multiplicities satisfy
\begin{equation*}
m_{ij}=\frac{H_0(i,j)}{G_I'(i)G_J'(j)}\pmod p,\qquad
 G_I(z)=\prod_{i\in I}(z-i),\quad \deg H_0\le2k-2-d_Y.
\end{equation*}

The integer entries are between $0$ and $h$, and each row and column sums to $p$.

\emph{Proof.} For $v\in K_u\cap B_X$ the entire pencil energy of $Y$ is $M=e_Y(u)$. Its other $p$ normals are
balanced. The full profile also annihilates $P_{Y,d_Y}$ modulo $p$, so $K_v$ is a factor. For fixed $u$ these
lines meet only at $u$, giving at least $ps_u$ balanced points. Lines obtained from different full normals are
distinct since each has a unique unbalanced point.

Put $m=(p-1)/2$. In a $p$-point layer select a point $a$ such that every line through it contains at most $m$
other points. If a line contains more than $m+1$ points, take $a$ off it, using the line cap. Group the other
$2m$ points by direction from $a$, and pair positions $i,i+m$ in the grouped list. Each pair spans a line
missing $a$. The product of these $m$ equations isolates $a$ in the layer, so some binary moment of degree at
most $m$ has nonzero sum there. Its homogeneous moment polynomial vanishes at each functional perpendicular to
a missing direction, since that projection of the $p$ points is bijective. There are at most $m$ missing layer
directions, including every member of $K_u\cap B_X$. Multiplying the separator by the $k-1$ other layer
equations isolates $a$ in $Y$, proving the degree bound.

For two full normals, every monomial $i^\alpha j^\beta$ with $\alpha+\beta<d_Y$ annihilates $(m_{ij})$ on
$I\times J$ modulo $p$. The rectangle $0\le\alpha,\beta<k$ indexes a basis for grid functions. If $d_Y>2k-2$,
all entries vanish, contrary to their caps and positive total. The reciprocal-derivative weights in the
displayed cell formula follow from $\sum_{i\in I}i^a/G_I'(i)=0$ for $0\le a\le k-2$, by univariate Lagrange
interpolation. In particular every weighted monomial of total degree at most $2k-2-d_Y$ in the rectangle
annihilates the low-degree tests. Their number is exactly the codimension of those tests, by
$(\alpha,\beta)\mapsto(k-1-\alpha,k-1-\beta)$, and they are independent.

\textbf{Local energy lemma.} Let $u$ be unbalanced. Let $j$ be the first nonzero local moment index through
$p-2$, setting $j=p-1$ for a full profile. Then $v_\pi(\widehat{\mathbf 1_S}(u))=j$. At least $j+1$ counts
differ from $k$, and $e_S(u)\ge\max\{2j,(p-1)p^{2j/(p-1)}/p\}$. If $j>m=(p-1)/2$, then $e_S(u)$ is a multiple
of $2p$ and $e_S(u)\ge2p(j-m)$. An odd multiplier $k$ in a spectral pair must be a square modulo $p$.

\emph{Proof.} Normalize $v_\pi(\pi)=1$. The Eisenstein polynomial for $\pi$ gives a discrete valuation ring
with residue field $\F_p$, and $p=\prod_{a=1}^{p-1}(1-\zeta^a)$ gives $v_\pi(p)=p-1$. Expand $\sum_t
n_t(1-\pi)^{[t]}$ using representatives $0\le[t]<p$. Through degree $j-1$ the binomial coefficients summed
against $n_t$ vanish modulo $p$, and the coefficient at $j$ has leading moment divided by $j!$, up to the sign
$(-1)^j$. This gives valuation $j$ when $j<p-1$. A full sum divided by $p$ reduces to $k\ne0$, giving the
endpoint. The centered vector $a_t=n_t-k$ is nonzero modulo $p$ on its entire support. It is orthogonal to the
powers of degrees $0,\ldots,j-1$ there, so Vandermonde independence gives support at least $j+1$. The absolute
norm of the nonzero Fourier sum is at least $p^j$, since the prime ideal $(\pi)$ has norm $p$ and occurs with
exponent $j$ in the factorization of the principal ideal of the sum. Its $p-1$ conjugates have sum of squared
moduli $p e_S(u)$ by Parseval. Arithmetic--geometric mean gives the stated real lower bound.

Write $\chi$ for the quadratic character extended by zero. For $j>m$ the numbers $b_t=p^{-1}\sum_x
a_x\chi(t-x)$ are integers, since $\chi(t-x)\equiv(t-x)^m\bmod p$. They have sum zero. The Gauss sum
$\gamma=\sum_t\chi(t)\zeta^t=\sum_t\zeta^{t^2}$ satisfies $\gamma\bar\gamma=p$ by the change
$(x,y)\mapsto(x-y,x+y)$, and $v_\pi(\gamma)=m$. For $c\ne0$, $\widehat b(c)=\widehat a(c)\chi(c)\gamma/p$.
Parseval gives $e_S(u)=p\sum b_t^2$, and $\widehat b(1)$ has valuation $j-m$. Its binomial expansion therefore
forces the moments of $b$ through degree $j-m-1$ to vanish modulo $p$.

In general a nonzero zero-sum integral vector with moments vanishing below $l\le p-1$ has positive mass at
least $l$. Otherwise the positive and negative multisets of indices have common size $s<l$ and equal first $s$
power sums. Newton's identities, with $s!$ invertible, make the two root multisets identical. For $a$ this
gives $\sum a_t^2\ge\sum |a_t|\ge2j$. For $b$ it gives $\sum b_t^2\ge\sum|b_t|\ge2(j-m)$, and its square sum
is even since $\sum b_t=0$.

Finally $\det H\,\overline{\det H}=N^N$ gives $v_\pi(\det H)=mN$. Thus $\alpha=\det H/\gamma^N$ is a local
unit and $\alpha\bar\alpha=k^N$. Conjugation acts trivially on the residue field. For odd $N$ this forces $k$
to be a square. This is the determinant obstruction for generalized Hadamard matrices.

\subsection{Directions and projections onto a plane}

\textbf{Planar directions.}  A noncollinear $n$-point set in $\F_p^2$ with $n\le p$ determines $a$ directions
with $n\le2a-3$. In particular a nonaffine graph on $\F_p$ determines at least $(p+3)/2$ finite slopes.

\emph{Proof.} We give the prime-field direction argument of Sz\H{o}nyi \cite{Szonyi1996,Szonyi1999}. We may
assume $2a-3<p$, and $a\ge3$. Form $H(Z,U,V)=\prod_{(x,y)}(Z-xU-yV)$ and let $J$ be the monic quotient of
$Z^p$ by $H$ in $Z$. In $HJ$ the coefficient of $Z^{p-i}$ is homogeneous of degree $i$ in $U,V$. At the
$p+1-a$ injective projective functionals the specialization is $Z^p-Z$, since $H$ divides this polynomial and
subtracting $Z$ does not change the quotient. Thus the coefficients for $0<i<p+1-a$ vanish identically. At a
noninjective functional write $HJ=Z^p+g(Z)$, $\deg g\le a-1$. Its $b$ distinct projected values are roots of
$g+Z$, a nonzero polynomial since $H$ has a repeated root. Also $g'\ne0$, since otherwise $g$ is constant and
$H$ has only one distinct root, contradicting noncollinearity. At roots of $H$ the derivative has total
multiplicity at least $n-b$. Hence $b\le a-1$ and $n-b\le a-2$.

\textbf{Sparse pencils from a full layer.}  Let $X$ have a full normal $v$. For every scalar projection on a
$p$-point layer which repeats a value, extend its nonzero functional to $s$ on the ambient space. At most
$k-1$ points of $\PP\langle s,v\rangle$ are balanced for $X$. Distinct projective functionals on the layer
orientation give distinct pencils.

\emph{Proof.} Let $c_1,\ldots,c_k$ be the occupied levels and $a_i$ the Fourier sum of layer $i$ at $s$. At
least one $a_i\ne0$ by the cyclotomic criterion. At $s+\lambda v$ balance would give $\sum_i a_i\zeta^{\lambda
c_i}=0$. Any $k$ rows of the prime Fourier matrix in these columns are independent (the prime Fourier minor
theorem \cite{TaoMinor}). Indeed $\det(z_i^{[c_j]})$ is the Vandermonde in $z_i$ times an integer polynomial
whose value at $(1,\ldots,1)$ is $\det\big(\binom{[c_j]}{i-1}\big)$, by taking the lowest alternating term of
the expansion about $1$. This is a unit modulo $p$, by the Vandermonde in the $c_j$ divided by
$\prod_{i=0}^{k-1}i!$. At distinct $z_i=\zeta^{\lambda_i}$ the quotient is still a unit modulo $\pi$, and the
Vandermonde is nonzero. This gives the bound, since $v$ is unbalanced. Taking the quotient of the pencil by
$v$ recovers the layer functional.

\textbf{Reduced profiles in a pencil.}  In a pencil with $b$ unbalanced normals, each nonconstant reduced
profile has degree at most $b-2$. If $X$ has no full normal then for every projective line $K$

\begin{equation}\label{eq:pA3}
|D(Y)\cap K|\le |Z_X\cap K|\le p-1-\lfloor p/(k+1)\rfloor.
\end{equation}

\emph{Proof.} The first assertion is a special case of Adriaensen, Sz\H{o}nyi, and Weiner \cite{ASW},
extending Kiss and Somlai \cite{KissSomlai} to multisets. Both assertions follow as follows. Reduce the
projection identity of Section~\ref{sec:p1} modulo $p$. The result is a polynomial identity on the quotient
plane, since each variable has degree below $p$. In each positive grade $j$ we obtain $\sum_i a_{ij} L_i^j=0$,
where $a_{ij}=[t^j]n_i(t)$. Any at most $j+1$ distinct binary powers are independent by the Vandermonde matrix
and $j!\ne0$, including the point at infinity by homogeneous coordinates. This gives the first assertion, and
in the absence of full normals $b\ge3$.

We give a multiset form of the polynomial argument of Ghidelli \cite{Ghidelli} for rich directions. Take an
unbalanced normal at infinity, and use coordinates in which the $q=|Z_X\cap K|$ balanced functionals have
finite parameters $m$. Include projected points $(a,c)$ with their multiplicities in
\begin{equation*}
H(T,m)=\prod_{(a,c)}(T-am-c),\qquad h(T)=T^p-T.
\end{equation*}

Successive monic division gives $H=h^k+\sum_{j=1}^k A_j(T,m)h^{k-j}$ with $\deg_T A_j<p$. Each division
reduces the total-degree bound on the quotient by $p$ and preserves the bound on the remainder. The
coefficient of $T^i$ in $A_j$ thus has $m$-degree at most $jp-i$. At any balanced $m_0$, the coefficient of
$w^i$ in $H(T,m_0+w)$ is divisible by $h^{k-i}$ for $i<k$. At most $i$ of the $k$ factors vanishing at each
root of $h$ can lose their zero. Uniqueness of the expansion in powers of $h$ therefore makes every
coefficient of $A_j$ vanish to order at least $j$ at $m_0$. It follows that $\deg_T A_j\le js$, $s=p-q$.

Suppose $(k+1)s\le p$. There is another unbalanced, finite parameter. Specialize there and strip the largest
power of $h$ dividing $H$. A positive-degree quotient has the form $J=h^n+A_1h^{n-1}+\cdots+A_n$ with
$A_n\ne0$. Every root of $J$ is rational and is a zero of $A_n$, so there are at most $ns$ distinct roots. If
$J'\ne0$, their multiplicities and the expansion give
\begin{equation*}
np-ns\le\deg J'\le(n-1)p+s-1.
\end{equation*}

Here $h'=-1$ and $1\le s<p$. This contradicts $(n+1)s\le p$. Hence $J'=0$ and all remaining multiplicities are
multiples of $p$. The plane cap forbids adding a stripped copy of $h$ to a positive such multiplicity.
Stripping none of the factors would give a full normal, and a constant quotient gives a balanced normal. This
proves \eqref{eq:pA3}.

\subsection{The degree bound for the first three multipliers}

In the following two arguments fix $k\in\{2,3,4\}$ and $k<p$.

\subsubsection{Forcing factors from parallel sections}

Assume a nonzero form $F$ of degree $d\le b_0=2k-1$ contains $D=D(Y)$. Write $q_K=|D\cap K|$. Two parallel
lines of $k$ points determine at least $\min(p+1,2k)$ directions in their plane. Indeed, in coordinates at
heights $0,1$ the transverse slopes are indexed by $B-A$, and the common direction is additional. If $2k>p$,
every translate of $A$ meets $B$. Otherwise a difference set of size at most $2k-2$ could be enlarged to a set
$C$ of that size. The polynomial $\prod_{c\in C}(y-x-c)$ would vanish on $A\times B$ with coefficient
$(-1)^{k-1}\binom{2k-2}{k-1}\ne0$ at $x^{k-1}y^{k-1}$. For total degree at most $2k-2$ this coefficient equals
the sum of grid values divided by $G_A'(x)G_B'(y)$, by univariate Lagrange interpolation in each coordinate.
For sets of sizes $a,t$ the same grid calculation uses coefficient $(-1)^{a-1}\binom{a+t-2}{a-1}$ when $a+t\le
p$. When $a+t>p$, every translate meets. This proves the Cauchy--Davenport estimate in the unequal-size case
used in Section~\ref{sec:p3} as well. More than $d$ directions on a projective line make it a rational linear
factor of $F$.

Suppose $q_{K_0}<k$. First, \emph{every} parallel section has size at most $k$. Indeed a collinear section
obeys the line cap. A noncollinear section with at least $k$ points contains a triangle for $k=2,3$, or four
noncollinear points for $k=4$. In the latter case the planar direction lemma gives at least four directions,
and in the former the triangle gives three. Both contradict $q_{K_0}<k$. Now the $p$ section sizes sum to
$kp$. Each is exactly $k$, and each is collinear by the same direction test. This is already impossible when
$p-k<k$.

In the remaining cases $2k\le p$ and two parallel $k$-point lines force a factor. For each of the at most
$k-1$ section directions $v\in K_0$ let $R_v$ be the bases of its $k$-point lines in the quotient by $v$. Put
$r_v=|R_v|$. Then $\sum_v r_v=p$ and the quotient line cap on $R_v$ is $\lfloor p/k\rfloor$. Every direction
of $R_v$ forces a factor through $v$. Such a factor differs from $K_0$ because its lines come from different
parallel sections. Thus the factors forced at two different $v$ on $K_0$ are distinct.

Write $l$ for the number of distinct factors through a fixed such $v$. A nonfactor through $v$ has at most
$d-l$ off-$v$ zeros. If $d-l<k$, a selected point off a fixed full $v$-line sees its $k$ points in $k$
distinct directions. Its plane with the line must be a factor orientation. Each such plane has room for $p-k$
exterior points, giving

\begin{equation}\label{eq:pA4}
l\ge\left\lceil k(p-1)/(p-k)\right\rceil.
\end{equation}

For $k=3,4$ consider further the case $l\ge d-1$. If every occupied $v$-line is full, its $p$ quotient points
are noncollinear and force $(p+3)/2$ factors by the planar direction lemma. When the quotient cap is two they
force at least $p$, since at most $(p-1)/2$ pairs have any one direction. Otherwise take $y$ on a shorter
occupied $v$-line. Every nonfactor through $v$ has at most two directions, hence every section of this
orientation is a $k$-point line by the size argument above. The line through $y$ must have direction other
than $v$. In particular there is a residual linear factor off $v$, and the $p+1-l$ different directions so
obtained lie on it. Their lines through $y$ put at least $1+(p+1-l)(k-1)$ points in a plane. If a shorter line
occurs then a residual factor is necessary, hence $l\le d-1\le2k-2$. The lower bound exceeds $p$ for $k=3$,
$p\ge7$, and for $k=4$, $p\ge11$.

Here are all uses of these alternatives.

\par\smallskip\noindent At $k=2$, $p\ge5$, the $p$ sections have the same direction. Their $p$ quotient points
are noncollinear by the plane cap and force $(p+3)/2>3$ factors.

\par\smallskip\noindent At $k=3$, $p\ge17$, the majority has at least nine bases, exceeds the quotient cap,
and forces at least six factors. At $p=7,11,13$ it has at least $4,6,7$ bases, forcing at least $4,5,5$
factors respectively. Thus $l\ge d-1$. The all-full alternative exceeds degree five at $7$ by the quotient cap
two, and at $11,13$ by the ordinary direction bound.

\par\smallskip\noindent At $k=4$, $p=11,13$, the majority has at least $4,5$ bases against caps $2,3$,
respectively. It forces at least four factors. Equation~\eqref{eq:pA4} now gives at least six, so $l\ge d-1$.
The all-full alternative at $11$ uses cap two, and at $13$ forces eight. For $p\ge17$, two base sets exceeding
$\lfloor p/4\rfloor$ each force at least four disjointly counted factors. Otherwise one has at least
$p-2\lfloor p/4\rfloor\ge9$ bases, forcing at least six factors. Again $l\ge d-1$, and the all-full
alternative forces more than seven.

The case $k=p-1$ is impossible by the line cap. At $(p,k)=(5,3),(7,4)$ the short-pencil alternative was
already impossible by $p-k<k$. Thus in every remaining case $q_K\ge k$ on every line. The full-layer Fourier
minor lemma excludes full normals of $X$, so the pencil degree and rich-direction lemma applies.

\subsubsection{Counting the factors}

We use the incidence count of Ferguson and Iosevich
\cite[Lemma~8.5]{FergusonIosevich}, retaining the number of distinct
factor lines in the upper bound. Put $n=|D|$. The identities $\sum_K q_K=(p+1)n$ and $\sum_K q_K(q_K-1)=n(n-1)$ give the quadratic incidence polynomial

\begin{equation}\label{eq:pA5}
\sum_K(q_K-a)(q_K-b_0)
 =n^2-\{1+(a+b_0-1)(p+1)\}n+ab_0Q.
\end{equation}

Write $\mu_{a,b_0}$ for the minimum of the right side over real $n$. If $a\le q_K\le U$ everywhere, and
$q_K\le b_0$ off $l$ factor lines, the sum is at most $l(U-a)(U-b_0)$ for $U\ge b_0$, and at most zero
otherwise. Here $l$ henceforth counts \emph{all} distinct rational factors.

If $l$ factor lines cover $D$, any affine plane of a factor orientation has at most $(l-1)k$ selected points.
From a point outside the plane the chords to its section must use one of the other $l-1$ factor planes, each
cutting it in a line. There is an outside point by the plane cap. Covering $Y$ by the factor planes through a
selected point therefore gives

\begin{equation}\label{eq:pA6}
kp\le1+l((l-1)k-1).
\end{equation}

For $k=2$ use $(a,b_0)=(2,3)$. Its minimum is $2p^2-4p-1/4$. Using $U\le2p/3$ from \eqref{eq:pA3}, the excess
over $3(2p/3-2)(2p/3-3)$ is $2p^2/3+6p-73/4>0$ for $p\ge5$. For $k=3$, $\mu_{3,5}=(11p^2-52p-4)/4$. At
$p\ge19$, four or more distinct factors force complete splitting, contradicting $3p\le56$ from \eqref{eq:pA6}.
With $l\le3$, subtracting $3(3p/4-3)(3p/4-5)$ leaves $17p^2/16+5p-46>0$. At $p=7,11,13,17$, the integral upper
bounds $U=5,8,9,12$ give $0,75,120,315$ with five factors, below $171/4,755/4,1179/4,2291/4$ respectively. At
$p=5$ all $q_K=3$, whereas $3Q/(p+1)$ is nonintegral.

For $k=4$ at $p=7$ the bounds $4\le q_K\le5$ contradict $\mu_{4,5}=335/4>0$, independently of $F$. Take
$p\ge11$ and write $\mu=\mu_{4,7}=3p^2-27p-9/4$. If $l\le4$, then $U\le4p/5$ and
\begin{equation*}
\mu-4(4p/5-4)(4p/5-7)=11p^2/25+41p/5-457/4>0.
\end{equation*}

If $F$ does not split and $l\ge5$, it has five distinct linear factors and a quadratic $G$ without a rational
linear factor. Let $H_1$ be an affine plane of a factor orientation $W_1$. For the polar form $B_G$, the
subspace $\{v:B_G(v,W_1)=0\}$ is proper, as otherwise $G$ has rank at most one. The at least $3p$ selected
points outside $H_1$ cannot belong to a translate of this subspace by the plane cap. Choose two, $y_1,y_2$,
whose difference is outside it. Points $z\in Y\cap H_1$ using a linear factor for either $z-y_i$ lie on at
most eight lines. For the others $G(z-y_1)=G(z-y_2)=0$, whose difference is a nonconstant affine linear
equation on $H_1$. Nine lines suffice, so $|Y\cap H_1|\le36$. Each point thus sees at most $5(36-1)=175$
others along factor planes. If a chord $ab$ avoids these factors, any point off its line must use a factor to
$a$ or $b$, since three triangle directions on a line cannot all be zeros of $G$. Thus $4p\le4+2\cdot175=354$,
giving $p\le83$. If the five factors cover $D$, \eqref{eq:pA6} gives $p\le19$. For $11\le p\le83$,
\eqref{eq:pA3} gives $U\le(4p-1)/5$. The excess of $\mu$ over the resulting five-factor bound is
$(-4p^2+372p-3069)/20$, positive at the endpoints and concave.

In the split case \eqref{eq:pA6} gives $4p\le162$, so $p\le37$. At $37$ six factors give $4p\le115$. With
seven, the plane bound is $24$. From a fixed point at least $(4p-1)/3>21$ directions occur, so some chord $ab$
uses precisely one factor (there are at most $21$ pair intersections). Outside the common factor plane, a
point must use different factors to $a$ and to $b$. The $6\cdot5$ choices each specify one line, giving
$4p\le24+30\cdot4=144<148$.

The final incidence comparisons are as follows. Each row gives the upper bound on $q_K$, the upper bound in
\eqref{eq:pA5}, and four times its real minimum. In the last four rows the middle list gives the minimum
integer sum of least residues in each successive exact degree $1,\ldots,s$.

\begin{center}
\small
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
$p$ & Minimum masses, when needed & $U$ & $7(U-4)(U-7)$ & $4\mu$ \\
\midrule
11 & by \eqref{eq:pA3} & 8 & 28 & 255 \\
13 & by \eqref{eq:pA3} & 10 & 126 & 615 \\
17 & by \eqref{eq:pA3} & 13 & 378 & 1623 \\
19 & 171, 133, 95 & 14 & 490 & 2271 \\
23 & 253, 184, 161, 115 & 17 & 910 & 3855 \\
29 & 406, 319, 290, 232, 203, 174 & 21 & 1666 & 6951 \\
31 & 465, 372, 310, 279, 186, 186, 186 & 22 & 1890 & 8175 \\
\bottomrule
\end{tabularx}
\end{center}

Each listed minimum exceeds $4p$ in its row. Replacing a zero residue by $p$ only increases the mass. Hence a
nonconstant profile must have degree greater than $s$, and the pencil degree and rich-direction lemma gives at
least $s+3$ unbalanced normals per pencil, yielding $U=p-s-2$.

For specificity the twenty entries can be calculated by the following exhaustive formula. In degree $j\ge2$
translate the input to cancel the coefficient in degree $j-1$, and dilate it to take the leading coefficient
$a$ through representatives of $\F_p^\times/(\F_p^\times)^j$. For each $g(x)=ax^j+\sum_{i=1}^{j-2}a_ix^i$,
enumerate all $p^{j-2}$ choices of the displayed lower coefficients. With $h_v=|\{x:g(x)=v\}|$, start at
$S_0=\sum_x[g(x)]_p$ and minimize the $p$ sums obtained from $S_{c+1}=S_c+p(1-h_{p-1-c})$. This accounts for
every constant term. In degree one the values permute the field. At $(p,j)=(31,7)$ there are
$31^5=28{,}629{,}151$ choices before the shifts. The comparisons prove the small-multiplier degree bound of
Appendix~\ref{sec:appA}, including the opposite-side assertion by symmetry.

\section{Affine quadric models and the product identity}\label{sec:appB}

We recall the reduction to the elliptic model from the proof of Peng and Wu \cite[Theorem~3]{PengWu}. In a split model
the rulings constrain the partner before the geometry of a single quadric section enters. For the elliptic
model the absence of rational affine lines turns an unbalanced tangent plane into a restriction on the
discriminant of every difference in the spectrum.

An exterior-point identity used for a singular quadric follows directly from counting. For $c\notin S$ and
spectrum $A$ count triples consisting of $x\in S$ and an ordered chord $(a,a')$ of $A$ perpendicular to $x-c$.
Each chord has $k$ choices for $x$ by Fourier balance. For fixed $x$ there are $N(k-1)+e_A([x-c])$ ordered
chords. Subtraction gives $\sum_{x\in S}e_A([x-c])=N(N-k)$. A positive term comes from a line through $c$
containing only one selected point.

We recall the elementary normal forms used below. Homogenize an affine quadratic, in its actual degree, in
$\PP^3$. Diagonalization over $\F_p$ splits the radical from its nonsingular part. A ternary nonsingular form
is isotropic because the two value sets $\{ax^2\}$ and $\{-c-by^2\}$ in $ax^2+by^2=-c$ have size $(p+1)/2$
each and therefore meet. An isotropic vector and a vector pairing nontrivially with it split off a hyperbolic
plane, by adding a multiple of the first vector to make the second isotropic. Thus a smooth quadric has either
two hyperbolic planes or a hyperbolic plane and an anisotropic binary part. In the former case its equation is
the determinant of a $2$-by-$2$ matrix and its points are the rank-one matrices, parametrized by
$\PP^1\times\PP^1$. In the latter case it has no rational line. Indeed a two-dimensional totally isotropic
subspace in a nonsingular four-space would give two hyperbolic planes. To see this, take a basis $e_1,e_2$ of
that subspace and choose $f_1,f_2$ with $B(e_i,f_j)=\delta_{ij}$ for the polar pairing $B$. Replacing $f_i$ by
$f_i-\tfrac12\sum_j B(f_i,f_j)e_j$ makes the span of the two new vectors totally isotropic as well. A
rank-three quadric is a cone over a smooth plane conic. A smooth conic has $p+1$ points by intersecting with
the lines through one rational point, counting its tangent once. Rank at most two gives planes over the
algebraic closure, with conjugate planes having rational points only on their intersection. Linear equations
are excluded by the plane cap.

\subsection{The upper half}

\textbf{Proposition.} A quadric cannot contain an intermediate spectral set at $k\ge(p+1)/2$.

\emph{Proof.} The line cap gives $r=p-k\ge2$, hence $k\ge3$ in this range. Two planes hold at most $2p$
points. If an irreducible quadric contains a rational line, each of the $p+1$ planes through that line
contributes at most one residual line. These at most $p+2$ lines can hold at most $(p+2)r\le p(p+1)/2-1$
selected affine points.

It remains to consider a smooth quadric without rational lines. Every tangent plane meets it in just its point
of tangency, since a second point there would give a line on the quadric. Counting the nontangent lines
through one rational point shows that it has $p^2+1$ projective points. The plane at infinity cuts a smooth
conic or a single rational point, so its affine part $V_0$ has between $p^2-p$ and $p^2$ points. Choose $y\in
V_0\setminus S$, possible since $k\le p-2$. The tangent plane at $y$ has a direction $v\in B_A$, where $A$ is
a spectrum of $S$. If $q$ is the affine equation with top part $q_2$, then $q_2(v)\ne0$ since the tangent line
in direction $v$ is not contained in the surface. Write $q(x+tv)=q(x)+tL_v(x)+t^2q_2(v)$. The involution
$x\mapsto x-L_v(x)v/q_2(v)$ exchanges the two roots on a transverse line and fixes exactly the plane
$L_v(x)=0$ on the quadric. There is at most one selected point per nonfixed orbit by the Fourier-zero
inclusion of Section~\ref{sec:p1}. Its fixed plane contains at most $p$ selected points and has the unselected
fixed point $y$. Hence $2|S|\le |V_0|+p-1<p(p+1)$.

We may assume $p\ge7$ below. At $p=3$ the line cap is already impossible and at $p=5$ the lower-half
multiplier $k=2$ would require $d\ge4$ and $d\le3$ by the small-multiplier degree bound of
Appendix~\ref{sec:appA} and the moment bound of Section~\ref{sec:p1}. Write $2\le k\le(p-1)/2$.

\subsection{Smooth split quadrics and the elliptic paraboloid}

In the rank-one matrix model a plane at infinity cuts either two ruling lines meeting at a point or a smooth
conic. In the first case one may put that plane at a matrix entry equal to zero, giving the affine chart
$z=xy$. Each of the two rulings partitions the surface into $p$ lines, so every line holds exactly $k$
selected points. Each normal with nonzero $z$-coefficient has a parallel tangent plane $z=ay+bx-ab$, cutting a
row and a column. It contains $2k$ or $2k-1$ selected points and cannot be balanced. All directions of the
spectrum would then be in a single plane, violating its plane cap.

In the second case the conic at infinity meets every row and column once. A nonsingular bilinear equation for
that plane identifies its points with $P_i=(i,i)$ after a projectivity on one factor. Let $r_i,c_i$ be the
selected row and column counts, each at most $k$. Each list of deficits $k-r_i,k-c_i$ sums to $k$. Thus at
least $p+1-2k\ge2$ indices $i$ are full in both counts. For any such $i$, blocking supplies a difference of
the spectrum annihilating $P_i$. Its line at infinity through $P_i$ cannot be the tangent of the conic there,
since the corresponding tangent plane at $P_i$ contains $r_i+c_i=2k$ affine selected points. Thus it is
$P_iP_j$ with $j\ne i$. The tangent planes at $(i,j)$ and $(j,i)$ both have this line at infinity. Balance in
each gives
\begin{equation*}
r_i+c_j-\mathbf 1_S(i,j)=r_j+c_i-\mathbf 1_S(j,i)=k.
\end{equation*}

Thus $r_j,c_j\le1$. A positive entry determines $i$ uniquely from the sole selected point of the row or
column. Such a candidate $j$ consumes at least $2k-2$ of the total deficit $2k$. For $k\ge3$ there is at most
one candidate, while for $k=2$ there are at most two, fewer than the $p-3$ full indices. It follows that some
candidate has $r_j=c_j=0$. This uses the entire deficit, so all other $p$ indices are full. For each $i\ne j$
all spectral differences annihilating $P_i$ must now annihilate $P_j$ as well, in the unique direction dual to
$P_iP_j$. Every $P_i$-level of the spectrum is collinear with at most $k$ points, hence has exactly $k$ by
averaging. Through a fixed frequency, the resulting $p$ lines have distinct directions, all in its
$P_j$-level. They supply $1+p(k-1)>p$ points in a plane.

For the elliptic type a tangent plane at infinity gives a paraboloid $z=Q_2(x,y)$ with $Q_2$ nonsingular and
anisotropic. Indeed choose the isotropic vector at tangency in a hyperbolic pair, whose complement is
anisotropic, and dehomogenize. Every normal with nonzero $z$-coefficient has a parallel tangent plane by
nonsingularity of $Q_2$, and this plane meets the surface in one point. The balanced normals again lie on one
projective line, forcing the spectrum into a plane.

\subsection{Singular surfaces and the cylinder}

A union of at most two planes would require $k=2$ and a $p$-point section, excluded by the two-layer
obstruction in Section~\ref{sec:p4}. For a cone with affine vertex $c\in S$, its $p+1$ generators hold at most
$1+(p+1)(k-1)<kp$ points. If $c\notin S$, the exterior-point identity at the start of Appendix~\ref{sec:appB}
and $e_A\le M$ give at least $\lceil k(p-1)/(p-k)\rceil>k$ singleton lines through $c$. On the generators the
total deficit from $k$ is just $k$, so at most $\lfloor k/(k-1)\rfloor\le k$ can be singletons.

For a cone with vertex at infinity, project along the generators. The base is an affine part of a smooth plane
conic. A base of $p-1$ points has capacity $k(p-1)$. On an affine ellipse of $p+1$ points no nonzero linear
functional assumes every field value. Indeed surjectivity would give at least $p-1$ singleton lines, each
tangent, and in a parallel class there are at most two tangents. To see the latter bound, the tangent points
lie on the polar line of the common point at infinity, and a line meets a smooth conic in at most two points.
Yet the opposite direction set meets the projective line of functionals on this base, requiring a surjective
projection.

The remaining base is a parabola, which in affine coordinates gives $S=\{(t,t^2,s):s\in C_t\}$. This normal
form follows by putting the unique point at infinity in a hyperbolic pair of its ternary conic. The line cap
and the total size imply $|C_t|=k$ for every $t$. A generator chord forces $k$ frequencies at each last
coordinate $w$. A difference $(\alpha,\beta,0)$ of two such frequencies must have $\beta=0$, since $\alpha
t+\beta t^2$ for $\beta\ne0$ takes only $(p+1)/2$ values. The spectrum is therefore $\{(u,b(w),w):u\in B_w\}$
with $|B_w|=k$ and $b$ nonaffine by the plane cap. Since $P_{S,m}(0,1,0)=k\sum_t t^{p-1}=-k$, the first degree
$d$ is at most $m$. On $S$, each degree-$d$ monomial containing $x^2$ can replace it by $y$, reducing its
degree and making its sum zero. Consequently $P_{S,d}(U,V,W)=U G_{d-1}(V,W)+H_d(V,W)$. For each slope
$a=(b(w)-b(w'))/(w-w')$, $w\ne w'$, the polynomial $P_{S,d}(U,a,1)$ has at least two roots, obtained by moving
$u$ in $B_w$. Thus both binary coefficients vanish at $(a,1)$. By the planar direction lemma there are
$(p+3)/2$ or more such slopes, exceeding $d$. This contradicts $P_{S,d}\ne0$.

Only the smooth elliptic quadric with a smooth conic at infinity remains. Its leading ternary form is
nonsingular, so translation removes its linear part. Splitting a hyperbolic plane from the leading form and
scaling the equation gives
\begin{equation*}
\mathcal Q_{\delta}=\{(x,z,y):z^2-xy=\delta\},\qquad
               \delta\in\F_p^\times\ \text{a nonsquare}.
\end{equation*}

Smoothness excludes $\delta=0$, and a square $\delta$ would give lines in $x=0$. Since $x\ne0$, the
coordinates $x,z$ show that $|\mathcal Q_{\delta}|=p(p-1)$.

Let $S\subset\mathcal Q_{\delta}$ have spectrum $A$ and size $N=kp$. Identify a frequency $(a,b,c)$ with $aU^2+bUV+cV^2$, paired with $(x,z,y)$ in that order. Every nonzero difference in $A$ has two distinct rational linear factors. Indeed a square $\ell_u^2$, where $\ell_u=u_0U+u_1V$, gives the functional $xu_0^2+2zu_0u_1+yu_1^2$, which misses zero since its discriminant is $4\delta$. For a nonsquare discriminant $\Delta=b^2-4ac$, choose $\lambda^2=4\delta/\Delta$. The normal $(a,b,c)$ is tangent at $(\lambda c,-\lambda b/2,\lambda a)$. Its tangent plane contains just this point. Directly, in symmetric matrix coordinates $B=\left(\begin{smallmatrix}x&z\\z&y\end{smallmatrix}\right)$, a nonzero tangent increment $h$ preserving determinant would have $\det h=0$ and $\operatorname{tr}(\operatorname{adj}(B)h)=0$. Writing $h=r vv^{\mathsf T}$ contradicts the anisotropy of $\operatorname{adj}(B)$, whose determinant is $-\delta$. Both types of normals violate balance when $k\ge2$.

Put $\mathcal P=\PP^1(\F_p)$, $L=p+1$, and fix representatives. Join $u,v$ in a simple graph $E$ if
$[\ell_u\ell_v]\in D(A)$. Thus $|E|=|D(A)|$ and the corresponding projective roots are the images of $u,v$
under $(s:t)\mapsto(-t:s)$.

Write $[u,v]=u_0v_1-u_1v_0$. On every oriented edge we have $F(u)\overline{F(v)}=C[u,v]^k$ for a common nonzero $C$.

Choose $\eta^2=\delta$, $\bar\eta=\eta^p=-\eta$. For $s=(x,z,y)$ put $L_s(u)=xu_0+(z-\eta)u_1$, nonzero for rational $u\ne0$. Multiplication gives
\begin{equation*}
x^{-1}L_s(u)\overline{L_s(v)}=B_s(u,v)+\eta[u,v],\qquad
 B_s(u,v)=xu_0v_0+z(u_0v_1+u_1v_0)+yu_1v_1.
\end{equation*}

The $u_1v_1$ coefficient uses $xy=z^2-\delta$. The values of $B_s(u,v)$ on $S$ occur $k$ times each on an
edge. Since $\prod_{t\in\F_p}(t+d)=d^p-d$, multiplication over $s$ gives the edge product identity with
$F(u)=\prod_{s\in S}L_s(u)$ and $C=(-2\eta)^k\prod_{s\in S}x_s$. Rescaling $u$ by a rational scalar $c$
multiplies $F(u)$ by $c^{kp}=c^k$.

For a fixed frequency in $A$, evaluation at the projective argument $(-u_1:u_0)$ cuts out a plane fiber. A
collinear fiber has at most $k$ points. In a noncollinear fiber every chord has factor $\ell_u$ and a second
factor $\ell_v$ for a neighbor of $u$. It uses at most $\deg_E(u)$ directions and has at most $p$ points by
the plane cap. The planar direction lemma gives the bound $2\deg_E(u)-3$, hence also the weaker $2\deg_E(u)-1$
used in Section~\ref{sec:p7}.

\section*{Exact verification}

The \href{https://github.com/zxcipo753/fuglede-conjecture-in-f17-cubed-and-chord-cone-bounds/tree/main/verification}{companion programs}
use integer, finite-field and rational arithmetic. At $17$ they enumerate
the univariate profiles, projective orbits and simultaneous pencils,
and check the local inequalities used in the incidence counts.
The clique searches at $17$ and $19$ use colorings by independent sets
to bound the size of each possible extension. In particular the
unrestricted search at $17$ supplies the quadratic rank used in
Section~\ref{sec:p10}. For the common-center calculation the programs
normalize each pair of positive sites and test all matching negative
sites at primes $p\equiv1\pmod4$ through $97$.

The polar arguments, the character-sum estimates and the asymptotic
bounds are analytic. The finite examples for these arguments are consistency
checks. For instance, the test of \eqref{eq:pair8} on the four-dimensional
examples uses $p=5,7$ and at most three basis vectors from each space
for every $r+s\le p-1$.

The decision routine for the pencil equations also has two acceptance controls. Let $Q_+,Q_-$ be the nonzero
squares and nonsquares and put $R=((Q_+\cup\{0\})\times\{0\})\cup(\{0\}\times Q_-)$. Adjoin to $R$ either
$R+(3,1)$ or the image of $R$ under $(x,y)\mapsto(x+y+1,x+3y+3)$. Direct construction gives 34 distinct points
in both cases. Their pencils have 10 and 13 unbalanced normals, respectively, and maximum grade eight. The
verification program normalizes their actual profiles and requires the same search routine to accept both. For
the matching obstruction \eqref{eq:p10.1} the program also checks the five moment equations directly. A
profile with values in $\{0,4,6\}$ has $(a_4,a_6)=(7,1),(4,3)$ or $(1,5)$. Translate a six to zero, then
enumerate the remaining sites of each height and test $4\sum_{t:n_t=4}t^j+6\sum_{t:n_t=6}t^j=0$ in grades
$j=1,\ldots,5$. The count is zero independently of the character catalogue.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, verification scripting, and manuscript drafting.

\begingroup\raggedright

\endgroup
\end{document}